\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Vars}{\operatorname{Vars}}
\newcommand{\fan}{\operatorname{fan}}
\newcommand{\parity}{\operatorname{par}}
\newcommand{\Peb}{\operatorname{Peb}}
\newcommand{\Enc}{\mathcal{E}}
\newcommand{\pred}{\operatorname{pred}}
\newcommand{\Proj}{\Pi}
\newcommand{\neglit}[1]{\overline{#1}}
\newcommand{\dnf}[1]{\widehat{#1}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\var}{\operatorname{var}}
\newcommand{\mmd}{\mathbin{\dot{-}}}
\newcommand{\Hc}{\mathcal{H}}
\newcommand{\Dc}{\mathbb{D}}
\newcommand{\Ec}{\mathbb{E}}
\newcommand{\Fc}{\mathbb{F}}
\newcommand{\Ok}{\operatorname{Ok}}
\newcommand{\Need}{\operatorname{Need}}
\newcommand{\Board}{\operatorname{Board}}
\newcommand{\room}{\operatorname{room}}
\newcommand{\Bt}{\mathcal{B}}
\newcommand{\Rpl}{\mathcal{R}}
\newcommand{\Nodes}{\mathcal{N}}
\newcommand{\Real}{\operatorname{Real}}
\newcommand{\bd}{\partial}
\newcommand{\Lost}{\operatorname{Lost}}
\newcommand{\Line}{\operatorname{Line}}
\newcommand{\Inc}{\operatorname{In}}
\newcommand{\Rows}{\operatorname{Rows}}
\newcommand{\Tips}{\operatorname{Tips}}
\newcommand{\slots}{\operatorname{slots}}
\newcommand{\bc}{\operatorname{bc}}
\newcommand{\capa}{\operatorname{cap}}
\newcommand{\rate}{\operatorname{rate}}
\newcommand{\toll}{\operatorname{toll}}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\Pass}{\operatorname{Pass}}
\newcommand{\prv}{\operatorname{pr}}
\newcommand{\BW}{\operatorname{BW-Peb}}
\newcommand{\cond}[2]{[#1\Rightarrow #2]}
\newcommand{\Cw}{\mathcal{C}}
\newcommand{\Res}[1]{\mathrm{R}(#1)}
\newcommand{\hit}{\operatorname{hit}}
\newcommand{\src}{\operatorname{src}}
\newcommand{\snk}{\operatorname{snk}}
\newcommand{\Pf}{\mathcal{P}}
\newcommand{\HW}{\mathrm{HW}}
\newcommand{\Nlt}[1]{\N_{<#1}}
\newcommand{\rev}{5858ebd99af1fac89012b04a66b74898995209cc95cec0fdee77c133f31ce9ac}

\title{Time-space trade-offs for resolution and $k$-DNF resolution}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Time-space trade-offs for resolution and $k$-DNF resolution}

\hypersetup{
  pdftitle={Time-space trade-offs for resolution and k-DNF resolution},
  pdfauthor={Yifeng Li},
  pdfsubject={If m formulas in k-DNF precisely imply a CNF formula without complementary literals in a clause over disjoint XOR blocks of k+1 variables, the blocks contain O(m to the power k) variables. Consequently semantic R(k) refutations in formula space s of formulas substituted with k-non-authoritarian functions of bounded arity on disjoint blocks project to resolution refutations in variable space O(s to the power k), and to black-white pebblings with O(s to the power k) pebbles for XOR of k+1 variables. For every k >= 1 we give explicit graphs with N vertices whose XOR pebbling formulas of constant width have syntactic R(k+1) refutations in constant formula space and length O(N), while semantic R(k) needs formula space at least of order N to the power 1/(2k). For resolution we give CNF formulas of width 6 whose refutations in formula space s need rn squared over s axiom downloads and length, up to constant factors, for 549 <= s <= r/4, and whose least length in space 549r is linear, together with the matching cumulative-space curve.},
  pdfkeywords={proof complexity, resolution, k-DNF resolution, space complexity, time-space trade-offs, pebbling, cumulative space, formal verification}
}

\begin{document}
\maketitle

\begin{abstract}
Ben-Sasson and Nordstr\"om project semantic $k$-DNF resolution refutations of substituted formulas
onto resolution refutations of the original formulas. For fixed $k\ge2$ we improve the
variable-space bound of this projection for refutations in formula space $s$ under
$k$-non-authoritarian substitutions of bounded arity from $O(s^{k+1})$ to $O(s^k)$. The core is a
bound for precise implication. If $m$ formulas in $k$-DNF precisely imply a CNF formula without
complementary literals in a clause over disjoint exclusive-or blocks of $k+1$ variables, the blocks
contain $O(m^k)$ variables. A semantic
$\mathrm{R}(k)$ refutation in formula space $s$ of a pebbling formula substituted with exclusive or
of $k+1$ variables yields a black-white pebbling with $O(s^k)$ pebbles. The optimal space complexity
of semantic $\mathrm{R}(k)$ on exclusive-or pebbling formulas remains open. For every $k\ge1$ we
give explicit graphs $G_n$ with $|V_n|$ vertices whose exclusive-or pebbling formulas have clauses of
width at most $3(k+1)$ and syntactic $\mathrm{R}(k+1)$ refutations in constant formula space and
length $O(|V_n|)$, while every semantic $\mathrm{R}(k)$ refutation of them needs formula space
$\Omega(|V_n|^{1/(2k)})$. For every $k$ and every large enough constant space $s$
we give formulas whose semantic $\mathrm{R}(k)$ refutations in space $s$ need quadratically many
axiom downloads, while resolution with weakening refutes them in linear length in a larger constant
space. For resolution we give CNF formulas of width $6$ with $\Theta(rn)$ clauses whose refutations
in formula space $s$ need $\Theta(rn^2/s)$ axiom downloads and length for $549\le s\le r/4$, and whose
least length in formula space $549r$ is $\Theta(rn)$. On the same formulas the least cumulative space
is $\Theta(rn^2)$ for $549\le s\le r/4$. The unrestricted minimum cumulative space is $\Theta(r^2n)$,
and a refutation achieving this order exists in peak space at most $549r$. So at every constant peak
space $s\ge549$, relaxing the peak space by a constant factor reduces length and cumulative space by
an arbitrary factor at once. The results of this paper are formalised in Lean~4.
\end{abstract}


\section{Introduction}

Space in proof complexity measures how much of a proof has to be kept in memory at once. In
resolution the space of a refutation is the largest number of clauses held at any time
\cite{esteban2001space,alekhnovich2002space}, and in the $k$-DNF resolution systems $\Res{k}$ of
Kraj\'{\i}\v{c}ek \cite{krajicek2001weak} it is the largest number of $k$-DNF formulas held
\cite{esteban2004complexity}. Pebbling formulas of directed acyclic graphs
\cite{bensasson2001short,bensasson2004near} connect space and length in these systems with the
black-white pebble game \cite{cook1976storage}, and through this connection time-space trade-offs
for pebbling \cite{paul1978time,lengauer1982asymptotically,carlson1982extreme} become length-space
trade-offs for refutations
\cite{bensasson2011understanding,nordstrom2012relative,nordstrom2013pebble}.

This paper contains two groups of results. The first lowers from $k+1$ to $k$ the exponent with
which the substitution technique of Ben-Sasson and Nordstr\"om \cite{bensasson2011understanding}
loses space when it passes from $\Res{k}$ to resolution and to pebbling, and with constant-space
refutations in $\Res{k+1}$ and a lower bound on black-white pebbling it gives a space hierarchy for
$\Res{k}$ on explicit formulas of constant width. The second gives a tight
length-space curve and a tight cumulative-space curve for resolution. \Cref{sec:prelim} fixes the
definitions. All proof systems are refutation systems in the configuration style, in which a
refutation starts from the empty configuration and, by downloading axioms, inferring new lines and
erasing lines, reaches a configuration that contains the empty formula. The \emph{length} counts
downloads and inferences, and lower bounds are stated for the number $d$ of axiom downloads, which
never exceeds the length.

\subsection{\texorpdfstring{$k$}{k}-DNF resolution}

Let $F$ be a CNF formula and let every variable $x$ of $F$ be replaced by a block $B(x)$ of fresh
variables and a Boolean function of that block, the clauses of the result being expanded into CNF.
Ben-Sasson and Nordstr\"om call the function \emph{$k$-non-authoritarian} if no assignment to $k$ of
its variables fixes its value, and they show that a semantic $\Res{k}$ refutation of the substituted
formula $F[f]$ in formula space $s$ projects onto a resolution refutation of $F$ in variable space
of order $s^{k+1}$ \cite[Lemma~5.5 and Theorem~5.1]{bensasson2011understanding}. (Theorem numbers of
\cite{bensasson2011understanding} refer to its full version, arXiv:1008.1789v1. Those of Nordstr\"om
and Razborov refer to the preprint \cite{nordstrom2009minimal}, arXiv:0910.3127v2.) The exponent comes from a bound for precise
implication. If a set of $m$ formulas in $k$-DNF precisely implies a CNF formula over blocks of $k+1$
variables read through exclusive or, the blocks contain $O(m^{k+1})$ variables
\cite[Theorem~4.2]{nordstrom2009minimal}, proved by a recursion over terms
\cite[Claim~5.11 and Lemma~5.13]{bensasson2011understanding}, called a hitting tree in
\cite{kolinhuang2026open}. Applied to pebbling formulas, the projection extracts from a semantic
$\Res{k}$ refutation of $\Peb_G[f]$ in formula space $s$ a black-white pebbling of $G$ with
$O(s^{k+1})$ pebbles \cite[Theorem~6.4]{bensasson2011understanding}, so the formula space of
$\Res{k}$ on $\Peb_G[f]$ is $\Omega\bigl(\BW(G)^{1/(k+1)}\bigr)$
\cite[Theorem~6.5]{bensasson2011understanding}. The same root appears in their space hierarchy for
$\Res{k}$ and in their trade-offs for $\Res{k}$
\cite[Theorems~2.5, 2.6, 7.4]{bensasson2011understanding}, and Nordstr\"om and Razborov point out
that every improvement of the exponent $k+1$ in the bound for precise implication improves these
results \cite[Section~4]{nordstrom2009minimal}.

We reach the exponent $k$. The terminology is that of
\cite{bensasson2011understanding,nordstrom2009minimal}, and \cref{sec:prelim} gives the precise
definitions. A block map $B$ assigns a finite set $B(i)$ of variables to every index $i$, and
$\oplus_B$ reads index $i$ as the parity of the variables in $B(i)$.

\begin{theorem}[precise implication over exclusive-or blocks]\label{thm:xor}
Let $k\ge1$, let $\Dc$ be a finite set of $k$-DNF formulas, let $G$ be a CNF formula in which no
clause contains a pair of complementary literals, let $J=\Vars(G)$, and let $B$ be a block map that
is disjoint on $J$ with $|B(i)|=k+1$ for all $i\in J$. If $\Dc$ precisely implies $G$ under
$\oplus_B$, then
\[
\Bigl|\bigcup_{i\in J}B(i)\Bigr|\le (k+1)\bigl(1+k+k\,2^{k+1}\bigr)^{k-1}|\Dc|^{k}.
\]
\end{theorem}

The hypothesis that the clauses of $G$ are proper cannot be dropped.

\begin{proposition}[tautological clauses]\label{prop:proper-needed}
Let $k\in\N$, let $J\subseteq\N$ be finite, and let $B$ be a block map with $|B(i)|=k+1$ for all
$i\in J$. The empty set of formulas precisely implies the CNF formula
$\{\{x_i,\neg x_i\}:i\in J\}$ under $\oplus_B$. In particular the bound of \cref{thm:xor} fails
without the hypothesis that the clauses of $G$ are proper.
\end{proposition}
\begin{proof}
Every assignment satisfies every clause $\{x_i,\neg x_i\}$ under every readout. Removing $x_i$ or
$\neg x_i$ from such a clause leaves a unit clause on the block index $i$, and $\oplus_B$ takes both
values on $B(i)$, which is nonempty, so some assignment falsifies it. For the second claim take $k=1$,
$\Dc=\emptyset$, a block map that is disjoint on $J$ with blocks of size $2$, and $|J|\ge1$. Then the
left-hand side of \cref{thm:xor} is $2|J|$ and the right-hand side is $0$.
\end{proof}

So $J$ can be arbitrarily large while $|\Dc|=0$. The projection behind
\cref{thm:xor} works for every readout that is $k$-non-authoritarian on blocks of at most $r$ variables and gives the following
transfer.

\begin{theorem}[space transfer to resolution]\label{thm:transfer}
Let $k,r\ge1$ and $s,c,d,l\in\N$. Let $F$ be a CNF formula whose clauses have at most $c$ literals,
let $J=\Vars(F)$, let $B$ be a block map that is disjoint on $J$ with $|B(i)|\le r$ for $i\in J$,
let $\rho$ be a readout that is $k$-non-authoritarian on $J$ with respect to $B$, and let
$\mathrm{ex}$ be a substitution for $F$ under $\rho$. Put
\[
b=\bigl(1+k+k\,2^{r}\bigr)^{k-1}s^{k}.
\]
If $\bigcup_{A\in F}\mathrm{ex}(A)$ has a semantic $\Res{k}$ refutation in formula space $s$ with $d$
axiom downloads and length $l$, then $F$ has a resolution refutation in variable space $2b$ with $u$
downloads and length $v$ for some $u\le d$ and $v\le d\,(1+3^{b}c)$.
\end{theorem}

Compared with \cite[Theorem~5.1]{bensasson2011understanding}, which gives variable space at most
$(2sk)^{k+1}4^{k^2r}$ for a function of arity $r$, the exponent of $s$ drops from $k+1$ to $k$, and
the factor depending on the block size drops from $4^{k^2r}$ to $(1+k+k2^r)^{k-1}$.

\begin{proposition}[comparison with the earlier transfer]\label{prop:bn-compare}
For all $k\in\N$ and $r\ge1$ we have $(1+k+k2^r)^{k-1}\le4^{k^2r}$, and for all $k,r,s\ge1$ the
variable space $2b$ of \cref{thm:transfer} satisfies
$2(1+k+k2^r)^{k-1}s^k\le(2sk)^{k+1}4^{k^2r}$.
\end{proposition}
\begin{proof}
For $k=0$ the left-hand side of the first inequality is $1$. For $k\ge1$ we have
$1+k+k2^r\le2^{k+r+1}$, since $k+1\le2^k$, and $(k-1)(k+r+1)\le2k^2r$ for $r\ge1$, so
$(1+k+k2^r)^{k-1}\le2^{2k^2r}=4^{k^2r}$. For the second inequality multiply the first by
$2s^k\le2^{k+1}s^{k+1}\le(2sk)^{k+1}$.
\end{proof}

For $k=1$, \cite[Theorem~2.1]{bensasson2011understanding} states that the variable space of the
projected resolution refutation is strictly smaller than the clause space of the substituted one. The projection itself and the preservation of downloads are those of
\cite[Definition~5.3 and Lemma~5.4]{bensasson2011understanding}, and weakening can be eliminated
without increasing these resources \cite[Proposition~3.6]{bensasson2011understanding}. \Cref{thm:transfer} gives a support bound of order $s^k$, allows readouts that differ from block to
block, and bounds the length explicitly. For pebbling formulas the transfer gives
the following extraction.

\begin{theorem}[black-white pebbling from semantic $\Res{k}$]\label{thm:pebbling}
Let $k\ge1$, let $G$ be a graph, and let $B$ be a block map that is disjoint on $J=\Vars(\Peb_G)$
with $|B(i)|=k+1$ for $i\in J$. If $\Peb_G[\oplus_B]$ has a semantic $\Res{k}$ refutation in formula
space $s$ with $d$ axiom downloads and length $l$, then there is a complete black-white pebbling of
$G$ with $2\bigl(1+k+k\,2^{k+1}\bigr)^{k-1}s^{k}+1$ pebbles in $t$ moves for some $t$ with
$t+1\le 4d$ and $t+1\le 4l$.
\end{theorem}

\Cref{thm:pebbling} improves the space bound $O(s^{k+1})$ of
\cite[Theorem~6.4]{bensasson2011understanding} to $O(s^k)$ for exclusive or of $k+1$ variables, and
the number of moves is less than $4d$. For $k=1$, \cite[Theorem~6.2]{bensasson2011understanding}
already gives a pebbling with at most $s$ pebbles for graphs with a unique sink and bounded
in-degree. The extraction from resolution in variable space (\cref{lem:extract}) refines
\cite[Lemma~6.3]{bensasson2011understanding}, which is attributed there to Ben-Sasson
\cite{bensasson2009size}, by a count of moves that does not depend on the in-degree. Graphs in this
paper need not be acyclic, and
$\BW(G)$ denotes the least number of pebbles in a complete black-white pebbling of $G$
(\cref{def:bwpeb}). \Cref{thm:pebbling} and \cref{def:bwpeb} give the following corollary
(\cref{sec:consequences}).

\begin{corollary}[formula space of $\Res{k}$ on substituted pebbling formulas]\label{cor:bwpeb}
Let $k\ge1$, let $G$ be a graph, and let $B$ be as in \cref{thm:pebbling}. Every semantic $\Res{k}$
refutation of $\Peb_G[\oplus_B]$ in formula space $s$ satisfies
\[
\BW(G)\le2\bigl(1+k+k\,2^{k+1}\bigr)^{k-1}s^{k}+1,
\]
so the formula space of semantic $\Res{k}$ on $\Peb_G[\oplus_B]$ is
$\Omega\bigl(\BW(G)^{1/k}\bigr)$ for fixed $k$.
\end{corollary}

Nordstr\"om and Razborov ask whether $\Res{k}$ can refute $\Peb_G[\oplus_B]$ with blocks of size
$k+1$ in formula space asymptotically below $\BW(G)$, and record the lower bound
$\Omega\bigl(\BW(G)^{1/(k+1)}\bigr)$ \cite[Open Problem~2]{nordstrom2009minimal}. \Cref{cor:bwpeb}
raises the lower bound to the $k$-th root and leaves the problem open.

Ben-Sasson and Nordstr\"om prove a space hierarchy for $\Res{k}$
\cite[Theorem~2.5]{bensasson2011understanding}, which first appeared in the report
\cite{bensasson2009space}. They state that $\Res{k+1}$ refutes exclusive-or pebbling formulas of
graphs of Gilbert and Tarjan \cite{gilbert1978variations}, of black-white pebbling price
$\Theta(n/\log n)$ \cite[Lemma~7.1]{bensasson2011understanding}, in constant formula space and linear
length, while $\Res{k}$ needs formula space $\Omega\bigl((n/\log n)^{1/(k+1)}\bigr)$ on them. Esteban,
Galesi and Messner \cite{esteban2004complexity} had earlier proved a space hierarchy for tree-like
$\Res{k}$. We prove a space hierarchy on explicit graphs $G_n$ (\cref{def:quadratic}) from
\cref{cor:bwpeb}, from constant-space refutations in syntactic $\Res{k+1}$
(\cref{thm:constant-space}), and from a lower bound on the black-white pebbling price of the graphs of
Gilbert and Tarjan built from any $\nu$-family of superconcentrators with $\nu\ge172$ (\cref{thm:gt-price}). The lower bound
follows the method of Gilbert and Tarjan \cite{gilbert1978variations}, who proved lower bounds on the
black-white pebbling price of the graphs of Paul, Tarjan and Celoni \cite{paul1977space}, as it is
presented in Nordstr\"om's survey \cite[Sections~3, 5 and~7]{nordstromwine}. Our graphs $G_n$ are built from the
superconcentrators of quadratic size of \cref{def:chain}: $G_n$ has black-white pebbling price at
least $2^n$ and at most $30272\cdot4^n$ vertices, so the lower bound is in terms of the square root of
the number of vertices. The pairing
$\langle\cdot,\cdot\rangle$ below is that of \cref{def:ladder}.

\begin{corollary}[space hierarchy]\label{cor:hierarchy}
Let $k\ge1$ and let $B$ be the block map $B(v)=\{\langle v,j\rangle:j\le k\}$. There are a real number $c>0$ and $S,L\in\N$ such that for every $n\in\N$ the graph
$G_n$ of \cref{def:quadratic}, with vertex set $V_n$, and the formula $Q_n=\Peb_{G_n}[\oplus_B]$
have the following properties.
\begin{enumerate}
\item $2^n\le|V_n|\le30272\cdot4^n$.
\item Every clause of $Q_n$ is free of complementary pairs and has width at most $3(k+1)$.
\item The formula $Q_n$ has a syntactic $\Res{k+1}$ refutation in formula space $S$ of length at
most $L(|V_n|+1)$.
\item Every semantic $\Res{k}$ refutation of $Q_n$ in formula space $s$ satisfies
$c\,|V_n|^{1/(2k)}\le s$.
\end{enumerate}
\end{corollary}

So $\Res{k+1}$ refutes $Q_n$ in constant formula space and in length linear in $|V_n|$, while semantic
$\Res{k}$ needs formula space $\Omega(|V_n|^{1/(2k)})$.

For time-space trade-offs in $\Res{k}$, \cite[Theorem~7.4]{bensasson2011understanding} gives
formulas of size $\Theta(n)$ on which every semantic $\Res{k}$ refutation in constant space has
quadratic length, while resolution refutes them in linear length in space $O(\sqrt n)$ and
$\Res{k+1}$ in linear length in constant space. The resolution upper bounds rest on the simulation
of bounded labelled pebblings by Nordstr\"om \cite[Theorem~1.4 and Lemma~2.5]{nordstrom2012relative}.
Theorems~2.6 and~7.4(5) of \cite{bensasson2011understanding} state the lower bound for semantic
$\Res{k}$ in space $s$ as $\Omega((n/s^{1/(k+1)})^2)$, and \cite[Theorem~4.15]{nordstrom2013pebble}
states it as $\Omega((n/s^{k+1})^2)$. The following
theorem has a different quantifier pattern. For each prescribed constant space $s$ that is large
enough, one formula family has least length of quadratic order at space $s$ and of linear order at
a larger constant space $s'$, and both upper bounds are attained in resolution with weakening.

\begin{theorem}[constant-space gap for semantic $\Res{k}$]\label{thm:gap}
For every $k\ge1$ there is $s_0\in\N$ such that for every $s\ge s_0$ there are
$s',c_1,c_2,c_3\in\N$ with $s<s'$ such that for every $n\in\N$ there is a CNF formula $Q$ with the
following properties.
\begin{enumerate}
\item $n+1\le 3(k+1)\,|Q|$ and $|Q|\le c_1(n+1)$.
\item Every clause of $Q$ is free of complementary pairs and has width at most $3(k+1)$.
\item Every semantic $\Res{k}$ refutation of $Q$ in formula space $s$ with $d$ downloads and length
$l$ satisfies $n^2<4d$ and $d\le l$.
\item The formula $Q$ has a syntactic $\Res{1}$ refutation in formula space $s$ of length at most
$c_2(n+1)^2$.
\item Every semantic $\Res{k}$ refutation of $Q$, in any formula space, with $d$ downloads and length
$l$ satisfies $n+1\le 4d$ and $d\le l$.
\item The formula $Q$ has a syntactic $\Res{1}$ refutation in formula space $s'$ of length at most
$c_3(n+1)$.
\end{enumerate}
\end{theorem}

The proof gives explicit values of $s_0,s',c_1,c_2,c_3$ (\cref{prop:constants}), and the
refutations of items~4 and~6 are resolution refutations with weakening. A syntactic $\Res{1}$
refutation is a semantic $\Res{k}$ refutation, so item~3 is tight at space $s$ up to a constant
factor depending on $k$ and $s$ (\cref{cor:gap-tight}).

\paragraph{Minimally unsatisfiable $k$-DNF sets.}
The combinatorial question behind the exponent concerns minimally unsatisfiable sets of DNF
formulas, which are unsatisfiable and become satisfiable when any term of any formula is replaced
by a proper subterm \cite[Definition~2.12]{bensasson2011understanding}
(\cite[Definition~2.1]{nordstrom2009minimal}). Such a set of $m$ formulas in $k$-DNF with consistent
terms has at most $(km)^{k+1}$ variables \cite[Theorem~2.14]{bensasson2011understanding} (recorded as
\cite[Theorem~2.3]{nordstrom2009minimal}), there are such sets with more than $(m/8)^k$ variables for
$k\ge2$ \cite[Theorem~3.1]{nordstrom2009minimal}, and Nordstr\"om and Razborov conjectured the upper
bound $O(m)^k$ for fixed $k$ \cite[Conjecture~1]{nordstrom2009minimal}. Under the standard
convention that terms are consistent, the conjecture was proved and formalised in Lean by
kolinhuang0427 on 28 November 2026 \cite{kolinhuang2026open}. With $B=k(m-1)$ their exact bound is
\[
m\sum_{j=1}^{k-1}B^j+\max\bigl(0,mB^{k-1}-1\bigr),
\]
with $0^0=1$, which is smaller than the bound $km(k(m-1)+1)^{k-1}$ proved here (\cref{thm:mu}) for
all $k,m\ge1$ (\cref{prop:kh-compare}).
Their proof truncates the hitting tree at depth $k-1$ and bounds the remaining variables by a
matching argument in the style of Tarsi's lemma \cite{aharoni1986minimal}. \Cref{sec:warmup} gives
an alternative proof of the weaker bound, included because it introduces the truncation argument
used for precise implication in \cref{thm:xor}. Its treatment of the one-literal tails is an
application of balanced linear autarkies in the sense of Kullmann
\cite[Section~7.1 and Lemma~7.1]{kullmann2006constraint}. The consistency hypothesis cannot be
dropped. Without it the single formula $\bigvee_{i=1}^{N}(x_i\wedge\neg x_i)$ is minimally
unsatisfiable for every $N$ and has $N$ variables (\cref{prop:consistency-needed}).

\subsection{Resolution}

The two-layer bit-reversal construction gives a tight resolution trade-off of order $(n/s)^2$, up
to constant factors in space, for $s=O(\sqrt n)$. It combines the black-white pebbling trade-off of
bit-reversal graphs \cite{lengauer1982asymptotically} with the substitution theorem and a simulation
of pebblings in resolution \cite[Theorem~7.4]{bensasson2011understanding} (see
\cite{nordstrom2012relative} and \cite[Section~4]{nordstrom2013pebble}). Alwen, de Rezende,
Nordstr\"om and Vinyals establish the multilayer trade-off $n^k/s^{2k-2}$ for sequential
black-white pebbling \cite[Theorem~10]{alwen2017cumulative}. They do not derive a matching upper
bound for resolution from it. Superpolynomial trade-offs are known in sublinear space
\cite[Theorems~2.8--2.10]{bensasson2011understanding} and in superlinear space
\cite{beame2016time,beck2013some}, and supercritical trade-offs are studied in
\cite{razborov2016new,razborov2018space,berkholz2020supercritical,derezende2025truly,buss2026simple}.
Ladder graphs give the shape $1/s$, from constant space up to space $r/4$, and the length becomes
linear at space $549r$. In the following theorems a lower bound holds for every semantic $\Res{1}$
refutation, which includes every resolution refutation in clause space $s$ (\cref{prop:clause-space}),
and the upper bounds are attained by resolution with weakening (\cref{lem:r1-clean}).

\begin{theorem}[length-space curve for resolution]\label{thm:curve}
There are constants $C>0$ and $K$ such that for all integers $r,n$ with $1\le r\le n$ there is a
CNF formula $Q$ with the following properties.
\begin{enumerate}
\item $2rn\le 6|Q|$ and $|Q|\le 64(2rn+1)$.
\item Every clause of $Q$ is free of complementary pairs and has width at most $6$.
\item For every $s$, every semantic $\Res{1}$ refutation of $Q$ in formula space $s$ with $d$
axiom downloads and length $l$ satisfies $2rn+1\le 4d$ and $d\le l$.
\item For every $s$ with $C\le s$ and $12s\le r$, the following hold.
\begin{enumerate}
\item Every semantic $\Res{1}$ refutation of $Q$ in formula space $s$ with $d$ downloads and length
$l$ satisfies $rn^2\le 192\,s\,d$ and $d\le l$.
\item Some syntactic $\Res{1}$ refutation of $Q$ in formula space $s$ has a length $l$ with
$s\,l\le K\,rn^2$.
\end{enumerate}
\item Some syntactic $\Res{1}$ refutation of $Q$ in formula space $Cr$ has length at most
$K(2rn+1)$.
\end{enumerate}
The proof gives $C=549$ and $K=257\,933\,902\,720$.
\end{theorem}

So in formula space $s$ with $C\le s\le r/12$ the number of axiom downloads and the length are both
$\Theta(rn^2/s)$, and in space $Cr$ the least length is $\Theta(rn)$, which is linear in the size of
$Q$. By \cref{cor:range} the lower bound $rn^2\le8sd$ holds for every $s$ with $4s\le r$ when
$rn\ge3$, so in that case item~4 holds for $C\le s\le r/4$ with $8$ in place of $192$ and with
$K=626\,430\,080\,640$.

Cumulative space was introduced into proof complexity by Alwen, de Rezende, Nordstr\"om and Vinyals
\cite{alwen2017cumulative}, following the cumulative complexity of pebbling introduced for
memory-hard functions \cite{alwen2015high} and studied in \cite{alwen2017depth}. Sustained space
\cite{alwen2018sustained} is a related later measure. The cumulative space of a refutation is the
sum, over all its steps, of the number of formulas held after the step. Alwen, de Rezende,
Nordstr\"om and Vinyals construct CNF formulas of width $6$ and size $\Theta(N)$ such that for every
$s=O(\sqrt N)$ there are refutations of length $O(N^2/s^2)$ in space $O(s)$, while every semantic
refutation in space $s$ has cumulative space $\Omega(N^2/s)$ \cite[Theorem~16]{alwen2017cumulative}.
On our formulas it is flat over a long range of peak space.

\begin{theorem}[cumulative-space curve for resolution]\label{thm:cumulative}
There are constants $C>0$ and $K$ such that for all integers $r,n$ with $1\le r\le n$ and $rn\ge3$
there is a CNF formula $Q$ satisfying items~1 and~2 of \cref{thm:curve} and the following
properties.
\begin{enumerate}
\setcounter{enumi}{2}
\item For every $s$, every semantic $\Res{1}$ refutation of $Q$ in formula space $s$ with $d$
downloads, length $l$ and cumulative space $\zeta$ satisfies $r^2n\le 32\zeta$, $2rn+1\le 4d$ and
$d\le l$.
\item For every $s$ with $C\le s$ and $4s\le r$, the following hold.
\begin{enumerate}
\item Every semantic $\Res{1}$ refutation of $Q$ in formula space $s$ with $d,l,\zeta$ as above
satisfies $rn^2\le 8\zeta$, $rn^2\le 8sd$ and $d\le l$.
\item Some syntactic $\Res{1}$ refutation of $Q$ in formula space $s$ has length $l$ and cumulative
space $\zeta$ with $s\,l\le K\,rn^2$ and $\zeta\le K\,rn^2$.
\end{enumerate}
\item Some syntactic $\Res{1}$ refutation of $Q$ in formula space $Cr$ has length at most $K\,rn$
and cumulative space at most $K\,r^2n$.
\end{enumerate}
The proof gives $C=549$ and $K=626\,430\,080\,640$.
\end{theorem}

One formula $Q$ satisfies both \cref{thm:curve,thm:cumulative} (\cref{cor:range}). Its least
cumulative space is $\Theta(rn^2)$ at every peak space $s$ with $C\le s\le r/4$. The unrestricted
minimum cumulative space is $\Theta(r^2n)$, and a refutation achieving this order exists in peak
space at most $Cr$. The proof does not show that an exact global minimiser fits in this peak
space. Taking $r=4s$ and $n$ large, a constant-factor
relaxation of the peak space reduces the length and the cumulative space by an arbitrary factor
simultaneously.

\begin{corollary}[simultaneous gain from relaxing peak space]\label{cor:gain}
There is a constant $C>0$ such that for every $s\ge C$ and all $g,N\in\N$ there is a CNF formula
$Q$ with $|Q|>N$, all of whose clauses are free of complementary pairs and have width at most $6$,
such that $Q$ has a syntactic $\Res{1}$ refutation in formula space $s$, and $Q$ has a syntactic
$\Res{1}$ refutation in formula space $4Cs$ with length $l$ and cumulative space $\zeta$ such that
every semantic $\Res{1}$ refutation of $Q$ in formula space $s$ with $d'$ downloads, length $l'$ and
cumulative space $\zeta'$ satisfies
\[
g\,l<d',\qquad d'\le l',\qquad g\,\zeta<\zeta' .
\]
The proof gives $C=549$.
\end{corollary}

The proof of \cref{cor:gain} applies \cref{thm:cumulative} with $r=4s$ and $n>8gKr$
(\cref{sec:gain}). Nordstr\"om proved that formulas
of size $\Theta(N)$ can require length $\exp(\Omega(N^{1/3}))$ at minimum clause space
$\Theta(N^{1/3})$, while admitting refutations of linear length within a constant factor of that
space \cite[Theorem~3.1]{nordstrom2009simplified}. Our separation occurs at constant clause space.
The case $k=1$ of \cref{thm:gap} also gives \cref{cor:gain}, with threshold $989$ in place of $C$
and formula space $210s$ in place of $4Cs$ (\cref{prop:gain-gap}). For $k=1$, \cref{prop:constants}
gives $s_0=989$ and $s'=208s+1093\le210s$, and $l\le\zeta\le2sl$ for every refutation in peak space
$s$. What \cref{thm:cumulative} adds is the uniform dependence on both parameters.

\paragraph{Truncated trees.}
Both \cref{thm:mu} and \cref{thm:xor} cover the terms of each formula by a tree of depth $k-1$ whose
nodes branch over $O(mk)$ choices, so that every term extends a node of the tree by at most one
literal. For \cref{thm:mu} the branching comes from cut sets of literals that every longer term must
meet, and the remaining one-literal tails are bounded by a sign vector in the kernel of a linear
map, a balanced linear autarky in the sense of \cite{kullmann2006constraint}. For \cref{thm:xor} the tree is built over blocks. A node either already has a plan, which fixes
at most $k$ blocks and avoids any $mk$ further blocks, or a set of at most $mk$ blocks meets every
term and the node branches over these blocks and their values. The leaves of the trees of all
formulas are then protected simultaneously by the deficiency argument behind Tarsi's lemma, and a
greedy allocation selects one term per formula so that different terms meet only on a set $P$ of
$O(m^k)$ blocks. Any change of block values outside $P$ can then be realised by a model of all
formulas, so every block of a precisely implied clause lies in $P$ (\cref{sec:precise}).

\paragraph{From configurations to resolution and pebbling.}
For \cref{thm:transfer} each configuration of the semantic refutation is replaced by the set of its
prime implicates over the original variables. These have $O(s^k)$ variables, and consecutive sets
are connected by a short resolution derivation that keeps a subclause of every prime implicate and
downloads at most one axiom per download. A resolution refutation of $\Peb_G$ in variable space
$s$ then yields a black-white pebbling with $s+1$ pebbles. Black pebbles sit on the variables that
occur positively and white pebbles on the other variables in use, as in \cite{bensasson2009size}
(see \cite[Theorem~6.2]{bensasson2011understanding}), and a potential function bounds the number of
moves by $4d$ (\cref{sec:transfer}).

\paragraph{Space hierarchy.}
The refutations of \cref{thm:constant-space} keep a single formula $\Lambda_S$, the disjunction of the
full terms of even parity on the blocks of the vertices in a set $S$, starting from the target and
replacing a vertex by its predecessors in order of decreasing rank. Each replacement cuts the
$2^k$ terms of the block of the vertex out of $\Lambda_S$, with premises built from the axioms by a
recursion over the variables of the blocks that uses cuts, $\wedge$-introductions and weakenings
only, in a formula space that depends only on $k$. The lower bound of \cref{thm:gt-price} combines the path lemma, a counting bound for
pebbles that block vertex-disjoint paths, and an induction over the recursive
structure of the graphs: if few pebbles lie on a copy of $\Xi_i$ at the ends of an interval in which
many of its sinks are pebbled, then a subinterval keeps $2^i$ pebbles on the copy throughout and
pebbles many of its sources. The graphs $G_n$ use superconcentrators of quadratic size, built from
paths, and \cref{cor:hierarchy} follows with \cref{cor:bwpeb} (\cref{sec:hierarchy}).

\paragraph{Ladder graphs.}
All formulas of \cref{thm:gap,thm:curve,thm:cumulative} substitute pebbling formulas of one family
of graphs. The ladder graph $L(r,b,h)$ has $r$ legs, each a path of $b$ vertices, and a path of $hr$
row vertices that sweeps $h$ times over the tops of the legs. Ladder graphs resemble the graphs of Carlson and Savage \cite{carlson1982extreme} (see also
\cite{nordstrom2012relative} and \cite[Lemma~7.5]{bensasson2011understanding}), with paths in the
place of their pyramids, so that pebbling a leg again costs a number of moves linear in its length.
A pebbling with $s<r/2$ pebbles cannot keep the tops of most legs,
and every row forces it to climb again most legs whose index does not appear among the pebbles.
Cutting a pebbling into windows gives a phase argument whose bound depends on $r-2s$. For
$4s\le r\le n$ it gives a lower bound of order $rn^2/s$ on the number of moves of a black-white
pebbling of $L(r,n,n)$ with $s$ pebbles (\cref{sec:gap,lem:product}). For the upper bounds a semantic step with few premises of bounded width is
compiled into resolution with weakening by a decision tree. On $L(r,n,n)$ in space $s$ a batch of
$\lfloor s/549\rfloor$ rows is advanced together, each leg being climbed once per batch, which gives
length $O(rn^2/s)$ in space $s$. In space $549r$ all tops are cached and the length is linear
(\cref{sec:curve}).

\paragraph{Cumulative space.}
The cumulative lower bounds of \cref{thm:cumulative} are proved directly on refutations. The
refutation is sampled immediately before each download, and a test assignment $\tau_j$ is attached
to every row $j$. If over a window of fewer than $rn/2$ downloads the assignment $\tau_j$ stops being
realisable while the index $j$ avoids the boundaries of the two end configurations, then a
rerouted assignment shows that the window downloads the axioms of whole legs. Hence, in a short
download window, the increase in lost rows is bounded by the sum of the boundary sizes at its ends
whenever this sum is at most $r/2$. Larger boundaries are handled by a separate charge, and a
sliding-window inequality converts this into a lower bound on the sum of boundary sizes at the
downloads, which is at most the cumulative space (\cref{sec:cumulative}).

\paragraph{Related recent work.}
In December 2026 Seth formalised in the CSLib Frontier repository, for configurations of clauses over two-bit exclusive-or
substitutions, a support bound by Hall's theorem and a characterisation of realisable assignments
\cite[\texttt{PebblingSpace.lean}, lines 1109--1179]{seth2026cslib}, together with the bound
$2s+\Delta+2$ on the black-white pebbling price in the convention of \cref{lem:bwpeb-note} for
graphs whose substituted pebbling formulas are refutable in clause space $s$, where $\Delta$ is the
largest in-degree \cite[\texttt{PebblingSpace.lean}, lines 2239--2250]{seth2026cslib}. The file
\texttt{TimeSpaceTradeoff.lean} of the same repository treats time-space trade-offs for resolution
on layered expander graphs. These are formalisations of results related to the case $k=1$ of
\cref{thm:transfer,thm:pebbling}. On 6 December 2026 kolinhuang0427 posted a quadratic support bound for
a projection of extended 3-CNF formulas \cite[Lemmas~3--5]{kolinhuang2026extended}. It concerns a
different precise-implication relation, which involves auxiliary extension variables. The same
repository contains a result of 29 November 2026 on the limitations of the simulation of bounded labelled
pebblings \cite{kolinhuang2026bounded}. Jaser and Tor\'an show that the prices of three pebble games
equal the variable space of Nullstellensatz, monomial calculus and polynomial calculus refutations
of pebbling formulas \cite[Section~4]{jaser2026pebble}. A stronger claim in their earlier report
\cite{jaser2024pebble} was withdrawn by the authors.

\paragraph{Formal verification.}
The results of this paper are formalised in Lean~4 with Mathlib.
\Cref{thm:mu,thm:xor,thm:transfer,thm:pebbling,thm:gap,thm:curve,thm:cumulative,cor:gain} and the
lemmas behind them form the batches
\href{https://github.com/clareLab/math/tree/\rev/batches/B0005}{\texttt{B0005}},
\href{https://github.com/clareLab/math/tree/\rev/batches/B0006}{\texttt{B0006}} and
\href{https://github.com/clareLab/math/tree/\rev/batches/B0009}{\texttt{B0009}} of the repository
\cite{clarelab2026math}, published by the author, at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{5858ebd9}}, where the bound $(km)^k$ of
\cref{thm:mu} is the result \texttt{R0017}, \cref{thm:xor,thm:transfer,thm:pebbling,thm:gap} are the
results \texttt{R0018} to \texttt{R0021}, and \cref{thm:curve,thm:cumulative,cor:gain} are the results
\texttt{R0031} to \texttt{R0033}. The Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0002/lean}{\texttt{papers/P0002/lean}} of the
repository of this paper \cite{li2026math} restates these results from the batches and extends them
by the remaining statements of the paper, among them
\cref{thm:constant-space,thm:gt-price,cor:hierarchy} and the lemmas of \cref{sec:hierarchy}, which are
proved there; \cref{app:lean} lists the declarations of
each numbered statement.

\section{Preliminaries}\label{sec:prelim}

Throughout, $\N=\{0,1,2,\dots\}$, all sets of variables, literals, terms, clauses and formulas are
finite, and $x\mmd y=\max(x-y,0)$ denotes truncated subtraction on $\N$. For a statement $S$ we
write $[S]\in\{0,1\}$ for its truth value.

\subsection{Formulas}

\begin{definition}[literals and assignments]\label{def:literal}
The variables are the natural numbers. A \emph{literal} is a pair $\ell=(i,c)$ with $i\in\N$ and
$c\in\{0,1\}$. We write $x_i=(i,1)$, $\neg x_i=(i,0)$, $\var(\ell)=i$, $\sgn(\ell)=c$, and
$\neglit{\ell}=(i,1-c)$ for the complementary literal. An \emph{assignment} is a map
$\alpha\colon\N\to\{0,1\}$, and it \emph{satisfies} $\ell$ if $\alpha(\var\ell)=\sgn\ell$.
\end{definition}

\begin{definition}[terms, clauses and formulas]\label{def:formulas}
A \emph{term} $t$ is a finite set of literals, read as their conjunction, so $\alpha\models t$ if
$\alpha$ satisfies every $\ell\in t$. Its \emph{width} is $|t|$, and it is \emph{consistent} if it
contains no pair $\ell,\neglit\ell$. A \emph{clause} $C$ is a finite set of literals, read as their
disjunction, so $\alpha\models C$ if $\alpha$ satisfies some $\ell\in C$. A clause is \emph{proper}
if it contains no pair $\ell,\neglit\ell$, and $\bot$ denotes the empty clause. A \emph{DNF formula},
briefly a \emph{formula}, is a finite set $\varphi$ of terms, read as their disjunction, so
$\alpha\models\varphi$ if $\alpha\models t$ for some $t\in\varphi$. It is a \emph{$k$-DNF} if every
term has width at most $k$. The empty formula, also written $\bot$, is unsatisfiable. A clause $C$
is identified with the formula $\dnf C=\{\{\ell\}:\ell\in C\}$ of unit terms, and
$\alpha\models\dnf C$ if and only if $\alpha\models C$. A \emph{CNF formula} is a finite set of
clauses. For a set $\Dc$ of formulas or of clauses, $\alpha\models\Dc$ means that $\alpha$ satisfies
every member, and $\Dc\models\varphi$ means that every assignment satisfying $\Dc$ satisfies
$\varphi$. We write $\Vars(\cdot)$ for the set of variables occurring in a literal, term, clause,
formula or set of these.
\end{definition}

\begin{lemma}\label{lem:consistent}
A term is satisfiable if and only if it is consistent. A clause $C$ is proper if and only if some
assignment falsifies every literal of $C$.
\end{lemma}
\begin{proof}
If $\alpha\models t$ then $t$ cannot contain both $\ell$ and $\neglit\ell$. Conversely, if $t$ is
consistent let $\alpha(x)=[(x,1)\in t]$. For $(x,1)\in t$ we get $\alpha(x)=1$, and for $(x,0)\in t$
we have $(x,1)\notin t$, so $\alpha(x)=0$. For clauses, apply this to the term
$\{\neglit\ell:\ell\in C\}$, which is consistent if and only if $C$ is proper and is satisfied
exactly by the assignments falsifying every literal of $C$.
\end{proof}

\subsection{Readouts, blocks and substitution}

\begin{definition}[readouts]\label{def:readout}
A \emph{readout} is a family $\rho=(\rho_i)_{i\in\N}$ of maps $\rho_i\colon\{0,1\}^{\N}\to\{0,1\}$,
and $\rho(\alpha)$ denotes the assignment $i\mapsto\rho_i(\alpha)$. For a clause $C$, whose variables
are now regarded as \emph{block indices}, we write $\alpha\models_\rho C$ if $\rho(\alpha)\models C$.
For a CNF formula $G$, $\alpha\models_\rho G$ means $\alpha\models_\rho C$ for all $C\in G$, and for a
set $\Dc$ of formulas $\Dc\models_\rho G$ means that $\alpha\models_\rho G$ for every
$\alpha\models\Dc$. The \emph{identity readout} is $\mathrm{id}_i(\alpha)=\alpha(i)$, and
$\models_{\mathrm{id}}$ is ordinary satisfaction.
\end{definition}

\begin{definition}[precise implication]\label{def:precise}
A set $\Dc$ of formulas \emph{precisely implies} a CNF formula $G$ under $\rho$ if $\Dc\models_\rho G$
and $\Dc\not\models_\rho \bigl(G\setminus\{C\}\bigr)\cup\{C\setminus\{\ell\}\}$ for every $C\in G$ and
$\ell\in C$.
\end{definition}

By \cref{lem:precise-basic}(b) this is equivalent to the formulation of
\cite{bensasson2011understanding,nordstrom2009minimal}: $\Dc\models_\rho G$ and $\Dc\not\models_\rho U$
for every proper subclause $U\subsetneq C$ of every $C\in G$.

\begin{definition}[blocks, exclusive or, non-authoritarian readouts, substitution]\label{def:blocks}
A \emph{block map} is a map $B$ from $\N$ to finite subsets of $\N$. It is \emph{disjoint on}
$J\subseteq\N$ if $B(i)\cap B(j)=\emptyset$ for distinct $i,j\in J$. For a finite $S\subseteq\N$ let
$\parity_S(\alpha)=\bigl[\,|\{x\in S:\alpha(x)=1\}|\text{ is odd}\,\bigr]$. The \emph{exclusive-or
readout} of $B$ is $(\oplus_B)_i=\parity_{B(i)}$. For $J\subseteq\N$, a readout $\rho$ is
\emph{$k$-non-authoritarian on $J$ with respect to $B$} if for every $i\in J$ the following hold.
\begin{enumerate}
\item (locality) $\rho_i(\alpha)=\rho_i(\gamma)$ whenever $\alpha$ and $\gamma$ agree on $B(i)$.
\item (freeness) For every $y\in\{0,1\}$, every $V\subseteq B(i)$ with $|V|\le k$ and every
$\alpha$ there is $\gamma$ with $\rho_i(\gamma)=y$ and $\gamma|_V=\alpha|_V$.
\end{enumerate}
Let $F$ be a CNF formula. A map $A\mapsto \mathrm{ex}(A)$ from clauses to CNF formulas is a
\emph{substitution for $F$ under $\rho$} if $\alpha\models_\rho A$ holds if and only if
$\alpha\models\mathrm{ex}(A)$, for every $A\in F$ and every $\alpha$. The \emph{substituted formula}
is $\bigcup_{A\in F}\mathrm{ex}(A)$.
\end{definition}

\begin{proposition}[one function on every block]\label{prop:nonauth}
Let $k,r\in\N$, let $J\subseteq\N$ be finite and nonempty, let $f\colon\{0,1\}^r\to\{0,1\}$, let $B$
be a block map with $|B(i)|=r$ and a bijection $e_i$ from $\{1,\dots,r\}$ to $B(i)$ for every
$i\in\N$, and let $\rho_i(\alpha)=f(\alpha\circ e_i)$. Then $\rho$ is $k$-non-authoritarian on $J$
with respect to $B$ if and only if no assignment to at most $k$ of the $r$ inputs of $f$ fixes its
value, that is, for every set $V$ of at most $k$ inputs, every $\gamma\in\{0,1\}^r$ and every
$y\in\{0,1\}$ there is $x\in\{0,1\}^r$ with $f(x)=y$ and $x|_V=\gamma|_V$. If $k\le r$, this holds
if and only if the same holds for every set $V$ of exactly $k$ inputs.
\end{proposition}
\begin{proof}
Locality holds since $\rho_i(\alpha)$ depends only on $\alpha$ on $B(i)$. Freeness at one $i\in J$
transfers to $f$ and back along $e_i$, and $J$ is nonempty. For $k\le r$ every set of at most $k$
inputs lies in a set of exactly $k$ inputs, and a condition for the larger set implies it for the
smaller one.
\end{proof}

The second condition is the definition of a $k$-non-authoritarian function in
\cite{bensasson2011understanding}. The definition allows a different function on every block.

\begin{definition}[canonical encoding]\label{def:encoding}
For a clause $A$ and a block map $B$ let $V_A=\bigcup_{\ell\in A}B(\var\ell)$. For $T\subseteq\N$ let
$\mathbf 1_T$ be the assignment with $\mathbf 1_T(x)=[x\in T]$, and for finite $V$ let
$\chi(V,T)=\{(x,1-\mathbf 1_T(x)):x\in V\}$, the unique clause on $V$ falsified exactly by the
assignments that agree with $\mathbf 1_T$ on $V$. The \emph{canonical encoding} of $A$ under
$(B,\rho)$ is
\[
\Enc_{B,\rho}(A)=\bigl\{\chi(V_A,T): T\subseteq V_A,\ \mathbf 1_T\not\models_\rho A\bigr\}.
\]
We write $A[\oplus_B]=\Enc_{B,\oplus_B}(A)$, and for a set $F$ of clauses
$F[\oplus_B]=\bigcup_{A\in F}A[\oplus_B]$ is the \emph{XOR-substituted formula}.
\end{definition}

For blocks of size $k+1$ this is the substitution with exclusive or of $k+1$ variables, each
substituted clause being expanded canonically into CNF.

\subsection{Derivations and proof systems}

\begin{definition}[derivations]\label{def:derivation}
A proof system is given by a set $\mathrm{Ax}$ of \emph{axioms}, an \emph{inference relation}
$R(\Dc,\varphi)$ between configurations and lines, and an \emph{admissibility} predicate $\Ok$ on
configurations, where a \emph{configuration} is a finite set of lines. A \emph{derivation} from
$\Dc_0$ to $\Dc_T$ consists of configurations $\Dc_0,\Dc_1,\dots,\Dc_T$ with $\Ok(\Dc_t)$ for all
$t\le T$ and of $T$ steps, where the $t$-th step leads from $\Dc_{t-1}$ to $\Dc_t$ and carries one of
the following labels.
\begin{itemize}
\item An \emph{axiom download} of $A$, with $A\in\mathrm{Ax}$ and $\Dc_t=\Dc_{t-1}\cup\{A\}$.
\item An \emph{inference} of $\varphi$, with $R(\Dc_{t-1},\varphi)$ and $\Dc_t=\Dc_{t-1}\cup\{\varphi\}$.
\item An \emph{erasure} of $\varphi$, with $\varphi\in\Dc_{t-1}$ and $\Dc_t=\Dc_{t-1}\setminus\{\varphi\}$.
\end{itemize}
Its number of \emph{downloads} $d$ is the number of steps labelled as downloads, its \emph{length}
$l$ is the number of steps labelled as downloads or inferences, and its \emph{cumulative space} is
$\zeta=\sum_{t=1}^{T}|\Dc_t|$, the sum over all steps, erasures included, of the number of lines in
the configuration produced by the step.
\end{definition}

The labels are part of the derivation. A download or an inference of a line that is already present
leaves the configuration unchanged but is counted, so the sequence of configurations alone does not
determine $d$ and $l$. Erasures are free in the length, so $d\le l$ in every derivation, and
derivations can be concatenated, adding downloads and lengths.

\begin{definition}[semantic and syntactic $\Res{k}$]\label{def:Rk}
Let $Q$ be a CNF formula. Lines are formulas, $\mathrm{Ax}=\{\dnf A:A\in Q\}$, and $\Ok(\Dc)$ holds if
and only if $|\Dc|\le s$ and every term of every formula of $\Dc$ has width at most $k$. The bound
$s$ is the \emph{formula space}. In \emph{semantic $\Res{k}$} the inference relation is
$\Dc\models\varphi$. In \emph{syntactic $\Res{k}$}, writing $T\vee B$ for $\{T\}\cup B$ and
$\neg T=\{\{\neglit\ell\}:\ell\in T\}$, the inferences from $\Dc$ are the following.
\begin{itemize}
\item (cut) $B\cup C$, if $T\vee B\in\Dc$ and $\neg T\cup C\in\Dc$.
\item ($\wedge$-introduction) $(T\cup U)\vee A$, if $T\vee A\in\Dc$ and $U\vee A\in\Dc$.
\item ($\wedge$-elimination) $U\vee A$, if $T\vee A\in\Dc$ and $U\subseteq T$.
\item (weakening) $B$, if $A\in\Dc$ and $A\subseteq B$.
\end{itemize}
A \emph{refutation} of $Q$ is a derivation from $\emptyset$ to a configuration containing the empty
formula $\bot$. The phrase ``$Q$ has a semantic $\Res{k}$ refutation in formula space $s$ with $d$
downloads, length $l$ and cumulative space $\zeta$'' refers to these exact counts.
\end{definition}

\begin{proposition}[restricted semantic systems]\label{prop:subsystem}
Let $R$ be an inference relation such that $R(\Dc,\varphi)$ implies $\Dc\models\varphi$. Every
refutation of $Q$ with inference relation $R$ and with the axioms and the admissibility of
\cref{def:Rk} for $k$ and $s$ is a semantic $\Res{k}$ refutation of $Q$ in formula space $s$ with the same downloads,
length and cumulative space. This holds in particular for the relation that infers $\varphi$ from
$\Dc$ if $\{A,B\}\models\varphi$ for some $A,B\in\Dc$.
\end{proposition}
\begin{proof}
Every step of such a refutation is a step of semantic $\Res{k}$. If $\{A,B\}\models\varphi$ with
$A,B\in\Dc$, then $\Dc\models\varphi$.
\end{proof}

So all lower bounds below hold for such systems. In the system of \cite{krajicek2001weak},
$\wedge$-introduction infers $(T\cup U)\vee A\vee B$ from $T\vee A$ and $U\vee B$.

\begin{proposition}[the system of Kraj\'{\i}\v{c}ek]\label{prop:krajicek}
Call an inference from $\Dc$ a \emph{Kraj\'{\i}\v{c}ek inference} if it is a cut, a
$\wedge$-elimination or a weakening of syntactic $\Res{k}$, or $(T\cup U)\vee(A\cup B)$ with
$T\vee A\in\Dc$ and $U\vee B\in\Dc$. Every syntactic inference from $\Dc$ is a Kraj\'{\i}\v{c}ek
inference from $\Dc$. Every Kraj\'{\i}\v{c}ek inference $\varphi$ from $\Dc$ is a syntactic inference
from $\Dc$, or there are syntactic inferences $X$ and $Y$ from $\Dc$ such that $\varphi$ is a
syntactic inference from $\Dc\cup\{X,Y\}$.
\end{proposition}
\begin{proof}
Syntactic $\wedge$-introduction is the case $A=B$. For the converse take the weakenings
$X=T\vee(A\cup B)$ of $T\vee A$ and $Y=U\vee(A\cup B)$ of $U\vee B$, from which
$\wedge$-introduction infers $(T\cup U)\vee(A\cup B)$.
\end{proof}

\begin{lemma}[syntactic $\Res{1}$]\label{lem:r1}
Let $Q$ be a CNF formula, $k\le k'$ and $s\le s'$.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item Every syntactic $\Res{k}$ derivation in formula space $s$ is a semantic $\Res{k}$ derivation in
formula space $s$ with the same counts, and every semantic or syntactic $\Res{k}$ derivation in
formula space $s$ is a semantic, respectively syntactic, $\Res{k'}$ derivation in formula space $s'$
with the same counts. The same holds for refutations.
\item If every term of a formula $\varphi$ has width at most $1$, then $\varphi=\dnf C$ or
$\varphi=\dnf C\cup\{\emptyset\}$ for a clause $C$. In particular this holds for every line of a
configuration that is admissible for $\Res{1}$.
\item Let every term of every formula of $\Dc$ and of $\varphi$ have width at most $1$, and let
$\varphi$ be a syntactic inference from $\Dc$. Then $\varphi=B\cup C$ with $\{\ell\}\vee B\in\Dc$ and
$\neg\{\ell\}\cup C\in\Dc$ for a literal $\ell$, or $A\subseteq\varphi$ for some $A\in\Dc$, or
$\emptyset\in\varphi$.
\item If $\{\ell\}\vee B=\dnf A$ and $\neg\{\ell\}\cup C=\dnf{A'}$ for clauses $A,A'$, then
$B\cup C=\dnf X$ for a clause $X$ with
$(A\setminus\{\ell\})\cup(A'\setminus\{\neglit\ell\})\subseteq X\subseteq
(A\setminus\{\ell\})\cup(A'\setminus\{\neglit\ell\})\cup\{\ell,\neglit\ell\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Every syntactic inference is sound, and the admissibility of \cref{def:Rk} is monotone in $k$ and
$s$. (2) Every term of $\varphi$ is empty or a single literal. (3) A cut on a term $T$ of width at
most $1$ is the first case if $|T|=1$, and if $T=\emptyset$ its conclusion contains the premise
$\neg T\cup C=C$. A $\wedge$-introduction or $\wedge$-elimination either has a conclusion with the
empty term or reproduces a premise, since all terms involved have width at most $1$. A weakening
contains its premise. (4) The literals of $B\cup C$ are those of $A$ and $A'$, except that $\ell$ is
kept only if $\{\ell\}\in B$ and $\neglit\ell$ only if $\{\neglit\ell\}\in C$.
\end{proof}

\begin{definition}[resolution in variable space]\label{def:resolution}
Let $F$ be a CNF formula. Lines are clauses, $\mathrm{Ax}=F$, and $\Ok(G)$ holds if and only if
$|\Vars(G)|\le s$. The bound $s$ is the \emph{variable space}. The only inference is the resolution
rule: from $A,B\in G$ with $\ell\in A$ and $\neglit\ell\in B$ infer
$(A\setminus\{\ell\})\cup(B\setminus\{\neglit\ell\})$, provided this resolvent is proper. A
resolution refutation is a derivation from $\emptyset$ to a configuration containing $\bot$.
\end{definition}

Resolution in clause space $s$ has the same rule with $\Ok(G)$ if and only if $|G|\le s$.

\begin{proposition}[resolution in clause space]\label{prop:clause-space}
Every resolution refutation of $Q$ in clause space $s$ with $d$ downloads, length $l$ and cumulative
space $\zeta$ gives, by replacing every clause $C$ with $\dnf C$, a semantic $\Res{1}$ refutation of $Q$
in formula space $s$ with $d$ downloads, length $l$ and cumulative space $\zeta$. In particular, for
all $r,n$ with $1\le r\le n$ there is a CNF formula $Q$ with items~1 and~2 of \cref{thm:curve} for
which items~3 and~4(a) of \cref{thm:curve} hold with $C=549$ for resolution refutations of $Q$ in
clause space $s$ in place of semantic $\Res{1}$ refutations in formula space $s$, and if moreover
$rn\ge3$ the same holds for items~3 and~4(a) of \cref{thm:cumulative}.
\end{proposition}
\begin{proof}
The map $C\mapsto\dnf C$ is injective and preserves the number of lines, a resolvent is implied by its
premises, and every term of $\dnf C$ has width $1$.
\end{proof}

\begin{definition}[resolution with weakening]\label{def:resweak}
\emph{Resolution with weakening} has the axioms and the admissibility of $\Res{1}$, and its
inferences from $\Dc$ are $\dnf{B\cup C}$ if $\dnf{B\cup\{\ell\}}\in\Dc$ and
$\dnf{C\cup\{\neglit\ell\}}\in\Dc$, a \emph{cut on one literal} between two clauses, and $\dnf B$ if
$\dnf A\in\Dc$ and $A\subseteq B$, a \emph{weakening}, for clauses $A,B,C$ and a literal $\ell$.
\end{definition}

Every inference of resolution with weakening is a syntactic $\Res{1}$ inference, and every line of a
derivation from $\emptyset$ in it is $\dnf C$ for a clause $C$.

\begin{lemma}[removing the empty term]\label{lem:r1-clean}
Every syntactic $\Res{1}$ refutation of $Q$ in formula space $s$ with $d$ downloads, length $l$ and
cumulative space $\zeta$ can be turned into a refutation of $Q$ in resolution with weakening, in which
every line is a clause and every inference is a cut on one literal between two clauses or a
weakening, in formula space $s$ with $d$ downloads, length at most $l$ and cumulative space at most
$\zeta$. In particular the upper bounds of \cref{thm:gap,thm:curve,thm:cumulative,cor:gain,cor:range}
are attained by resolution with weakening.
\end{lemma}
\begin{proof}
Erase from every configuration the lines that contain the empty term. Configurations do not grow, so
the formula space and the cumulative space do not increase. Downloads $\dnf A$ do not contain the
empty term, and neither does $\bot$, so all downloads and the final $\bot$ are kept. A step whose line
contains the empty term is dropped together with its erasure, and it is not a download. By
\cref{lem:r1}(2) every remaining line is $\dnf C$ for a clause $C$. By \cref{lem:r1}(3) every remaining
inference $\varphi$ either is a cut on a one-literal term $\{\ell\}$ whose premises
$\{\ell\}\vee B$ and $\neg\{\ell\}\cup C$ are free of the empty term because $\varphi=B\cup C$ is,
and then it is a cut on one literal between two clauses, or contains a premise $A$, which is then free
of the empty term, and then it is a weakening of $A$. The upper bounds of the named results are
attained by syntactic $\Res{1}$ refutations, and of \cref{thm:gap} also directly by
\cref{prop:constants}.
\end{proof}

\subsection{Pebbling}

\begin{definition}[graphs and the black-white pebble game]\label{def:pebbling}
A \emph{graph} $G=(V,z,\pred)$ consists of a finite $V\subseteq\N$, a \emph{target} $z\in V$ and a
map $\pred$ from $\N$ to finite subsets of $\N$ such that $\pred(v)\subseteq V$ and $v\notin\pred(v)$
for every $v\in V$. The target need not be a sink, acyclicity is not assumed, and the values of
$\pred$ outside $V$ affect neither the game nor the pebbling formula below. A \emph{pebble
configuration} is a pair $(O,K)$ with $K\subseteq O\subseteq V$, where $O$ is the set of pebbled
vertices, $K$ the set of black ones and $O\setminus K$ the set of white ones. With $s$ pebbles the
moves are the following.
\begin{enumerate}
\item Place a white pebble on $v\in V\setminus O$, provided $|O\cup\{v\}|\le s$.
\item Place a black pebble on $v\in V\setminus O$, provided $\pred(v)\subseteq O$ and
$|O\cup\{v\}|\le s$.
\item Remove a white pebble from $v\in O\setminus K$, provided $\pred(v)\subseteq O$.
\item Remove a black pebble from $v\in K$.
\end{enumerate}
A \emph{complete pebbling of $G$ with $s$ pebbles in $t$ moves} is a sequence of $t$ moves leading
from $(\emptyset,\emptyset)$ to $(\{z\},\{z\})$. The \emph{pebbling formula} of $G$ is
$\Peb_G=\{\{\neg x_z\}\}\cup\{A_v:v\in V\}$ with $A_v=\{x_v\}\cup\{\neg x_u:u\in\pred(v)\}$.
\end{definition}

On cyclic graphs the pebbling formula can be satisfiable, and then every statement about its
refutations is vacuous. This happens when the target depends on a directed cycle.

\begin{proposition}[satisfiable pebbling formulas]\label{prop:cyclic}
Let $G=(V,z,\pred)$ be a graph and let $S\subseteq\N$ be a finite set with $z\in S$ such that every
$v\in S$ has a predecessor $u\in\pred(v)\cap S$. Then the assignment that makes $x_v$ false exactly for
$v\in S$ satisfies $\Peb_G$. If some assignment satisfies a CNF formula $Q$, then for all $k,s$ and
every inference relation $R$ such that $R(\Dc,\varphi)$ implies $\Dc\models\varphi$, $Q$ has no
refutation with inference relation $R$ and the axioms and the admissibility of \cref{def:Rk} for $k$
and $s$. For
instance, for $V=\{z,u\}$, $\pred(z)=\{u\}$ and $\pred(u)=\{z\}$ the assignment that makes every
variable false satisfies $\Peb_G$, and $\Peb_G$ has no semantic $\Res{k}$ refutation.
\end{proposition}
\begin{proof}
The clause $\{\neg x_z\}$ is satisfied as $z\in S$. For $v\in S$ the clause $A_v$ is satisfied by
$\neg x_u$ for a predecessor $u\in S$ of $v$, and for $v\notin S$ by $x_v$. Every line of a
refutation as in the second claim is satisfied by the given assignment, by induction along the
derivation, while $\bot$ is not. In the example take $S=V$.
\end{proof}

\begin{lemma}\label{lem:play-valid}
Every pebble configuration $(O,K)$ reachable with $s$ pebbles satisfies $K\subseteq O\subseteq V$
and $|O|\le s$.
\end{lemma}
\begin{proof}
Induction on the moves. Placements check $|O\cup\{v\}|\le s$ and $v\in V$, removals shrink $O$, and
a black removal also removes $v$ from $O$.
\end{proof}

\begin{definition}[black-white pebbling price]\label{def:bwpeb}
The \emph{black-white pebbling price} $\BW(G)$ is the least $s$ such that $G$ has a complete
pebbling with $s$ pebbles, and $\infty$ if $G$ has no complete pebbling.
\end{definition}

\begin{lemma}[ending with the empty configuration]\label{lem:bwpeb-note}
If $G$ has a complete pebbling with $s$ pebbles in $t$ moves, then there is a sequence of $t+1$
moves with $s$ pebbles that starts and ends with the empty configuration and has the target
pebbled at some point.
\end{lemma}
\begin{proof}
Remove the last black pebble.
\end{proof}

The pebble game of \cite[Definition~3.11]{bensasson2011understanding} also starts from the empty
configuration and ends with a single black pebble on the target and nothing else. In the convention
of \cite[Definition~1]{alwen2017cumulative} a pebbling starts and ends with the empty configuration
and pebbles the target at some point. Let $\BW^\circ(G)$ be the least $s$ such that there is a
sequence of moves with $s$ pebbles that starts and ends with the empty configuration and has the
target pebbled at some point, and $\infty$ if there is none.

\begin{corollary}[pebblings that end empty]\label{cor:bwpeb-roundtrip}
For every graph $G$ we have $\BW^\circ(G)\le\BW(G)$. If $k\ge1$, $B$ is as in \cref{thm:pebbling}
and $\Peb_G[\oplus_B]$ has a semantic $\Res{k}$ refutation in formula space $s$, then
$\BW^\circ(G)\le2\bigl(1+k+k\,2^{k+1}\bigr)^{k-1}s^{k}+1$.
\end{corollary}
\begin{proof}
The first claim is \cref{lem:bwpeb-note}, and the second follows with \cref{cor:bwpeb}.
\end{proof}

\section{Minimal unsatisfiability and precise implication}\label{sec:precise}

\subsection{A warm-up: minimally unsatisfiable \texorpdfstring{$k$}{k}-DNF sets}\label{sec:warmup}

This subsection proves \cref{thm:mu}, the conjecture of Nordstr\"om and Razborov
\cite[Conjecture~1]{nordstrom2009minimal} with the bound $(km)^k$. The conjecture was proved and
formalised in Lean by kolinhuang0427 on 28 November 2026 \cite{kolinhuang2026open}, with a bound
that is smaller than that of \cref{thm:mu} for all $k,m\ge1$ (\cref{prop:kh-compare}), and the truncation of the hitting tree
at depth $k-1$ (\cref{lem:heads}) is the idea of their proof. The proof given here is an alternative
route, included because it introduces the truncation argument that \cref{sec:projection} carries
over to blocks for precise implication. The remaining one-literal tails are bounded here by a sign
vector in the kernel of a linear map (\cref{lem:balanced,lem:tail}) in place of the generalised
Tarsi-Hall elimination of \cite{kolinhuang2026open}. The vector $w$ of \cref{lem:balanced} satisfies
$\sum_{\ell\in\Lambda_e}(2\sgn(\ell)-1)\,w(\var\ell)=0$ for every bucket $\Lambda_e$, that is, it is a
balanced linear autarky of the clause set formed by the buckets in the sense of Kullmann
\cite[Section~7.1 and Lemma~7.1]{kullmann2006constraint}, and the contribution here is its application
to the buckets of \cref{lem:tail}. The rest of the paper does not use this subsection.

\begin{proposition}[comparison of the bounds]\label{prop:kh-compare}
For all $k,m\ge1$, with $B=k(m-1)$ and $0^0=1$,
\[
m\sum_{j=1}^{k-1}B^j+\max\bigl(0,mB^{k-1}-1\bigr)<km\bigl(k(m-1)+1\bigr)^{k-1}.
\]
\end{proposition}
\begin{proof}
Each $B^j$ with $1\le j\le k-1$ is at most $(B+1)^{k-1}$, so the sum is at most $m(k-1)(B+1)^{k-1}$.
Moreover $\max(0,mB^{k-1}-1)<m(B+1)^{k-1}$, since $m(B+1)^{k-1}\ge1$ and $m(B+1)^{k-1}\ge mB^{k-1}$.
Adding gives the claim, as $k(m-1)+1=B+1$.
\end{proof}

\begin{definition}[minimal unsatisfiability]\label{def:mu}
A finite set $\Dc$ of formulas is \emph{minimally unsatisfiable} if (i) no assignment satisfies
every formula of $\Dc$, and (ii) for every $\varphi\in\Dc$, every $t\in\varphi$ and every term
$u\subsetneq t$, the set $\bigl(\Dc\setminus\{\varphi\}\bigr)\cup\bigl\{(\varphi\setminus\{t\})\cup\{u\}\bigr\}$
is satisfiable.
\end{definition}

\begin{theorem}[minimally unsatisfiable $k$-DNF sets]\label{thm:mu}
Let $k\ge1$ and let $\Dc$ be a finite set of $k$-DNF formulas in which every term is consistent. If
$\Dc$ is minimally unsatisfiable, then, with $m=|\Dc|$,
\[
|\Vars(\Dc)|\le k\,m\,\bigl(k(m\mmd1)+1\bigr)^{k-1}\le (km)^k .
\]
\end{theorem}

The consistency hypothesis cannot be dropped.

\begin{proposition}[inconsistent terms]\label{prop:consistency-needed}
For every $N\in\N$ the set consisting of the single formula $\bigl\{\{x_i,\neg x_i\}:1\le i\le N\bigr\}$
is minimally unsatisfiable and has $N$ variables. Consequently neither inequality of \cref{thm:mu}
holds for all $k\ge1$ and all minimally unsatisfiable sets of $k$-DNF formulas without the hypothesis
that every term is consistent.
\end{proposition}
\begin{proof}
The formula, the disjunction of the terms $x_i\wedge\neg x_i$, is unsatisfiable, and replacing any of
its terms by a proper subterm makes it satisfiable. So it is minimally unsatisfiable in the sense of
\cref{def:mu}, with $m=1$ and $N$ variables. For $k=2$ and $N=5$ the two bounds of \cref{thm:mu} are
$2$ and $4$, both less than $5$.
\end{proof}

\begin{definition}[deletion-critical family]\label{def:critical}
A family $(\varphi_i)_{i\in I}$ of formulas indexed by a finite set $I$ is \emph{deletion-critical}
if (a) every term of every $\varphi_i$ is satisfiable, (b) no assignment satisfies all $\varphi_i$,
and (c) for every $i\in I$, $t\in\varphi_i$ and $\ell\in t$ there is an assignment $\alpha$ with
$\alpha\models t\setminus\{\ell\}$ and $\alpha\models\varphi_j$ for every $j\ne i$.
\end{definition}

\begin{lemma}\label{lem:mu-critical}
Let $\Dc$ be minimally unsatisfiable with all terms consistent. Then the family
$(\varphi)_{\varphi\in\Dc}$ is deletion-critical.
\end{lemma}
\begin{proof}
Condition (a) is \cref{lem:consistent} and (b) is part (i) of \cref{def:mu}. For (c) let
$\varphi\in\Dc$, $t\in\varphi$, $\ell\in t$ and $u=t\setminus\{\ell\}\subsetneq t$. By part (ii)
some $\alpha$ satisfies every formula of $(\Dc\setminus\{\varphi\})\cup\{\varphi'\}$ with
$\varphi'=(\varphi\setminus\{t\})\cup\{u\}$. So $\alpha\models\psi$ for all $\psi\in\Dc$ with
$\psi\ne\varphi$, and $\alpha\models v$ for some $v\in\varphi'$. If $v=u$ we are done. Otherwise
$v\in\varphi$, so $\alpha$ satisfies all of $\Dc$, contradicting (i).
\end{proof}

\begin{lemma}[cut sets]\label{lem:cutset}
Let $(\varphi_i)_{i\in I}$ be deletion-critical with $|I|=m$ and all terms of width at most $r$. For
every $i\in I$ and every term $p$ there is a set $A$ of literals with $|A|\le(m\mmd1)r$ such that
every $t\in\varphi_i$ with $p\subsetneq t$ contains a literal of $A\setminus p$.
\end{lemma}
\begin{proof}
If no $t\in\varphi_i$ strictly contains $p$, take $A=\emptyset$. Otherwise fix such a $t$ and
$\ell\in t\setminus p$, and let $\alpha$ be given by (c) for $(i,t,\ell)$. Since
$p\subseteq t\setminus\{\ell\}$ we have $\alpha\models p$. For each $j\ne i$ choose $t_j\in\varphi_j$
with $\alpha\models t_j$, and let $A=\{\neglit q: q\in t_j \text{ for some } j\ne i\}$. Then
$|A|\le(m-1)r=(m\mmd1)r$, where $m\ge1$ as $i\in I$.

Let $u\in\varphi_i$ and suppose that $u$ contains no literal of $A\setminus p$. Choose $\beta\models u$
by (a) and define $\gamma(x)=\beta(x)$ for $x\in\Vars(u)$ and $\gamma(x)=\alpha(x)$ otherwise. Then
$\gamma\models u$, hence $\gamma\models\varphi_i$. Let $j\ne i$ and $q\in t_j$. If
$\var q\notin\Vars(u)$ then $\gamma(\var q)=\alpha(\var q)=\sgn q$. If $\var q=\var v$ for some
$v\in u$, then $\gamma(\var q)=\sgn v$. If $\sgn v\ne\sgn q$ then $v=\neglit q\in A$, so by assumption
$v\in p$, whence $\alpha(\var q)=\sgn v$ (as $\alpha\models p$) and also $\alpha(\var q)=\sgn q$ (as
$\alpha\models t_j$), a contradiction. Hence $\gamma\models t_j$ for all $j\ne i$, and $\gamma$
satisfies every $\varphi_j$, contradicting (b).
\end{proof}

\begin{lemma}[heads]\label{lem:heads}
Let $\Phi$ be a set of terms and $b\in\N$, and suppose that for every term $p$ there is a set $A_p$
of at most $b$ literals such that every $t\in\Phi$ with $p\subsetneq t$ contains a literal of
$A_p\setminus p$. Then for every $j\in\N$ there is a set $H_j$ of at most $(b+1)^j$ terms, each of
size at most $j$, such that every $t\in\Phi$ has some $p\in H_j$ with $p\subseteq t$ and ($p=t$ or
$|p|=j$). Consequently, if $r\ge1$ and all terms of $\Phi$ have width at most $r$, there is a set
$H$ of at most $(b+1)^{r-1}$ terms of size at most $r-1$ such that every $t\in\Phi$ has $p\in H$
with $p\subseteq t$ and $|t\setminus p|\le1$.
\end{lemma}
\begin{proof}
Induction on $j$. Take $H_0=\{\emptyset\}$. Given $H_j$, let
$H_{j+1}=\bigcup_{p\in H_j}\bigl(\{p\}\cup\{p\cup\{\ell\}:\ell\in A_p\}\bigr)$. Each $p$ contributes
at most $b+1$ terms, so $|H_{j+1}|\le(b+1)|H_j|\le(b+1)^{j+1}$, and all its terms have size at most
$j+1$. Let $t\in\Phi$ and $p\in H_j$ with $p\subseteq t$ and ($p=t$ or $|p|=j$). If $p=t$ then
$p\in H_{j+1}$ works. Otherwise $|p|=j$ and $p\subsetneq t$, so some $\ell\in A_p\cap t$ has
$\ell\notin p$. Then $p\cup\{\ell\}\in H_{j+1}$, $p\cup\{\ell\}\subseteq t$ and $|p\cup\{\ell\}|=j+1$.
For the consequence take $H=H_{r-1}$. If $p=t$ then $|t\setminus p|=0$, and if $|p|=r-1$ then
$|t\setminus p|=|t|-(r-1)\le1$.
\end{proof}

\begin{lemma}[sign vector in a kernel]\label{lem:balanced}
Let $\beta$ be a finite index set, $(\Lambda_e)_{e\in\beta}$ finite sets of literals, and $V$ a
finite set of variables with $|\beta|<|V|$. There is $w\colon\N\to\Q$ with $w(x)=0$ for $x\notin V$
and $w(x)\ne0$ for some $x\in V$ and $\sum_{\ell\in\Lambda_e}(2\sgn(\ell)-1)\,w(\var\ell)=0$ for every
$e\in\beta$, such that whenever $\Lambda_e$ contains a literal $\ell$ with $w(\var\ell)\ne0$, it contains
a literal $(x,c)$ with $w(x)\ne0$ and $c=[w(x)>0]$.
\end{lemma}
\begin{proof}
For $\ell=(x,c)$ put $\varepsilon(\ell)=+1$ if $c=1$ and $\varepsilon(\ell)=-1$ if $c=0$. Consider the
$\Q$-linear map $L\colon\Q^V\to\Q^\beta$ given by
$(Lv)_e=\sum_{\ell\in\Lambda_e}\varepsilon(\ell)\,v(\var\ell)$, where $v(x)$ is read as $0$ for
$x\notin V$. As $\dim\Q^V=|V|>|\beta|=\dim\Q^\beta$, $L$ is not injective and there is $v\ne0$ with
$Lv=0$. Let $w=v$ on $V$ and $w=0$ off $V$. As $\varepsilon(\ell)=2\sgn(\ell)-1$, the sum
$\sum_{\ell\in\Lambda_e}(2\sgn(\ell)-1)\,w(\var\ell)$ is $(Lv)_e=0$ for every $e\in\beta$. If $\ell\in\Lambda_e$ has $w(\var\ell)\ne0$, then the
summands $\varepsilon(\ell')w(\var\ell')$ for $\ell'\in\Lambda_e$ sum to $0$ and one of them is
nonzero, so one of them is strictly positive, say for $\ell'=(x,c)$. Then $w(x)\ne0$. If $c=1$ then $w(x)>0$, and
if $c=0$ then $w(x)<0$. In both cases $c=[w(x)>0]$.
\end{proof}

\begin{lemma}[tail bound]\label{lem:tail}
Let $(\varphi_i)_{i\in I}$ be deletion-critical and let $(H_i)_{i\in I}$ be sets of terms such that
every $t\in\varphi_i$ has some $p\in H_i$ with $p\subseteq t$ and $|t\setminus p|\le1$. Then
\[
\Bigl|\Vars\bigl((\varphi_i)_i\bigr)\setminus\Vars\bigl((H_i)_i\bigr)\Bigr|\le\sum_{i\in I}|H_i|.
\]
\end{lemma}
\begin{proof}
Let $V$ be the set on the left and suppose $|V|>\sum_i|H_i|$. Let
$\beta=\{(i,p):i\in I,p\in H_i\}$, so $|\beta|=\sum_i|H_i|<|V|$, and for $(i,p)\in\beta$ let the
\emph{bucket} be $\Lambda_{i,p}=\{\ell\notin p: p\cup\{\ell\}\in\varphi_i\}$. Let $w$ be given by
\cref{lem:balanced}. Since $w$ vanishes outside $V$, every variable of every term in
$\bigcup_iH_i$ has weight $0$.

Choose $v\in V$ with $w(v)\ne0$. Then $v=\var\ell$ for some $\ell\in t\in\varphi_i$. Let $\alpha$ be
given by (c) for $(i,t,\ell)$ and define $\gamma(x)=\alpha(x)$ if $w(x)=0$ and $\gamma(x)=[w(x)>0]$
otherwise.

\emph{Claim.} If $u\in\varphi_j$ and $\alpha(\var q)=\sgn q$ for every $q\in u$ with $w(\var q)=0$,
then $\gamma\models\varphi_j$. If every $q\in u$ has $w(\var q)=0$ then $\gamma=\alpha$ on $\Vars(u)$
and $\gamma\models u$. Otherwise let $q\in u$ with $w(\var q)\ne0$ and take $p\in H_j$ with
$p\subseteq u$ and $|u\setminus p|\le1$. Variables of $p$ have weight $0$, so $q\notin p$, hence
$u=p\cup\{q\}$ and $q\in\Lambda_{j,p}$. By \cref{lem:balanced} there is $y=(x,c)\in\Lambda_{j,p}$ with
$w(x)\ne0$ and $c=[w(x)>0]$, so $\gamma$ satisfies $y$. Moreover $p\cup\{y\}\in\varphi_j$, and every
$e\in p$ satisfies $w(\var e)=0$ and $e\in u$, so $\gamma(\var e)=\alpha(\var e)=\sgn e$. Hence
$\gamma\models p\cup\{y\}$ and the claim follows.

Apply the claim to $u=t$ for $j=i$. If $q\in t$ and $w(\var q)=0$ then $q\ne\ell$ (since
$w(\var\ell)\ne0$), so $q\in t\setminus\{\ell\}$ and $\alpha$ satisfies $q$. For $j\ne i$ apply it
to a term of $\varphi_j$ satisfied by $\alpha$. Thus $\gamma$ satisfies every $\varphi_j$,
contradicting (b).
\end{proof}

\begin{theorem}[variable bound]\label{thm:variable-bound}
Let $(\varphi_i)_{i\in I}$ be deletion-critical, $|I|=m$, $r\ge1$, and all terms of width at most
$r$. Then $|\Vars((\varphi_i)_i)|\le r\,m\,\bigl((m\mmd1)r+1\bigr)^{r-1}$.
\end{theorem}
\begin{proof}
By \cref{lem:cutset}, for each $i$ the set $\varphi_i$ satisfies the hypothesis of \cref{lem:heads}
with $b=(m\mmd1)r$. Let $H_i$ be the resulting set. Then $|H_i|\le((m\mmd1)r+1)^{r-1}$, its terms
have size at most $r-1$, and every $t\in\varphi_i$ has $p\in H_i$ with $p\subseteq t$ and
$|t\setminus p|\le1$. Hence $|\Vars((H_i)_i)|\le(r-1)\sum_i|H_i|$, and by \cref{lem:tail}
\[
|\Vars((\varphi_i)_i)|\le\sum_i|H_i|+(r-1)\sum_i|H_i|=r\sum_i|H_i|\le r\,m\,((m\mmd1)r+1)^{r-1}.
\qedhere
\]
\end{proof}

\begin{proof}[Proof of \cref{thm:mu}]
By \cref{lem:mu-critical} the family indexed by $\Dc$ itself is deletion-critical, its variables are
$\Vars(\Dc)$, and \cref{thm:variable-bound} with $r=k$ gives the first inequality. If $m=0$ both
bounds equal $0$. If $m\ge1$ then $k(m-1)+1\le km$ because $k\ge1$, so
$km(k(m-1)+1)^{k-1}\le km(km)^{k-1}=(km)^k$.
\end{proof}

\subsection{The projection lemma for \texorpdfstring{$k$}{k}-DNF formulas over cells}\label{sec:projection}

This subsection proves the main tool for \cref{thm:xor,thm:transfer,thm:pebbling}, the projection
lemma (\cref{thm:projection}). Variables are grouped into cells, and each cell carries a label
computed from its variables, such as the parity of a block.

\begin{definition}[cell partitions, support, agreement]\label{def:cells}
A \emph{cell partition} consists of a set $\mathcal C$ of \emph{cell names} and a map
$o\colon\N\to\mathcal C$ whose fibres $C_b=o^{-1}(b)$ are finite. For a term $t$ let
$\sigma(t)=\{o(\var\ell):\ell\in t\}$ be its \emph{support}, so $|\sigma(t)|\le|t|$. For an
assignment $\alpha$ and $S\subseteq\mathcal C$, the term $t$ \emph{agrees with $\alpha$ on $S$} if
every $\ell\in t$ with $o(\var\ell)\in S$ is satisfied by $\alpha$. We write $\fan(r,M)=1+M+M2^r$.
\end{definition}

\begin{definition}[plans and certificates]\label{def:plan}
Let $\Phi$ be a set of terms, $\alpha$ an assignment, $P,R$ sets of cells and $k,M\in\N$. A
\emph{$(k,M)$-plan for $\Phi$ at $\alpha$ relative to $(P,R)$} is a set $Z\subseteq P\cup R$ of at
most $k$ cells such that for every set $Y$ of at most $M$ cells there is a consistent $t\in\Phi$ that
agrees with $\alpha$ on $Z\cap P$ and satisfies $\sigma(t)\cap Y\subseteq Z$. Let $\Delta,\Gamma$ be
sets of cells and $\Hc$ a finite set of sets of cells. The pair $(\Gamma,\Hc)$ is a
\emph{$(k,M)$-certificate for $\Phi$ over $\Delta$} if there is a $(k,M)$-plan for $\Phi$ at
$\alpha$ relative to $(P,R)$ for all $\alpha,P,R$ with the following properties.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $\Delta\cup\Gamma\subseteq P$.
\item Every $U\in\Hc$ satisfies $U\subseteq P$ or $(U\cap R)\setminus P\ne\emptyset$.
\item Every term of $\Phi$ agrees with $\alpha$ on $\Delta$.
\item $\alpha\models t$ for some $t\in\Phi$.
\end{enumerate}
\end{definition}

A plan for $\Phi$ is also a plan for every $\Phi'\supseteq\Phi$. If $t\in\Phi$ is consistent,
$|t|\le k$, $t$ agrees with $\alpha$ on $P$ and $\sigma(t)\subseteq P\cup R$, then $Z=\sigma(t)$ is a
$(k,M)$-plan for every $M$, witnessed by $t$ itself for every $Y$.

\begin{lemma}[leaf certificates]\label{lem:leaf}
Let all terms of $\Phi$ be consistent of width at most $k$, and suppose $|\sigma(t)\setminus\Delta|\le1$
for every $t\in\Phi$. Then $\bigl(\emptyset,\{U_\Phi\}\bigr)$ with
$U_\Phi=\bigcup_{t\in\Phi}(\sigma(t)\setminus\Delta)$ is a $(k,M)$-certificate for $\Phi$ over
$\Delta$, for every $M$.
\end{lemma}
\begin{proof}
Let $\alpha,P,R$ satisfy (i)--(iv). If $U_\Phi\subseteq P$, let $t\in\Phi$ with $\alpha\models t$.
Then $t$ agrees with $\alpha$ everywhere, and $\sigma(t)\subseteq \Delta\cup U_\Phi\subseteq P$, so
$\sigma(t)$ is a plan. Otherwise there is $b\in U_\Phi\cap R$ with $b\notin P$, and
$b\in\sigma(t')\setminus\Delta$ for some $t'\in\Phi$. As $|\sigma(t')\setminus\Delta|\le1$ we get
$\sigma(t')\subseteq \Delta\cup\{b\}\subseteq P\cup R$. If $\ell\in t'$ has $o(\var\ell)\in P$ then
$o(\var\ell)\ne b$, so $o(\var\ell)\in\Delta$ and $\alpha$ satisfies $\ell$ by (iii). So $t'$ agrees
with $\alpha$ on $P$ and $\sigma(t')$ is a plan.
\end{proof}

\begin{lemma}[certificate tree]\label{lem:tree}
Assume $|C_b|\le r$ for all cells $b$. Let $M,j\in\N$, let $\Delta$ be a set of cells and $\Phi$ a set
of consistent terms of width at most $k$ with $|\Delta|+j\le k$ and $|\sigma(t)\setminus\Delta|\le j+1$
for all $t\in\Phi$. Then there is a $(k,M)$-certificate $(\Gamma,\Hc)$ for $\Phi$ over $\Delta$ with
$|\Gamma|+|\Hc|\le\fan(r,M)^j$.
\end{lemma}
\begin{proof}
Induction on $j$, for all $\Delta$ and $\Phi$. For $j=0$ use \cref{lem:leaf}, which gives
$|\Gamma|+|\Hc|=1$. Let $j\ge0$ and assume the hypotheses for $j+1$.

\emph{Case 1.} For every set $Y$ of at most $M$ cells some $t\in\Phi$ has
$\sigma(t)\cap Y\subseteq \Delta$. Then $(\emptyset,\emptyset)$ is a certificate. Given (i)--(iv),
$Z=\Delta$ is a plan, since $|\Delta|\le k-(j+1)\le k$, $\Delta\subseteq P$, and the term $t$ given
for $Y$ is consistent, agrees with $\alpha$ on $\Delta\cap P=\Delta$ by (iii), and has
$\sigma(t)\cap Y\subseteq\Delta$.

\emph{Case 2.} There is a set $T$ of at most $M$ cells such that every $t\in\Phi$ has a cell in
$(\sigma(t)\cap T)\setminus \Delta$. Let $\mathcal J=\{(b,S):b\in T\setminus \Delta,\ S\subseteq C_b\}$,
so $|\mathcal J|\le M2^r$. For $u=(b,S)\in\mathcal J$ let $\Delta_u=\Delta\cup\{b\}$ and let $\Phi_u$
consist of the $t\in\Phi$ with $b\in\sigma(t)$ such that every $\ell\in t$ with $o(\var\ell)=b$ has
$\sgn\ell=[\var\ell\in S]$. For $t\in\Phi_u$ we have $b\in\sigma(t)\setminus \Delta$, so
$|\sigma(t)\setminus \Delta_u|=|\sigma(t)\setminus \Delta|-1\le j+1$, and $|\Delta_u|+j\le|\Delta|+(j+1)\le k$.
By induction there are certificates $(\Gamma_u,\Hc_u)$ for $\Phi_u$ over $\Delta_u$ with
$|\Gamma_u|+|\Hc_u|\le\fan(r,M)^j$. Put $\Gamma=T\cup\bigcup_u\Gamma_u$ and $\Hc=\bigcup_u\Hc_u$.
Writing $f=\fan(r,M)$ and using $f^j\ge1$,
\[
|\Gamma|+|\Hc|\le M+M2^r f^j\le f^j+Mf^j+M2^rf^j=f^{j+1}.
\]
Let $\alpha,P,R$ satisfy (i)--(iv) for $(\Gamma,\Hc)$ over $\Delta$, and let $t\in\Phi$ with
$\alpha\models t$. Choose $b\in(\sigma(t)\cap T)\setminus \Delta$, put $S=\{x\in C_b:\alpha(x)=1\}$
and $u=(b,S)$. Since $\alpha\models t$, every literal of $t$ in cell $b$ has sign
$\alpha(\var\ell)=[\var\ell\in S]$, so $t\in\Phi_u$. We check (i)--(iv) for $(\Gamma_u,\Hc_u)$ over
$\Delta_u$. First $\Delta_u\subseteq P$ since $b\in T\subseteq \Gamma\subseteq P$, and
$\Gamma_u\subseteq \Gamma\subseteq P$. Next $\Hc_u\subseteq\Hc$. A term $y\in\Phi_u$ agrees with
$\alpha$ on $\Delta$ by (iii) for $\Phi$, and on $\{b\}$ because its literals in cell $b$ have sign
$[\var\ell\in S]=\alpha(\var\ell)$. Finally $\alpha\models t\in\Phi_u$. So there is a plan for
$\Phi_u$, which is a plan for $\Phi\supseteq\Phi_u$.
\end{proof}

The proof of the next lemma is the deficiency argument behind Tarsi's lemma \cite{aharoni1986minimal},
used in the same way in \cite[proof of Lemma~4.7]{bensasson2011understanding} and
\cite{kolinhuang2026open}.

\begin{lemma}[Hall protection]\label{lem:hall}
Let $I$ be finite, $(U_i)_{i\in I}$ finite sets and $P_0$ a finite set. There are a set
$P\supseteq P_0$ with $|P|\le|P_0|+|I|$ and pairwise disjoint sets $(R_i)_{i\in I}$ such that for
every $i$, $U_i\subseteq P$ or $(U_i\cap R_i)\setminus P\ne\emptyset$.
\end{lemma}
\begin{proof}
For $Y\subseteq I$ let $N(Y)=P_0\cup\bigcup_{i\in Y}U_i$ and $\mathrm{sc}(Y)=|Y|-|N(Y)|\in\mathbb Z$.
Choose $Y$ maximising $\mathrm{sc}$ and put $P=N(Y)$. From $\mathrm{sc}(Y)\ge\mathrm{sc}(\emptyset)=
-|P_0|$ we get $|P|\le|Y|+|P_0|\le|I|+|P_0|$. For $i\notin Y$ let $U_i'=U_i\setminus P$. For every
$S\subseteq I\setminus Y$ we have $N(S\cup Y)\subseteq P\cup\bigcup_{i\in S}U'_i$, hence
$|N(S\cup Y)|\le|P|+|\bigcup_SU_i'|$, while maximality gives $|S|+|Y|-|N(S\cup Y)|\le|Y|-|P|$.
Together, $|S|\le|\bigcup_{i\in S}U_i'|$. By Hall's theorem there is an injective $f$ on
$I\setminus Y$ with $f(i)\in U'_i$. Put $R_i=\{f(i)\}$ for $i\notin Y$ and $R_i=\emptyset$ for
$i\in Y$. The $R_i$ are pairwise disjoint. For $i\in Y$ we have $U_i\subseteq N(Y)=P$, and for
$i\notin Y$ we have $f(i)\in(U_i\cap R_i)\setminus P$.
\end{proof}

\begin{lemma}[allocation]\label{lem:allocate}
Let $I$ be finite with $|I|=m$, let $Z_i$ for $i\in I$ be sets with $|Z_i|\le k$, and let
$\mathrm{good}(i,X)$ be a predicate on $i\in I$ and finite sets $X$. Suppose that for every $i$ and
every set $Y$ with $|Y|\le mk$ there is $X$ with $\mathrm{good}(i,X)$, $|X|\le k$ and
$X\cap Y\subseteq Z_i$. Then there are $X_i$ with $\mathrm{good}(i,X_i)$ for all $i$ and
$X_i\cap X_j\subseteq Z_i\cap Z_j$ for all $i\ne j$.
\end{lemma}
\begin{proof}
Enumerate $I=\{i_1,\dots,i_m\}$. We construct $(X^{(n)}_i)_{i\in I}$ for $n=0,\dots,m$ such that
$|X^{(n)}_i|\le k$ for all $i$, $\mathrm{good}(i,X^{(n)}_i)$ for $i\in\{i_1,\dots,i_n\}$,
$X^{(n)}_i=Z_i$ for the other $i$, and $X^{(n)}_i\cap X^{(n)}_j\subseteq Z_i\cap Z_j$ for $i\ne j$.
Start with $X^{(0)}=Z$. Given $X^{(n)}$, let $i=i_{n+1}$ and $Y=\bigcup_{j}X^{(n)}_j$, so
$|Y|\le mk$. Choose $X$ for $(i,Y)$ and replace $X^{(n)}_i=Z_i$ by $X$. Only pairs involving $i$
change. If $j\ne i$ and $x\in X\cap X^{(n)}_j$, then $x\in Y$, so $x\in Z_i=X^{(n)}_i$, and the
invariant for the old pair gives $x\in Z_i\cap Z_j$. Take $X_i=X^{(m)}_i$.
\end{proof}

\begin{lemma}[simultaneous plans]\label{lem:plans}
Assume $|C_b|\le r$ for all cells. Let $k\ge1$ and let $(\varphi_i)_{i\in I}$ be $k$-DNF formulas,
$|I|=m$ and $M=mk$. There are a set $P$ of cells with $|P|\le m\,\fan(r,mk)^{k-1}$ and pairwise
disjoint sets of cells $(R_i)_{i\in I}$ such that for every assignment $\alpha$ satisfying all
$\varphi_i$ and every $i$ there is a $(k,M)$-plan for $\varphi_i$ at $\alpha$ relative to
$(P,R_i)$.
\end{lemma}
\begin{proof}
Let $\Phi_i$ be the set of consistent terms of $\varphi_i$. \Cref{lem:tree} with $\Delta=\emptyset$ and
$j=k-1$ (note $|\sigma(t)|\le|t|\le k=(k-1)+1$) gives certificates $(\Gamma_i,\Hc_i)$ for $\Phi_i$
over $\emptyset$ with $|\Gamma_i|+|\Hc_i|\le\fan(r,M)^{k-1}$. Apply \cref{lem:hall} to the family
$(U)_{(i,U)}$ indexed by the pairs $(i,U)$ with $U\in\Hc_i$, and to $P_0=\bigcup_i\Gamma_i$. This
gives $P$ and pairwise disjoint sets $S_{(i,U)}$. Put $R_i=\bigcup_{U\in\Hc_i}S_{(i,U)}$. These are
pairwise disjoint, and
$|P|\le|P_0|+\sum_i|\Hc_i|\le\sum_i(|\Gamma_i|+|\Hc_i|)\le m\fan(r,M)^{k-1}$. Given $\alpha$
satisfying all $\varphi_i$ and given $i$, the conditions (i)--(iv) hold for $(\Gamma_i,\Hc_i)$,
$\Delta=\emptyset$, $P$ and $R_i$. Indeed $\Gamma_i\subseteq P_0\subseteq P$, each $U\in\Hc_i$ has
$U\subseteq P$ or an element of $S_{(i,U)}\subseteq R_i$ outside $P$, condition (iii) is vacuous,
and a term of $\varphi_i$ satisfied by $\alpha$ is consistent, hence in $\Phi_i$. The resulting
plan for $\Phi_i$ is a plan for $\varphi_i$.
\end{proof}

\begin{lemma}[selection]\label{lem:select}
Let $(\varphi_i)_{i\in I}$ be $k$-DNF formulas, $|I|=m$, $P$ a set of cells, $(R_i)$ pairwise
disjoint sets of cells and $\alpha$ an assignment, and suppose there is a $(k,mk)$-plan $Z_i$ for
$\varphi_i$ at $\alpha$ relative to $(P,R_i)$ for every $i$. Then there are consistent terms
$t_i\in\varphi_i$ such that for $i\ne j$, every $\ell\in t_i$ with $o(\var\ell)\in\sigma(t_j)$
satisfies $o(\var\ell)\in P$ and is satisfied by $\alpha$.
\end{lemma}
\begin{proof}
Let $\mathrm{good}(i,X)$ mean that there is a consistent $t\in\varphi_i$ agreeing with $\alpha$ on
$Z_i\cap P$ with $\sigma(t)=X$. The plan $Z_i$ provides, for every $Y$ with $|Y|\le mk$, such a $t$
with $|\sigma(t)|\le|t|\le k$ and $\sigma(t)\cap Y\subseteq Z_i$. \Cref{lem:allocate} yields terms
$t_i$ with $\sigma(t_i)\cap\sigma(t_j)\subseteq Z_i\cap Z_j$ for $i\ne j$. If $\ell\in t_i$ and
$b=o(\var\ell)\in\sigma(t_j)$, then $b\in Z_i\cap Z_j\subseteq(P\cup R_i)\cap(P\cup R_j)$. As
$R_i\cap R_j=\emptyset$, $b\in P$, so $b\in Z_i\cap P$ and $\alpha$ satisfies $\ell$.
\end{proof}

\begin{definition}[labellings]\label{def:labels}
A \emph{$k$-labelling} of a cell partition assigns to every cell $b$ a set $L_b$ and a map
$\lambda_b\colon\{0,1\}^\N\to L_b$ that is \emph{local}, meaning $\lambda_b(\alpha)=\lambda_b(\gamma)$
if $\alpha|_{C_b}=\gamma|_{C_b}$, and \emph{$k$-extendable}, meaning that for every $y\in L_b$, every
$V\subseteq C_b$ with $|V|\le k$ and every $\alpha$ there is $\gamma$ with $\lambda_b(\gamma)=y$ and
$\gamma|_V=\alpha|_V$.
\end{definition}

\begin{lemma}[rebuilding]\label{lem:rebuild}
Let $(\lambda_b)$ be a $k$-labelling, $P$ a set of cells, $\alpha$ an assignment, and $(t_i)_{i\in I}$
consistent terms of width at most $k$ such that for $i\ne j$ every $\ell\in t_i$ with
$o(\var\ell)\in\sigma(t_j)$ has $o(\var\ell)\in P$ and is satisfied by $\alpha$. Let $(y_b)$ be labels
with $y_b=\lambda_b(\alpha)$ for $b\in P$. Then there is $\gamma$ with $\gamma\models t_i$ for all
$i$ and $\lambda_b(\gamma)=y_b$ for all cells $b$.
\end{lemma}
\begin{proof}
For each cell $b$ we choose $\gamma_b$ with $\lambda_b(\gamma_b)=y_b$ satisfying every literal of
every $t_i$ that lies in cell $b$. If $b\in\sigma(t_i)\cap\sigma(t_j)$ for some $i\ne j$, then
$b\in P$ by the hypothesis applied to a literal of $t_i$ in cell $b$. Take $\gamma_b=\alpha$, so
$\lambda_b(\gamma_b)=y_b$. A literal of $t_q$ in cell $b$ is satisfied by $\alpha$, by the hypothesis
for $(i,j)$ if $q=i$ and for $(q,i)$ if $q\ne i$. If $b$ lies in the support of exactly one $t_i$, let
$\beta\models t_i$ (\cref{lem:consistent}) and $S=\Vars(t_i)\cap C_b$, so $|S|\le k$. Extendability
gives $\gamma_b$ with $\lambda_b(\gamma_b)=y_b$ and $\gamma_b|_S=\beta|_S$, which satisfies the
literals of $t_i$ in cell $b$, and no other $t_j$ has literals there. If $b$ lies in no support,
extendability with $V=\emptyset$ gives $\gamma_b$. Let $\gamma(x)=\gamma_{o(x)}(x)$. Then
$\gamma|_{C_b}=\gamma_b|_{C_b}$, so $\lambda_b(\gamma)=\lambda_b(\gamma_b)=y_b$ by locality, and every
$\ell\in t_i$ is satisfied by $\gamma_{o(\var\ell)}$, hence by $\gamma$.
\end{proof}

\begin{theorem}[projection lemma]\label{thm:projection}
Let a cell partition with $|C_b|\le r$ for all $b$ carry a $k$-labelling, $k\ge1$, and let
$(\varphi_i)_{i\in I}$ be $k$-DNF formulas with $|I|=m$. There is a set $P$ of at most
$m\,\fan(r,mk)^{k-1}$ cells such that for every $\alpha$ satisfying all $\varphi_i$ and all labels
$(y_b)$ with $y_b=\lambda_b(\alpha)$ for $b\in P$, some $\gamma$ satisfies all $\varphi_i$ and has
$\lambda_b(\gamma)=y_b$ for every cell $b$.
\end{theorem}
\begin{proof}
Take $P$ and $(R_i)$ from \cref{lem:plans}. Given $\alpha$ and $(y_b)$, \cref{lem:select} gives terms
$t_i\in\varphi_i$, and \cref{lem:rebuild} gives $\gamma$ satisfying each $t_i$, hence each
$\varphi_i$, with the prescribed labels.
\end{proof}

\begin{lemma}\label{lem:bound-algebra}
For $k\ge1$ and $r,m\in\N$ we have $m\,\fan(r,mk)^{k-1}\le\fan(r,k)^{k-1}m^k$.
\end{lemma}
\begin{proof}
For $m=0$ the left side is $0$. For $m\ge1$, $\fan(r,mk)=1+mk+mk2^r\le m(1+k+k2^r)=m\fan(r,k)$, so the
left side is at most $m\cdot m^{k-1}\fan(r,k)^{k-1}$.
\end{proof}

\subsection{Exclusive-or blocks and precise implication}\label{sec:xor}

\begin{lemma}[parity extension]\label{lem:parity}
If $V,S$ are finite with $|V|<|S|$, then for every $\alpha$ and $y\in\{0,1\}$ there is $\gamma$ with
$\parity_S(\gamma)=y$ and $\gamma|_V=\alpha|_V$. Consequently, if $|B(i)|>k$ for all $i\in J$, then
$\oplus_B$ is $k$-non-authoritarian on $J$ with respect to $B$.
\end{lemma}
\begin{proof}
If $\parity_S(\alpha)=y$ take $\gamma=\alpha$. Otherwise pick $x\in S\setminus V$ and let $\gamma$ be
$\alpha$ with the value at $x$ flipped. The number of ones of $\gamma$ in $S$ changes by exactly one,
so $\parity_S(\gamma)=1-\parity_S(\alpha)=y$, and $\gamma|_V=\alpha|_V$. Locality of
$\parity_{B(i)}$ holds by definition, and freeness is the first part with $S=B(i)$ and $|V|\le k<|B(i)|$.
\end{proof}

\begin{lemma}[block projection]\label{lem:block-projection}
Let $k,r\ge1$, let $\Dc$ be a finite set of $k$-DNF formulas with $m=|\Dc|$, $J\subseteq\N$ finite,
$B$ a block map disjoint on $J$ with $|B(i)|\le r$ for $i\in J$, and $\rho$ a readout that is
$k$-non-authoritarian on $J$ with respect to $B$. There is $P\subseteq J$ with
$|P|\le m\,\fan(r,mk)^{k-1}$ such that for every $\alpha\models\Dc$ and every $y\colon\N\to\{0,1\}$
with $y_i=\rho_i(\alpha)$ for $i\in P$, some $\gamma\models\Dc$ has $\rho_i(\gamma)=y_i$ for every
$i\in J$.
\end{lemma}
\begin{proof}
Use the cell names $J\sqcup\N$. Put $o(x)=i$ if $x\in B(i)$ for some $i\in J$, which is unique by
disjointness, and $o(x)=x'$, a copy of $x$, otherwise. So $C_i=B(i)$ for $i\in J$, while
$C_{x'}=\{x\}$ if $x$ lies in no block $B(i)$ with $i\in J$ and $C_{x'}=\emptyset$ otherwise. All cells have size at most
$r$, as $r\ge1$. Label block cells by $L_i=\{0,1\}$ and $\lambda_i=\rho_i$, and other cells by a
one-point set. Locality and extendability of $\lambda_i$ are locality and freeness of $\rho$, and for
one-point labels they are trivial. \Cref{thm:projection} for the family indexed by $\Dc$ gives a set
$P'$ of cells, and we let $P=P'\cap J$ be the set of block cells in $P'$, so $|P|\le|P'|$. Given
$\alpha$ and $y$, the labels $y_b=y_i$ for $b=i\in J$, and the unique label otherwise, agree with
$\lambda(\alpha)$ on $P'$, and the theorem gives $\gamma$.
\end{proof}

\begin{lemma}[precise implication]\label{lem:precise-basic}
Let $\Dc$ be a set of formulas, $\rho$ a readout and $G$ a CNF formula with $\Dc\models_\rho G$. For
$C\in G$ and $\ell\in C$ say that $\ell$ is \emph{private in $C$} if some $\alpha\models\Dc$ has
$\rho_{\var\ell}(\alpha)=\sgn\ell$ and $\rho_{\var q}(\alpha)\ne\sgn q$ for all
$q\in C\setminus\{\ell\}$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\Dc\not\models_\rho(G\setminus\{C\})\cup\{C\setminus\{\ell\}\}$ if and only if $\ell$ is
private in $C$. Hence $\Dc$ precisely implies $G$ if and only if every literal of every clause of
$G$ is private.
\item The set $\Dc$ precisely implies $G$ if and only if $\Dc\not\models_\rho U$ for all
$U\subsetneq C\in G$.
\item If $\Dc$ precisely implies $G$ and all clauses of $G$ are proper, then for every
$i\in\Vars(G)$ there is $\alpha\models\Dc$ such that no $\gamma\models\Dc$ satisfies
$\rho_i(\gamma)\ne\rho_i(\alpha)$ and $\rho_j(\gamma)=\rho_j(\alpha)$ for all
$j\in\Vars(G)\setminus\{i\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $\alpha\models\Dc$ falsifies some clause of $G'=(G\setminus\{C\})\cup\{C\setminus\{\ell\}\}$
under $\rho$, that clause is not in $G\setminus\{C\}$, whose clauses are implied, so it is
$C\setminus\{\ell\}$. As $\alpha\models_\rho C$, the satisfied literal of $C$ is $\ell$, and $\ell$ is
private. Conversely a witness of privacy falsifies $C\setminus\{\ell\}\in G'$.

(b) If all literals are private and $U\subsetneq C$, take $\ell\in C\setminus U$. Its witness
falsifies every literal of $C$ other than $\ell$, so it falsifies $U$. Conversely, for $\ell\in C$
the clause $C\setminus\{\ell\}\subsetneq C$ is falsified by some model of $\Dc$, which falsifies
$G'$.

(c) Let $i=\var\ell$ with $\ell\in C\in G$ and let $\alpha$ witness the privacy of $\ell$. Suppose
$\gamma\models\Dc$ flips $\rho_i$ and keeps $\rho_j$ for $j\in\Vars(G)\setminus\{i\}$. Some $q\in C$
has $\rho_{\var q}(\gamma)=\sgn q$. If $\var q=i$ then $\sgn q=\rho_i(\gamma)=1-\rho_i(\alpha)=1-\sgn\ell$,
so $q=\neglit\ell\in C$, contradicting properness. Otherwise $q\ne\ell$ and
$\rho_{\var q}(\alpha)=\rho_{\var q}(\gamma)=\sgn q$, contradicting privacy.
\end{proof}

\begin{proof}[Proof of \cref{thm:xor}]
By \cref{lem:parity}, $\oplus_B$ is $k$-non-authoritarian on $J=\Vars(G)$, since $|B(i)|=k+1$. Let
$P\subseteq J$ be given by \cref{lem:block-projection} with $r=k+1$. Suppose some $i\in J$ is not
in $P$. For every $\alpha\models\Dc$, the vector $y$ equal to $(\oplus_B)_j(\alpha)$ for $j\ne i$ and
to $1-(\oplus_B)_i(\alpha)$ at $i$ agrees with $\oplus_B(\alpha)$ on $P$, so some $\gamma\models\Dc$
realises $y$ on $J$, contradicting \cref{lem:precise-basic}(c). Thus $J\subseteq P$ and, by
\cref{lem:bound-algebra}, $|J|\le m\fan(k+1,mk)^{k-1}\le(1+k+k2^{k+1})^{k-1}m^k$ with $m=|\Dc|$.
Since the blocks are disjoint of size $k+1$, $|\bigcup_{i\in J}B(i)|=(k+1)|J|$.
\end{proof}

\section{Space transfer and pebbling extraction}\label{sec:transfer}

\subsection{Prime-implicate projections}\label{sec:proj}

Throughout this subsection fix a readout $\rho$ and a finite $J\subseteq\N$.

\begin{definition}[prime-implicate projection]\label{def:proj}
For a set $\Dc$ of formulas let $\Proj(\Dc)=\Proj^J_\rho(\Dc)$ be the set of proper clauses $C$ with
$\Vars(C)\subseteq J$ such that $\Dc$ precisely implies $\{C\}$ under $\rho$, that is
(\cref{lem:precise-basic}(b)) $\Dc\models_\rho C$ and $\Dc\not\models_\rho U$ for every
$U\subsetneq C$. It is finite, as its clauses are subsets of $J\times\{0,1\}$.
\end{definition}

\begin{lemma}\label{lem:proj-basic}
The following hold.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item If $\Dc\models_\rho X$ then some $U\subseteq X$ is precisely implied, as $\{U\}$, by $\Dc$.
\item $\Dc$ precisely implies $\Proj(\Dc)$.
\item Suppose $P$ is such that for every $\alpha\models\Dc$ and every $y$ with
$y_i=\rho_i(\alpha)$ for $i\in P$ there is $\gamma\models\Dc$ with $\rho_i(\gamma)=y_i$ for all
$i\in J$. Then $\Vars(\Proj(\Dc))\subseteq P$.
\item If $k,r\ge1$, $\Dc$ is a set of $k$-DNF formulas, $B$ is disjoint on $J$ with
$|B(i)|\le r$, and $\rho$ is $k$-non-authoritarian on $J$, then
$|\Vars(\Proj(\Dc))|\le\fan(r,k)^{k-1}|\Dc|^k$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Take $U\subseteq X$ of minimum size with $\Dc\models_\rho U$. No $V\subsetneq U$ is implied, so
\cref{lem:precise-basic}(b) applies. (b) Each $C\in\Proj(\Dc)$ is implied, and each literal of $C$
is private in $C$, since privacy refers to $C$ alone and $\Dc$ precisely implies $\{C\}$. Conclude
by \cref{lem:precise-basic}(a). (c) If $i\in\Vars(\Proj(\Dc))\setminus P$, flipping the $i$-th value
of $\rho(\alpha)$ for every $\alpha\models\Dc$ is realisable on $J\supseteq\Vars(\Proj(\Dc))$,
contradicting \cref{lem:precise-basic}(c) applied to (b), as all clauses of $\Proj(\Dc)$ are proper.
(d) Combine (c), \cref{lem:block-projection} and \cref{lem:bound-algebra}.
\end{proof}

\begin{lemma}[realisable values]\label{lem:realisable}
Call $y\colon\N\to\{0,1\}$ \emph{realisable for $\Dc$} if some $\beta\models\Dc$ has
$\rho_i(\beta)=y(i)$ for all $i\in J$. Then $y$ is realisable for $\Dc$ if and only if $y$ satisfies
every clause of $\Proj(\Dc)$.
\end{lemma}
\begin{proof}
If $\beta\models\Dc$ realises $y$ and $C\in\Proj(\Dc)$, then $\rho(\beta)$ satisfies $C$ and agrees
with $y$ on $\Vars(C)\subseteq J$. Conversely let $y$ be not realisable and
$C_y=\{(x,1-y(x)):x\in J\}$. Every $\beta\models\Dc$ has $\rho(\beta)\ne y$ somewhere on $J$, so
$\Dc\models_\rho C_y$. Choose $U\subseteq C_y$ of least size with $\Dc\models_\rho U$. Then $U$ is
falsified by $y$, hence proper (\cref{lem:consistent}), no proper subclause of $U$ is implied by
minimality, so $U\in\Proj(\Dc)$, and $y$ falsifies $U$.
\end{proof}

\begin{lemma}\label{lem:proj-ends}
Let $k,r\ge1$, let $B$ be disjoint on $J$ with $|B(i)|\le r$ and let $\rho$ be
$k$-non-authoritarian on $J$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item A clause $C$ with $\Vars(C)\subseteq J$ is proper if and only if some $\alpha$ has
$\alpha\not\models_\rho C$.
\item $\Proj(\emptyset)=\emptyset$.
\item For any readout, if $\bot\in\Dc$ then $\bot\in\Proj(\Dc)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $\alpha\not\models_\rho C$, the values $\rho_i(\alpha)$ falsify every literal of $C$, so $C$
is proper by \cref{lem:consistent}. Conversely, if $C$ is proper choose $v$ falsifying all literals
of $C$ (\cref{lem:consistent}). \Cref{lem:block-projection} with $\Dc=\emptyset$ gives $P$ with
$|P|\le0$, and applied to any $\alpha$ and $y=v$ it yields $\gamma$ with $\rho_i(\gamma)=v_i$ for
$i\in J$, so $\gamma\not\models_\rho C$. (b) A clause of $\Proj(\emptyset)$ is proper and implied by
$\emptyset$, that is, satisfied under $\rho$ by every assignment, contradicting (a). (c) The set $\Dc$ is
unsatisfiable, so $\Dc\models_\rho\bot$, and $\bot$ is proper with no proper subclause.
\end{proof}

\begin{lemma}\label{lem:clause-count}
A set $G$ of proper clauses has $|G|\le3^{|\Vars(G)|}$.
\end{lemma}
\begin{proof}
Map $C\in G$ to the function on $\Vars(G)$ sending $i$ to $+$ if $x_i\in C$, to $-$ if
$\neg x_i\in C$, and to $0$ otherwise. This is well defined as $C$ is proper, and $C$ is recovered
from it.
\end{proof}

\begin{definition}[covering and tracking]\label{def:track}
A set $G$ of clauses \emph{covers} a clause $C$ if some $U\in G$ has $U\subseteq C$. It covers a set
$H$ if it covers every $C\in H$, and it \emph{tracks} $H$ if it covers $H$ and
$\Vars(G)\subseteq\Vars(H)$. For clauses $A,C$ the condition $\Need_G(A,C)$ means that $A\cup C$ is
proper and for every $\ell\in A\setminus C$ there is $U\in G$ with
$\neglit\ell\in U\subseteq C\cup\{\neglit\ell\}$.
\end{definition}

\begin{lemma}\label{lem:cover}
Let $G$ cover $\Proj(\Dc)$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item If $C$ is proper, $\Vars(C)\subseteq J$ and $\Dc\models_\rho C$, then $G$ covers $C$.
\item If every model of $\Dc$ is a model of $\Ec$, then $G$ covers $\Proj(\Ec)$.
\item Let $\Vars(A)\subseteq J$, suppose every $\alpha\models\Dc$ with $\alpha\models_\rho A$
satisfies $\Ec$, and let $C\in\Proj(\Ec)$ not be covered by $G$. Then $\Need_G(A,C)$ holds, and
$\Vars(A)\subseteq\Vars(G)\cup\Vars(C)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By \cref{lem:proj-basic}(a) some $U\subseteq C$ is precisely implied. This clause $U$ is proper and
$\Vars(U)\subseteq J$, so $U\in\Proj(\Dc)$ and some $U'\in G$ has $U'\subseteq U\subseteq C$.
(b) Each $C\in\Proj(\Ec)$ is proper, on $J$, and implied by $\Ec$, hence by $\Dc$. Apply (a).
(c) Every model of $\Dc$ satisfying $A$ under $\rho$ satisfies $C$ under $\rho$, since $C$ is
implied by $\Ec$. If $\Dc\models_\rho C$ then $G$ would cover $C$ by (a). So some $\alpha\models\Dc$
has $\alpha\not\models_\rho C$, hence $\alpha\not\models_\rho A$, and the values $\rho_i(\alpha)$
falsify all literals of $A\cup C$, which is therefore proper (\cref{lem:consistent}). Let
$\ell\in A\setminus C$. The clause $C\cup\{\neglit\ell\}$ is proper, as $C$ is proper and
$\ell\notin C$, it lies on $J$, and it is implied by $\Dc$: a model either falsifies $\ell$ under
$\rho$, satisfying $\neglit\ell$, or satisfies $A$ and then $C$. By (a) some $U\in G$ has
$U\subseteq C\cup\{\neglit\ell\}$, and $\neglit\ell\in U$ since otherwise $U\subseteq C$. Finally
each $\ell\in A$ lies in $C$ or has $\var\ell=\var\neglit\ell\in\Vars(G)$.
\end{proof}

\subsection{Simulating a semantic refutation in variable space}\label{sec:simulate}

In the next four lemmas a derivation is a resolution derivation from a fixed CNF formula $F$ in
variable space $s$ (\cref{def:resolution}).

\begin{lemma}[trimming]\label{lem:trim}
If $G'\subseteq G$ and $|\Vars(G)|\le s$, there is a derivation from $G$ to $G'$ with no downloads
and length $0$. If moreover $G$ covers $H$, there is such a derivation from $G$ to some $E$ that
tracks $H$.
\end{lemma}
\begin{proof}
Erase the clauses of $G\setminus G'$ one at a time. All intermediate configurations lie between $G'$
and $G$, so they have at most $s$ variables. For the second claim let $E\subseteq G$ be the set of
$U\in G$ that are contained in some clause of $H$, and apply the first claim with $G'=E$. Every
$C\in H$ is covered by a clause of $G$ contained in $C$, which lies in $E$, and
$\Vars(E)\subseteq\Vars(H)$.
\end{proof}

\begin{lemma}[discharge]\label{lem:discharge}
Assume $\Need_G(A,C)$, $\Vars(A\cup C)\subseteq V$ with $|V|\le s$, $G\subseteq T$,
$\Vars(T)\subseteq V$, $R\in T$ and $R\subseteq A\cup C$. There is a derivation from $T$ to some
$E\supseteq T$ with no downloads and length at most $|R\setminus C|$, with $\Vars(E)\subseteq V$ and
$E$ covering $C$.
\end{lemma}
\begin{proof}
Induction on $|R\setminus C|$. If $R\subseteq C$, take $E=T$. Otherwise let $\ell\in R\setminus C$.
Then $\ell\in A$, and there is $U\in G\subseteq T$ with $\neglit\ell\in U\subseteq C\cup\{\neglit\ell\}$.
Resolve $R$ and $U$ on $\ell$ to get $Z=(R\setminus\{\ell\})\cup(U\setminus\{\neglit\ell\})$. Since
$U\setminus\{\neglit\ell\}\subseteq C$ we get $Z\subseteq A\cup C$, so $Z$ is proper, being contained
in the proper clause $A\cup C$. The step is a legal inference, $\Vars(T\cup\{Z\})\subseteq V$, and
$Z\setminus C\subseteq(R\setminus C)\setminus\{\ell\}$, so $|Z\setminus C|<|R\setminus C|$. Apply the
induction hypothesis to $T\cup\{Z\}$ and $Z$. The total length is at most
$1+|Z\setminus C|\le|R\setminus C|$.
\end{proof}

\begin{lemma}[covering a whole projection]\label{lem:derive-all}
Let $|V|\le s$, $\Vars(G\cup\{A\})\subseteq V$ and $\Vars(H)\subseteq V$, and suppose every $C\in H$
is covered by $G$ or satisfies $\Need_G(A,C)$. There is a derivation from $G\cup\{A\}$ to some
$E\supseteq G\cup\{A\}$ with no downloads and length at most $|H|\,|A|$, with $\Vars(E)\subseteq V$
and $E$ covering $H$.
\end{lemma}
\begin{proof}
Induction on $H$. For $H=\emptyset$ take $E=G\cup\{A\}$. For $H\cup\{C\}$ with $C\notin H$, let $E_0$
be given for $H$. If $G$ covers $C$ so does $E_0$. Otherwise apply \cref{lem:discharge} with
$T=E_0$ and $R=A$, using $\Vars(A\cup C)\subseteq V$, to get $E\supseteq E_0$ covering $C$ and $H$
at extra length at most $|A\setminus C|\le|A|$.
\end{proof}

\begin{lemma}[simulating a download]\label{lem:download}
Let $G$ track $\Proj(\Dc)$, let $A\in F$ with $\Vars(A)\subseteq J$, suppose every $\alpha\models\Dc$
with $\alpha\models_\rho A$ satisfies $\Ec$, and let $|\Vars(G)\cup\Vars(\Proj(\Ec))|\le s$. There is
a derivation from $G$ to some $T$ tracking $\Proj(\Ec)$ with at most one download and length at
most $1+|\Proj(\Ec)|\,|A|$.
\end{lemma}
\begin{proof}
Let $H=\Proj(\Ec)$ and $V=\Vars(G)\cup\Vars(H)$. If $G$ covers $H$, \cref{lem:trim} finishes.
Otherwise some $C\in H$ is not covered, and \cref{lem:cover}(c) gives
$\Vars(A)\subseteq\Vars(G)\cup\Vars(C)\subseteq V$. Download $A$, so that the configuration
$G\cup\{A\}$ has its variables in $V$, apply \cref{lem:derive-all}, which applies since each
$C'\in H$ is covered by $G$ or satisfies $\Need_G(A,C')$ by \cref{lem:cover}(c), and trim with
\cref{lem:trim}.
\end{proof}

\begin{lemma}[simulating one step]\label{lem:project-step}
Let $F$ have clauses of width at most $c$, $J=\Vars(F)$, and let $Q$ be a CNF formula such that
every $U\in Q$ has some $A\in F$ with $\alpha\models U$ whenever $\alpha\models_\rho A$. Let
$\Dc\to\Ec$ be one step of a semantic derivation from $Q$ (\cref{def:Rk}) with $d_0$ downloads, let
$|\Vars(\Proj(\Dc))|\le b$ and $|\Vars(\Proj(\Ec))|\le b$, and let $G$ track $\Proj(\Dc)$. Then there
is a resolution derivation from $F$ in variable space $2b$, from $G$ to some $T$ tracking
$\Proj(\Ec)$, with at most $d_0$ downloads and length at most $d_0(1+3^bc)$.
\end{lemma}
\begin{proof}
Note $|\Vars(G)|\le|\Vars(\Proj(\Dc))|\le b$. If the step is an inference $\Ec=\Dc\cup\{\varphi\}$
with $\Dc\models\varphi$, or an erasure, then every model of $\Dc$ is a model of $\Ec$. By
\cref{lem:cover}(b) $G$ covers $\Proj(\Ec)$, and \cref{lem:trim} gives $T$ with $d_0=0$ and length
$0$. If it is a download of $\dnf U$ with $U\in Q$, choose $A\in F$ as in the hypothesis. A model of
$\Dc$ satisfying $A$ under $\rho$ satisfies $U$, hence $\Ec=\Dc\cup\{\dnf U\}$. Since
$|\Vars(G)\cup\Vars(\Proj(\Ec))|\le2b$, \cref{lem:download} gives $T$ with at most one download and
length at most $1+|\Proj(\Ec)||A|\le1+3^bc$ by \cref{lem:clause-count}.
\end{proof}

\begin{proof}[Proof of \cref{thm:transfer}]
Let $Q=\bigcup_{A\in F}\mathrm{ex}(A)$. If $U\in\mathrm{ex}(A)$ and $\alpha\models_\rho A$ then
$\alpha\models\mathrm{ex}(A)$, so $\alpha\models U$. Thus the hypothesis of \cref{lem:project-step}
holds. Every configuration $\Dc$ of the given semantic refutation has at most $s$ formulas, all in
$k$-DNF, so \cref{lem:proj-basic}(d) gives $|\Vars(\Proj(\Dc))|\le\fan(r,k)^{k-1}s^k=b$. By induction
along the refutation $\emptyset=\Dc_0,\dots,\Dc_T$ we build resolution derivations from $\emptyset$
to $G_t$ in variable space $2b$ with $G_t$ tracking $\Proj(\Dc_t)$. For $t=0$, the set
$\Proj(\emptyset)=\emptyset$ (\cref{lem:proj-ends}(b)) is tracked by $G_0=\emptyset$, and the step
from $t-1$ to $t$ is \cref{lem:project-step}. Downloads and lengths add up to at most $d$ and
$d(1+3^bc)$. Finally $\bot\in\Dc_T$, so $\bot\in\Proj(\Dc_T)$ (\cref{lem:proj-ends}(c)) and $G_T$
contains a subclause of $\bot$, that is, $\bot\in G_T$.
\end{proof}

\subsection{From resolution in variable space to black-white pebbling}\label{sec:extract}

The extraction follows Ben-Sasson \cite{bensasson2009size}. Its closest predecessor is
\cite[Lemma~6.3]{bensasson2011understanding}, a refinement of a lemma of \cite{bensasson2009size},
which bounds the number of moves by $\ell+1$ times the number of downloads for graphs of in-degree
at most $\ell$. The
potential function of \cref{def:paid} gives a bound on the number of moves that does not depend on
the in-degree, and \cref{lem:extract} treats the terminal configuration explicitly.

\begin{lemma}[canonical encoding]\label{lem:encoding}
Let $\rho$ be $k$-non-authoritarian on $J$ with respect to $B$ for some $k$, and let $F$ be a CNF
formula with $J=\Vars(F)$. Then $\Enc_{B,\rho}$ is a substitution for $F$ under $\rho$.
If $|A|\le c$ and $|B(\var\ell)|\le r$ for $\ell\in A$, then $|\Enc_{B,\rho}(A)|\le2^{cr}$ and every
clause of $\Enc_{B,\rho}(A)$ is proper of width at most $cr$.
\end{lemma}
\begin{proof}
An assignment falsifies $\chi(V,T)$ if and only if it agrees with $\mathbf 1_T$ on $V$. By locality,
whether $\alpha\models_\rho A$ depends only on $\alpha|_{V_A}$. If $\alpha\models_\rho A$ and $\alpha$
falsified some $\chi(V_A,T)\in\Enc(A)$, then $\alpha|_{V_A}=\mathbf 1_T|_{V_A}$ and so
$\mathbf 1_T\models_\rho A$, contrary to the definition of $\Enc(A)$. If $\alpha$ satisfies all of
$\Enc(A)$, let $T=\{x\in V_A:\alpha(x)=1\}$, so $\alpha|_{V_A}=\mathbf 1_T|_{V_A}$. If
$\alpha\not\models_\rho A$ then $\mathbf 1_T\not\models_\rho A$, so $\chi(V_A,T)\in\Enc(A)$ is
falsified by $\alpha$, a contradiction. For the sizes, $|V_A|\le cr$, there are at most $2^{cr}$
sets $T\subseteq V_A$, and $\chi(V_A,T)$ has $|V_A|$ literals and is falsified by $\mathbf 1_T$, hence
proper.
\end{proof}

\begin{definition}[affordable configurations]\label{def:paid}
A pebble configuration $(O,K)$ is \emph{$d$-affordable with $s$ pebbles} if it is reachable from
$(\emptyset,\emptyset)$ with $s$ pebbles in some number $t$ of moves with $t+2|K|\le4d+|O|$.
\end{definition}

\begin{lemma}[affordability]\label{lem:paid}
Let $(O,K)$ be $d$-affordable with $s$ pebbles.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item It is $(d+1)$-affordable.
\item If $W\subseteq V$ and $|O\cup W|\le s$, then $(O\cup W,K)$ is $d$-affordable.
\item If $v\in V$, $\pred(v)\subseteq O$ and $|O\cup\{v\}|\le s$, then $(O\cup\{v\},K\cup\{v\})$
is $(d+1)$-affordable.
\item If $v\in K$, then $(O\setminus\{v\},K\setminus\{v\})$ is $d$-affordable.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $t$ be the number of moves, with $t+2|K|\le4d+|O|$. (a) is clear. (b) Add the vertices of
$W\setminus O$ one at a time with white placements. Each adds one move and one element of $O$.
(c) If $v\in K$ nothing changes and (a) applies. If $v\in O\setminus K$, remove the white pebble,
which is allowed as $\pred(v)\subseteq O$, and place a black one, which is allowed as
$\pred(v)\subseteq O\setminus\{v\}$ by $v\notin\pred(v)$ and $|O|\le s$. Then
$t+2+2(|K|+1)\le4(d+1)+|O|$. If $v\notin O$, place a black pebble, and
$t+1+2(|K|+1)\le4d+|O|+3\le4(d+1)+|O\cup\{v\}|$. (d) Remove the black pebble. Then
$t+1+2(|K|-1)\le4d+|O|-1=4d+|O\setminus\{v\}|$, using $v\in K\subseteq O$.
\end{proof}

\begin{definition}[reflection]\label{def:reflect}
Let $G=(V,z,\pred)$ and let $\omega(i)=[i\ne z]$. A pebble configuration $(O,K)$ \emph{reflects} a
set $X$ of clauses if $\Vars(X)\subseteq O\subseteq\Vars(X)\cup\{z\}$, every positive literal $x_i$
occurring in $X$ has $i\in K$, and $\omega\models X$ if $z\notin K$. The set $X$ is
\emph{$(s,d)$-reached} if some configuration that is $d$-affordable with $s$ pebbles reflects $X$.
\end{definition}

\begin{lemma}[downloading a pebbling axiom]\label{lem:reach-load}
If $X$ is $(s+1,d)$-reached, $A\in\Peb_G$ and $|\Vars(X\cup\{A\})|\le s$, then $X\cup\{A\}$ is
$(s+1,d+1)$-reached.
\end{lemma}
\begin{proof}
Let $(O,K)$ be $d$-affordable and reflect $X$. Then $O\subseteq\{z\}\cup\Vars(X\cup\{A\})$, a set of
size at most $s+1$. If $A=\{\neg x_z\}$, then $(O\cup\{z\},K)$ is $d$-affordable by
\cref{lem:paid}(b), hence $(d+1)$-affordable. It reflects $X\cup\{A\}$, since
$\Vars(X\cup\{A\})=\Vars(X)\cup\{z\}$, $A$ has no positive literal, and $\omega(z)=0$ satisfies
$\neg x_z$. If $A=A_v$, let $O'=O\cup\pred(v)\cup\{v\}\subseteq\{z\}\cup\Vars(X\cup\{A\})$. By
\cref{lem:paid}(b) $(O\cup\pred(v),K)$ is $d$-affordable, and by (c) $(O',K\cup\{v\})$ is
$(d+1)$-affordable. It reflects $X\cup\{A_v\}$. Indeed $\Vars(X\cup\{A_v\})\subseteq O'$ and
$O'\subseteq\{z\}\cup\Vars(X\cup\{A_v\})$, the only positive literal of $A_v$ is $x_v$ and
$v\in K\cup\{v\}$, and if $z\notin K\cup\{v\}$ then $v\ne z$, so $\omega$ satisfies $x_v\in A_v$, and
$\omega\models X$ because $z\notin K$.
\end{proof}

\begin{lemma}[resolution step]\label{lem:reach-resolve}
Let $p\in A$, $\neglit p\in A'$, and let $Z=(A\setminus\{p\})\cup(A'\setminus\{\neglit p\})$ be
proper. If $X\cup\{A,A'\}$ is $(s,d)$-reached then $X\cup\{Z\}$ is $(s,d)$-reached.
\end{lemma}
\begin{proof}
Let $(O,K)$ reflect $X^{\mathrm{old}}=X\cup\{A,A'\}$ and put $X^{\mathrm{new}}=X\cup\{Z\}$. Every
literal of $X^{\mathrm{new}}$ occurs in $X^{\mathrm{old}}$, so $\Vars(X^{\mathrm{new}})\subseteq O$ and
its positive literals have variables in $K$. If $z\notin K$ then $\omega$ satisfies $A$ and $A'$,
hence $Z$, by soundness of resolution. One of $p$, $\neglit p$ is positive and occurs in
$X^{\mathrm{old}}$, so $\var p\in K$. Also
$\Vars(X^{\mathrm{old}})\subseteq\{\var p\}\cup\Vars(X^{\mathrm{new}})$. If
$\var p\in\{z\}\cup\Vars(X^{\mathrm{new}})$, then
$O\subseteq\{z\}\cup\Vars(X^{\mathrm{old}})\subseteq\{z\}\cup\Vars(X^{\mathrm{new}})$ and $(O,K)$
reflects $X^{\mathrm{new}}$. Otherwise $\var p\ne z$ and $\var p\notin\Vars(X^{\mathrm{new}})$. By
\cref{lem:paid}(d), $(O\setminus\{\var p\},K\setminus\{\var p\})$ is $d$-affordable, and it reflects
$X^{\mathrm{new}}$. The variable conditions follow from the above with $\var p$ removed, positive
literals of $X^{\mathrm{new}}$ have variables in $K$ other than $\var p$, and
$z\notin K\setminus\{\var p\}$ implies $z\notin K$.
\end{proof}

\begin{lemma}[invariant along a resolution derivation]\label{lem:requested}
If there is a resolution derivation from $\Peb_G$ in variable space $s$ from $\emptyset$ to $H$ with
$d$ downloads, then every $X\subseteq H$ is $(s+1,d)$-reached.
\end{lemma}
\begin{proof}
Induction on the derivation, for all $X$ simultaneously. For $H=\emptyset$, $X=\emptyset$ is
reflected by $(\emptyset,\emptyset)$, which is $0$-affordable. Consider a last step $H'\to H$ with
$d'$ downloads before it. If it is an erasure, $X\subseteq H'$. If it downloads $A$ and $A\notin X$,
then $X\subseteq H'$ and we use \cref{lem:paid}(a). If $A\in X$, then $X\setminus\{A\}\subseteq H'$
is $(s+1,d')$-reached and $|\Vars(X)|\le|\Vars(H)|\le s$, so \cref{lem:reach-load} applies. If it
infers the resolvent $Z$ of $A,A'\in H'$ and $Z\notin X$, then $X\subseteq H'$. Otherwise
$(X\setminus\{Z\})\cup\{A,A'\}\subseteq H'$ is reached and \cref{lem:reach-resolve} gives $X$.
\end{proof}

\begin{lemma}[extraction]\label{lem:extract}
If $\Peb_G$ has a resolution refutation in variable space $s$ with $d$ downloads, then $G$ has a
complete pebbling with $s+1$ pebbles in $t$ moves for some $t$ with $t+1\le4d$.
\end{lemma}
\begin{proof}
By \cref{lem:requested}, $\{\bot\}$ is reflected by a $d$-affordable $(O,K)$. As
$\omega\not\models\bot$, $z\in K$, and $O\subseteq\Vars(\{\bot\})\cup\{z\}=\{z\}$. Hence $O=K=\{z\}$
and $t+2\le4d+1$.
\end{proof}

\begin{proof}[Proof of \cref{thm:pebbling}]
By \cref{lem:parity}, $\oplus_B$ is $k$-non-authoritarian on $J$, and by \cref{lem:encoding},
$\Enc_{B,\oplus_B}$ is a substitution for $\Peb_G$ whose substituted formula is $\Peb_G[\oplus_B]$.
\Cref{thm:transfer} with $r=k+1$ and $c$ the maximum clause width of $\Peb_G$ gives a resolution
refutation of $\Peb_G$ in variable space $2b$, where $b=(1+k+k2^{k+1})^{k-1}s^k$, with $u\le d$
downloads. \Cref{lem:extract} gives a complete pebbling with $2b+1$ pebbles in $t$ moves with
$t+1\le4u\le4d$, and $d\le l$ because downloads never exceed length.
\end{proof}

\subsection{Consequences}\label{sec:consequences}

For $k=1$ the bound of \cref{thm:pebbling} is $2(1+1+2^2)^0s+1=2s+1$.

\begin{corollary}[pebbling from semantic $\Res{1}$]\label{cor:transfer1}
Let $G$ be a graph and $B$ a block map that is disjoint on $\Vars(\Peb_G)$ with blocks of size $2$.
If $\Peb_G[\oplus_B]$ has a semantic $\Res{1}$ refutation in formula space $s$ with $d$ downloads and
length $l$, then $G$ has a complete pebbling with $2s+1$ pebbles in $t$ moves, where $t+1\le4d$ and
$t+1\le4l$.
\end{corollary}

\begin{proof}[Proof of \cref{cor:bwpeb}]
A semantic $\Res{k}$ refutation of $\Peb_G[\oplus_B]$ in formula space $s$ gives, by
\cref{thm:pebbling}, a complete pebbling of $G$ with $2(1+k+k2^{k+1})^{k-1}s^k+1$ pebbles, so
$\BW(G)$ is at most this number by \cref{def:bwpeb}. Solving for $s$ gives
$s\ge\bigl((\BW(G)-1)/(2(1+k+k2^{k+1})^{k-1})\bigr)^{1/k}$.
\end{proof}

For comparison, \cite[Theorem~6.5]{bensasson2011understanding} gives the formula space lower bound
$\Omega\bigl(\BW(G)^{1/(k+1)}\bigr)$ for $\Res{k}$ on substituted pebbling formulas, and
\cite[Open Problem~2]{nordstrom2009minimal} asks whether the formula space of $\Res{k}$ on
$\Peb_G[\oplus_B]$ with blocks of size $k+1$ can be asymptotically below $\BW(G)$. \Cref{cor:bwpeb}
leaves that question open. For $k=1$, \cite[Theorems~6.2 and~6.5(5)]{bensasson2011understanding}
state that the formula space of semantic resolution on the substituted pebbling formulas considered
there is at least $\BW(G)$. The space complexity of
semantic $\Res{k}$ on these formulas remains open.

\section{A constant-space gap for semantic \texorpdfstring{$k$}{k}-DNF resolution}\label{sec:gap}

The formulas of \cref{thm:gap} are XOR substitutions of pebbling formulas of ladder graphs. The
lower bounds of items~3 and~5 combine \cref{thm:pebbling} with lower bounds on the number of moves
of pebblings (\cref{sec:ladders}), and the upper bounds of items~4 and~6 replay pebbling strategies
in a clausal subsystem of semantic $\Res{k}$ (\cref{sec:clausal}) that is then compiled into
resolution with weakening (\cref{sec:compile}).

\subsection{Ladder graphs and their pebbling time}\label{sec:ladders}

\begin{definition}[windows]\label{def:window}
Let $G=(V,z,\pred)$ be a graph. A set $E$ is \emph{closed relative to $W$} if $\pred(v)\subseteq E\cup W$
for all $v\in E$. For sets $I,J,K,W,E$ of vertices we write $(I,J)\Rightarrow_E(K,W)$ if
$K\subseteq I\cup E$, $J\subseteq W\cup E$, and $E$ is closed relative to $I\cup W$.
\end{definition}

Here $(I,J)$ and $(K,W)$ are read as the pairs (black, white) at the start and at the end of an
interval of moves, and $E$ as the set of vertices processed in it.

\begin{lemma}[windows]\label{lem:window}
The following hold.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $(I,J)\Rightarrow_\emptyset(I,J)$, and if $(I,J)\Rightarrow_E(K,W)$ and
$(K,W)\Rightarrow_H(X,Y)$ then $(I,J)\Rightarrow_{E\cup H}(X,Y)$.
\item If $(O,K)$ is reachable with $s$ pebbles in $t$ moves, then for every $n$ there are a
configuration $(U,U_K)$ reachable with $s$ pebbles in $t\mmd n$ moves and a set $E$ with $|E|\le n$ and $(U_K,U\setminus U_K)\Rightarrow_E(K,O\setminus K)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The first claim is trivial. For the second, $X\subseteq K\cup H\subseteq I\cup E\cup H$ and
$J\subseteq W\cup E\subseteq Y\cup H\cup E$. For $v\in E$ we have
$\pred(v)\subseteq E\cup I\cup W\subseteq E\cup I\cup Y\cup H$, and for $v\in H$ we have
$\pred(v)\subseteq H\cup K\cup Y\subseteq H\cup I\cup E\cup Y$.

(b) First, a single move from $(O',K')$ to $(O,K)$ gives
$(K',O'\setminus K')\Rightarrow_H(K,O\setminus K)$ with $|H|\le1$. For a white placement or a black
removal take $H=\emptyset$, since black pebbles only disappear and every old white pebble stays
white. For a black placement on $v$ or a white removal from $v$ take $H=\{v\}$. In these two cases
$\pred(v)\subseteq O'$, and every $x\in O'$ is in $K'$, equals $v$, or is white after the move (for a
black placement $x\ne v$ as $v\notin O'$). The other two conditions are immediate. Now induct on
$n$. For $n=0$ take $(U,U_K)=(O,K)$ and $E=\emptyset$. For $n+1$, if $t=0$ then
$(O,K)=(\emptyset,\emptyset)$ and the same choice works. Otherwise apply the induction hypothesis to
the configuration $(O',K')$ before the last move, reached in $t-1$ moves, obtaining $(U,U_K)$ at
$(t-1)\mmd n=t\mmd(n+1)$ moves and $E$, and join with the window of the last move by (a).
\end{proof}

\begin{lemma}[phase counting]\label{lem:phase}
Let $\mu\subseteq V$ and $L,p,q\in\N$ satisfy the following. (i) Every $E$ with $z\in E$ that is closed
relative to $\emptyset$ contains $\mu$. (ii) For all $E,W$ with $|E|\le L$, $|W|\le2s$ and $E$ closed
relative to $W$, $|\mu\cap E|\le q$. If $G$ has a complete pebbling with $s$ pebbles in $t\le pL$
moves, then $|\mu|\le pq$.
\end{lemma}
\begin{proof}
We show by induction on $n$ that if $(O,K)$ is reachable with $s$ pebbles in $u\le nL$ moves, there
is $E$ with $(\emptyset,\emptyset)\Rightarrow_E(K,O\setminus K)$ and $|\mu\cap E|\le nq$. For $n=0$,
$u=0$ and $E=\emptyset$. For $n+1$, apply \cref{lem:window}(b) with $L$ moves. This gives $(U,U_K)$
at $u\mmd L\le nL$ moves and $H$ with $|H|\le L$ and $(U_K,U\setminus U_K)\Rightarrow_H(K,O\setminus K)$.
By induction we get $E$ for $(U,U_K)$. Now $H$ is closed relative to $W=U_K\cup(O\setminus K)$, and
$|W|\le|U|+|O|\le2s$ by \cref{lem:play-valid}, so $|\mu\cap H|\le q$ by (ii). Joining by
\cref{lem:window}(a) gives $|\mu\cap(E\cup H)|\le(n+1)q$. Applied to the final configuration
$(\{z\},\{z\})$ this gives $E$ with $z\in E$ and $E$ closed relative to $\emptyset$, so $\mu\subseteq E$
by (i) and $|\mu|=|\mu\cap E|\le pq$.
\end{proof}

\begin{definition}[ladder graphs]\label{def:ladder}
For $r,b,h\ge1$ the \emph{ladder graph} $L(r,b,h)$ has the $rb+hr$ distinct vertices $a_{i,j}$ for
$i<r$ and $j<b$, which form the \emph{legs}, and $c_{j,i}$ for $j<h$ and $i<r$, which form the
\emph{rows}. The predecessors are $\pred(a_{i,0})=\emptyset$, $\pred(a_{i,j})=\{a_{i,j-1}\}$ for
$j\ge1$, and $\pred(c_{j,i})=\{a_{i,b-1}\}\cup\prv(j,i)$, where $\prv(0,0)=\emptyset$,
$\prv(j,0)=\{c_{j-1,r-1}\}$ for $j\ge1$ and $\prv(j,i)=\{c_{j,i-1}\}$ for $i\ge1$. The vertices are
the numbers $a_{i,j}=\langle0,\langle i,j\rangle\rangle$ and $c_{j,i}=\langle1,\langle j,i\rangle\rangle$,
where $\langle x,y\rangle=y^2+x$ if $x<y$ and $\langle x,y\rangle=x^2+x+y$ otherwise is a bijection
from $\N^2$ to $\N$. Every number is $\langle t,\langle x,y\rangle\rangle$ for unique $t,x,y$, and
outside the vertex set $\pred$ is given by the same formulas, applied to $a_{x,y}$ if $t=0$ and to
$c_{x,y}$ if $t\ne0$, for all $x,y\in\N$. The arguments below use $\pred(v)$ only for vertices $v$.
The target is
$z=c_{h-1,r-1}$. The \emph{top} of leg $i$ is $\bar a_i=a_{i,b-1}$, the \emph{end} of row $j$ is
$\mu_j=c_{j,r-1}$, and $\mu=\{\mu_j:j<h\}$. The \emph{index} of a vertex is $\iota(a_{i,j})=i$ and
$\iota(c_{j,i})=j$, and for a set $W$ we write $\iota(W)=\{\iota(v):v\in W\cap V\}$.
\end{definition}

The rows form one path $c_{0,0},\dots,c_{0,r-1},c_{1,0},\dots,c_{h-1,r-1}$ of $hr$ vertices that
sweeps $h$ times over the tops of the $r$ legs. Leg and row indices share one copy of $\N$. The
arguments only use $|\iota(W)|\le|W|$ and that a vertex $v\in W$ with $\iota(v)\ne i,j$ lies neither
on leg $i$ nor in row $j$.

\begin{lemma}\label{lem:ladder-edges}
$L(r,b,h)$ is a graph in the sense of \cref{def:pebbling}, every vertex has at most two
predecessors, $|\mu|=h$, and the number of vertices is $rb+hr$.
\end{lemma}
\begin{proof}
With $\mathrm{rk}(a_{i,j})=j$ and $\mathrm{rk}(c_{j,i})=b+jr+i$, every predecessor is a vertex of
strictly smaller rank, since $j-1<j$, $b-1<b+jr+i$, $b+jr+(i-1)<b+jr+i$ and $b+(j-1)r+(r-1)<b+jr$.
Hence $v\notin\pred(v)$ and predecessors lie in $V$. The other claims are immediate.
\end{proof}

\begin{lemma}[closure in ladders]\label{lem:ladder-closure}
Let $G=L(r,b,h)$ and let $E$ be closed relative to $W$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item If $\mu_j\in E$ and $j\notin\iota(W)$, then $c_{j,i}\in E$ for all $i<r$.
\item If $\bar a_i\in E$ and $i\notin\iota(W)$, then $a_{i,j}\in E$ for all $j<b$.
\item If $W=\emptyset$ and $z\in E$, then $\mu\subseteq E$.
\item If $\mu_j\in E$, $j\notin\iota(W)$ and $|W|\le2s$, then $|E|\ge(r\mmd2s)\,b$.
\item If $2s<r$, $|E|\le(r-2s)b-1$ and $|W|\le2s$, then $|\mu\cap E|\le2s$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Downward induction on $i$ from $r-1$. If $c_{j,i+1}\in E$, its predecessor $c_{j,i}$ lies in
$E\cup W$, and not in $W$ since $\iota(c_{j,i})=j$. (b) Likewise along the leg, since
$\iota(a_{i,j})=i$. (c) Downward induction on $j$ from $h-1$, where $\mu_{h-1}=z$. If
$\mu_{j+1}\in E$ then $c_{j+1,0}\in E$ by (a), and its predecessor $\mu_j$ lies in $E$. (d) Let
$I=\{i<r\}\setminus\iota(W)$, so $|I|\ge r\mmd2s$. For $i\in I$, (a) gives $c_{j,i}\in E$. Its
predecessor $\bar a_i$ is in $E$, and not in $W$ as $\iota(\bar a_i)=i\notin\iota(W)$, and (b) gives
the whole leg $i$ in $E$. These $|I|b$ leg vertices are distinct. (e) If $\mu_j\in E$ then
$j\in\iota(W)$, for otherwise (d) gives $|E|\ge(r-2s)b>(r-2s)b-1$, noting $(r-2s)b\ge1$. So
$\mu\cap E\subseteq\{\mu_j:j\in\iota(W)\}$, which has at most $|W|\le2s$ elements.
\end{proof}

\begin{lemma}[pebbling time on ladders]\label{lem:ladder-time}
Let $G=L(r,b,h)$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item If $2s<r$, $q\in\N$ and $2sq<h$, then every complete pebbling with $s$ pebbles takes more
than $q\bigl((r-2s)b-1\bigr)$ moves.
\item Every complete pebbling, with any number of pebbles, takes at least $h$ moves.
\item For $L_{s,n}=L(2s+1,\,n+1,\,2sn+1)$, every complete pebbling with $s$ pebbles takes more
than $n^2$ moves, and $L_{s,n}$ has at most $\bigl((2s+1)+(2s+1)^2\bigr)(n+1)$ vertices.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $t\le qL$ with $L=(r-2s)b-1$, \cref{lem:phase} with $p=q$ and with $2s$ in place of $q$,
together with \cref{lem:ladder-closure}(c) and (e),
gives $h=|\mu|\le 2sq$, a contradiction. (b) Apply \cref{lem:window}(b) with $n=t$ to the final
configuration. The initial part is $(\emptyset,\emptyset)$, and there is $E$ with $|E|\le t$, $z\in E$
and $E$ closed relative to $\emptyset$. By \cref{lem:ladder-closure}(c), $h=|\mu|\le|E|\le t$.
(c) Take $q=n$ in (a), using $2s<2s+1$, $2sn<2sn+1$ and $(r-2s)b-1=n$. For the size,
$rb+hr=(2s+1)(n+1)+(2sn+1)(2s+1)\le(2s+1)(n+1)+(2s+1)^2(n+1)$ since $2sn+1\le(2s+1)(n+1)$.
\end{proof}

\subsection{Clausal refutations of substituted ladder formulas}\label{sec:clausal}

\begin{definition}[built configurations]\label{def:built}
Fix a CNF formula $Q$, numbers $k,s\in\N$ and an inference relation $R$ between configurations of
formulas and formulas. Consider the proof system of \cref{def:derivation} with lines the formulas,
$\mathrm{Ax}=\{\dnf A:A\in Q\}$, inference relation $R$ and the admissibility $\Ok$ of
\cref{def:Rk}, so that $\Ok(\Dc)$ holds if and only if $|\Dc|\le s$ and every term of every formula
of $\Dc$ has width at most $k$. For $l\in\N$ let $\Bt(l)$ be the set of configurations $H$ for which
there is a derivation in this system that starts at $\emptyset$, ends exactly at $H$, and has length
at most $l$. When $R$ is the syntactic $\Res{1}$ rule and $k=1$ we write $\Bt_s(l)$.
\end{definition}

This admissibility holds for the empty configuration and is inherited by subsets. The semantic
rule, the syntactic rules, and the clausal rule below are monotone, in the sense that an inference
from $\Dc$ is also an inference from every $\Dc'\supseteq\Dc$, since enlarging the configuration
keeps every premise.

\begin{lemma}[calculus of built configurations]\label{lem:built}
The following hold.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item $\emptyset\in\Bt(0)$, and $\Bt(l)\subseteq\Bt(l')$ for $l\le l'$.
\item If $H\in\Bt(l)$ and $H'\subseteq H$ then $H'\in\Bt(l)$.
\item If $R$ is monotone, $H\in\Bt(l)$, $H\cup E$ is admissible, and every $X\in E$ is an axiom or
can be inferred from $H$, then $H\cup E\in\Bt(l+|E|)$.
\item If $H\in\Bt(l)$ and $\bot\in H$, then there is a refutation of length at most $l$.
\item A syntactic $\Res{k}$ refutation in formula space $s$ is one in formula space $s'$ and width
$k'$ for all $s'\ge s$ and $k'\ge k$, with the same downloads and length.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) holds since $\Ok(\emptyset)$. (2) Erase the members of $H\setminus H'$ one at a time. (3) Add the members of $E$
one at a time by downloads or inferences. The intermediate configurations are subsets of $H\cup E$,
hence admissible, and inferences from $H$ remain inferences from the larger configurations by
monotonicity. (4) is immediate. (5) Admissibility is monotone in $s$ and $k$.
\end{proof}

Fix $k\ge1$ and let $B$ be the block map $B(v)=\{\langle v,j\rangle:j\le k\}$. It is disjoint on $\N$
with $|B(v)|=k+1$ for all $v$. Write
$\oplus=\oplus_B$, $w_k=3(k+1)$, $\kappa_1=2^{k+1}$, $\kappa_3=2^{3(k+1)}$, $\kappa=\kappa_1+\kappa_3$,
$\room(m)=m\kappa_1+\kappa$ and $S_k=\room(2)$.

\begin{definition}[clausal system and boards]\label{def:clausal}
The \emph{clausal system} $\Cw_w$ is semantic $\Res{k}$ in which an inference of $\varphi$ from $\Dc$ is
allowed only if moreover $\varphi=\dnf C$ for a proper clause $C$ with $|C|\le w$. For a set $V$ of
vertices let $X_V=\{\{x_v\}:v\in V\}$ and $\Board(V)=X_V[\oplus]$. For a graph $G$ write
$Q_G=\Peb_G[\oplus]$. In this subsection $\Bt(l)$ refers to $\Cw_{w_k}$ with axioms from $Q_G$, width
$k$ and formula space $s$, and we say that $\Board(V)$ is \emph{reachable at cost $l$ in space $s$}
if $\Board(V)\in\Bt(l)$.
\end{definition}

\begin{lemma}\label{lem:bundle}
(a) We have $|A[\oplus]|\le2^{|A|(k+1)}$, so $|\{x_v\}[\oplus]|\le\kappa_1$ and $|A[\oplus]|\le\kappa_3$ if
$|A|\le3$, and $A[\oplus]$ consists of proper clauses of width at most $|A|(k+1)$.
(b) An assignment $\alpha$ satisfies $A[\oplus]$ if and only if $\alpha\models_\oplus A$, and
$\alpha\models\Board(V)$ if and only if $\oplus_v(\alpha)=1$ for all $v\in V$.
\end{lemma}
\begin{proof}
Both parts follow from \cref{lem:encoding} with $c=|A|$ and $r=k+1$, since $\oplus$ is
$k$-non-authoritarian on $\N$ by \cref{lem:parity}, noting that $\{x_v\}[\oplus]$ expresses
$\oplus_v=1$.
\end{proof}

\begin{lemma}[one axiom step]\label{lem:derive}
Let $G$ be a graph, let $\Board(V)$ be reachable at cost $l$ in space $s$ with $|V|\le m$ and
$\room(m)\le s$, let $A\in\Peb_G$ with $|A|\le3$, and let $\mathcal Y$ be a set of at most $\kappa_1$
formulas of the form $\dnf C$ with $C$ proper and $|C|\le w_k$, such that every $\alpha$ with
$\oplus_v(\alpha)=1$ for $v\in V$ and $\alpha\models_\oplus A$ satisfies $\mathcal Y$. Then
$\Board(V)\cup A[\oplus]\cup\mathcal Y$ is reachable at cost $l+\kappa$ in space $s$.
\end{lemma}
\begin{proof}
All formulas involved are $1$-DNFs, hence of width at most $k$, and
$|\Board(V)\cup A[\oplus]\cup\mathcal Y|\le m\kappa_1+\kappa_3+\kappa_1=\room(m)\le s$. The formulas
of $A[\oplus]$ are downloads, since $A[\oplus]\subseteq Q_G$. Each $\varphi\in\mathcal Y$ is a legal
$\Cw_{w_k}$ inference from $\Board(V)\cup A[\oplus]$ by \cref{lem:bundle}(b). \Cref{lem:built}(3)
twice gives cost $l+|A[\oplus]|+|\mathcal Y|\le l+\kappa$.
\end{proof}

\begin{lemma}[placing a vertex]\label{lem:place}
Let $\Board(V)$ be reachable at cost $l$ in space $s$ with $|V|\le m$ and $\room(m)\le s$, let $v$ be a
vertex with $|\pred(v)|\le2$ and $\pred(v)\subseteq V$, and let $U\subseteq V$. Then
$\Board(U\cup\{v\})$ is reachable at cost $l+\kappa$ in space $s$.
\end{lemma}
\begin{proof}
Apply \cref{lem:derive} with $A=A_v$, which has $|A_v|\le3$, and $\mathcal Y=\{x_v\}[\oplus]$. If
$\oplus_u(\alpha)=1$ for all $u\in\pred(v)$ and $\alpha\models_\oplus A_v$, the satisfied literal of
$A_v$ must be $x_v$, so $\alpha\models\{x_v\}[\oplus]$. Then erase down to
$\Board(U\cup\{v\})\subseteq\Board(V)\cup\{x_v\}[\oplus]$ (\cref{lem:built}(2)).
\end{proof}

\begin{lemma}[finishing]\label{lem:finish}
If $\Board(\{z\})$ is reachable at cost $l$ in space $s\ge S_k$, then $Q_G$ has a $\Cw_{w_k}$
refutation in formula space $s$ and width $k$ of length at most $l+\kappa$.
\end{lemma}
\begin{proof}
Apply \cref{lem:derive} with $m=2$, $A=\{\neg x_z\}$ and $\mathcal Y=\{\bot\}$, where $\bot=\dnf\emptyset$
and $|\mathcal Y|=1\le\kappa_1$. No $\alpha$ has both $\oplus_z(\alpha)=1$ and
$\alpha\models_\oplus\neg x_z$, so the condition is vacuous.
\end{proof}

\begin{lemma}[ladder strategies]\label{lem:ladder-upper}
Let $G=L(r,b,h)$ and $Q=Q_G$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item (Legs) If $\Board(U)$ is reachable at cost $l$ in space $s$, $|U|\le m$,
$\room(m+1)\le s$, $i<r$ and $j<b$, then $\Board(U\cup\{a_{i,j}\})$ is reachable at cost
$l+(j+1)\kappa$.
\item If $s\ge S_k$, then $Q$ has a $\Cw_{w_k}$ refutation in formula space $s$ of length at most
$hr(b+1)\kappa+\kappa$.
\item $Q$ has a $\Cw_{w_k}$ refutation in formula space $\room(r+1)$ of length at most
$(rb+hr+1)\kappa$.
\end{enumerate}
\end{lemma}
\begin{proof}
All vertices have at most two predecessors (\cref{lem:ladder-edges}).

(a) Induction on $j$. For $j=0$ place $a_{i,0}$, which has no predecessors, from $V=U$ keeping $U$
(\cref{lem:place} with $|U|\le m+1$). For $j+1$, from $\Board(U\cup\{a_{i,j}\})$, whose vertex set
$U\cup\{a_{i,j}\}$ has at most $m+1$ elements, place $a_{i,j+1}$, whose predecessor $a_{i,j}$ is present, keeping $U$.

(b) Note $\room(2)=S_k\le s$ and $|\prv(j,i)|\le1$. We show by induction on $i\le r$ that
$\Board(\prv(j,i))$ is reachable at cost $l+i(b+1)\kappa$ whenever $j<h$ and $\Board(\prv(j,0))$ is
reachable at cost $l$, where $\prv(j,r)$ is read as $\{c_{j,r-1}\}$. For $i<r$, (a) with $m=1$,
$U=\prv(j,i)$ and $j'=b-1$ reaches $\Board(\prv(j,i)\cup\{\bar a_i\})$ at extra cost $b\kappa$. The
set of vertices encoded by this board, $\prv(j,i)\cup\{\bar a_i\}$, is exactly $\pred(c_{j,i})$ and
has at most $2$ elements, and placing $c_{j,i}$ keeping $\emptyset$
reaches $\Board(\{c_{j,i}\})=\Board(\prv(j,i+1))$ at extra cost $\kappa$. Since $\prv(j,r)=\prv(j+1,0)$,
induction on $j$ starting from $\Board(\prv(0,0))=\Board(\emptyset)=\emptyset$ at cost $0$ shows that
$\Board(\{\mu_{h-1}\})=\Board(\{z\})$ is reachable at cost $hr(b+1)\kappa$, and \cref{lem:finish} adds
$\kappa$.

(c) Let $s=\room(r+1)$ and $\mathrm{cache}_i=\{\bar a_0,\dots,\bar a_{i-1}\}$. By (a) with $m=r$,
$\Board(\mathrm{cache}_i)$ is reachable at cost $ib\kappa$ for $i\le r$. Then, for each row $j$ and
$i<r$, place $c_{j,i}$ from $\prv(j,i)\cup\mathrm{cache}_r$, which has at most $r+1$ elements and
contains $\pred(c_{j,i})$, keeping $\mathrm{cache}_r$. This reaches
$\Board(\prv(j,i+1)\cup\mathrm{cache}_r)$ at extra cost $\kappa$. After all $h$ rows,
$\Board(\{z\}\cup\mathrm{cache}_r)$ is reachable at cost $rb\kappa+hr\kappa$. Erase down to
$\Board(\{z\})$ and apply \cref{lem:finish}, using $S_k=\room(2)\le\room(r+1)$.
\end{proof}

\begin{lemma}[size of substituted ladder formulas]\label{lem:ladder-size}
Let $G=L(r,b,h)$. Every clause of $Q_G$ is proper of width at most $w_k$,
$|Q_G|\le(rb+hr+1)\kappa_3$, and $rb+hr\le|\Vars(Q_G)|\le w_k|Q_G|$.
\end{lemma}
\begin{proof}
Each clause of $\Peb_G$ has at most $3$ literals, and $\Peb_G$ has at most $|V|+1$ clauses. Apply
\cref{lem:encoding} with $c=3$ and $r=k+1$. For the lower bound fix one variable $e_v\in B(v)$ per
vertex, distinct by disjointness. The clause $A_v$ is proper as $v\notin\pred(v)$, so by
\cref{lem:proj-ends}(a), applied to $\oplus$, which is $k$-non-authoritarian by \cref{lem:parity},
some $\alpha$ has $\alpha\not\models_\oplus A_v$. As $A_v[\oplus]$ is a substitution, $\alpha$
falsifies some clause $\chi(V_{A_v},T)\in Q_G$, whose variable set is $V_{A_v}\ni e_v$.
\end{proof}

\subsection{Compiling clausal steps into resolution with weakening}\label{sec:compile}

Let $\Nodes(0)=1$ and $\Nodes(n+1)=2\Nodes(n)+1$, so that $\Nodes(n)=2^{n+1}-1\ge1$. In this
subsection $\Bt_s(l)$ refers to syntactic $\Res{1}$ derivations from a fixed CNF formula $Q$ in
formula space $s$.

\begin{lemma}[decision-tree simulation]\label{lem:local}
Let $H\in\Bt_s(l)$, $\Dc\subseteq H$, let $C$ be a proper clause with $\Dc\models C$, and let $V$ be a
set with $|V|\le n$ such that every member of $\Dc$ is $\dnf U$ for a clause $U$ with
$\Vars(U)\subseteq V\cup\Vars(C)$. If $|H|+2n+1\le s$, then $H\cup\{\dnf C\}\in\Bt_s(l+\Nodes(n))$.
More precisely, there is a derivation from $H$ to $H\cup\{\dnf C\}$ in formula space $s$ without
downloads, of length at most $\Nodes(n)$, in which every inference is a cut on one literal between
two clauses or a weakening in the sense of \cref{def:resweak}, and appending it to a derivation from
$\emptyset$ to $H$ with $d$ downloads and length $l$ gives a derivation from $\emptyset$ to
$H\cup\{\dnf C\}$ with $d$ downloads and length at most $l+\Nodes(n)$.
\end{lemma}
\begin{proof}
\emph{Base case.} Suppose $V\setminus\Vars(C)=\emptyset$. Let $\alpha$ falsify every literal of $C$
(\cref{lem:consistent}). As $\Dc\models C$, some $\dnf U\in\Dc$ is falsified by $\alpha$, with
$\Vars(U)\subseteq\Vars(C)$. For $x\in U$ take $y\in C$ with $\var y=\var x$. Then $\alpha$ falsifies
both, so $\sgn x=\sgn y$ and $x=y$. Thus $U\subseteq C$, and $\dnf C$ follows from $\dnf U\in H$ by
one weakening. The new configuration has at most $|H|+1\le s$ formulas, all of width at most $1$.

Induction on $n$. For $n=0$, $V=\emptyset$ and the base case costs $1=\Nodes(0)$. For $n+1$, if
$V=\emptyset$ use the base case, as $1\le\Nodes(n+1)$. Otherwise pick $i\in V$. If $i\in\Vars(C)$,
apply the induction hypothesis to $V\setminus\{i\}$. Otherwise, for $c\in\{0,1\}$ let
$C_c=C\cup\{(i,c)\}$, a proper clause with $\Dc\models C_c$ and
$V\cup\Vars(C)=(V\setminus\{i\})\cup\Vars(C_c)$. By induction, with $|V\setminus\{i\}|\le n$, derive
$\dnf C_1$ from $H$ in space $|H|+2n+1$, and then $\dnf C_0$ from $H\cup\{\dnf C_1\}$ in space
$|H|+1+2n+1$, at cost $2\Nodes(n)$. Cut on $x_i$, that is infer $\dnf C$ from $\{x_i\}\vee\dnf C$ and
$\neg\{x_i\}\cup\dnf C$, in a configuration of size at most $|H|+3\le|H|+2(n+1)+1$. Erase $\dnf C_1$
and $\dnf C_0$ unless they lie in $H\cup\{\dnf C\}$. The cost is $2\Nodes(n)+1=\Nodes(n+1)$.

The derivation constructed here starts at $H$, has no downloads, and its inferences are weakenings of
a clause $U$ with $\dnf U\in H$ and cuts on $x_i$ between two clauses, so it can be appended to any
derivation from $\emptyset$ to $H$.
\end{proof}

\begin{lemma}[compiling a clausal refutation]\label{lem:compile-clausal}
Let every clause of $Q$ be proper of width at most $w$. If $Q$ has a $\Cw_w$ refutation in formula
space $s$, with any width bound $k$, of length $l$, then $Q$ has a syntactic $\Res{1}$ refutation in
formula space $s+2sw+1$ of length at most $l\,\Nodes(sw)$. This refutation can be taken in resolution
with weakening (\cref{def:resweak}), and then every line is a clause.
\end{lemma}
\begin{proof}
Let $s^\ast=s+2sw+1$. By induction along the $\Cw_w$ refutation $\Dc_0=\emptyset,\dots,\Dc_T$ we
show that every $\Dc_t$ consists of formulas $\dnf U$ with $U$ proper and $|U|\le w$, and is in
$\Bt_{s^\ast}(t'\Nodes(sw))$, where $t'$ is the length of the first $t$ steps. A download of $\dnf A$
is copied, with $|\Dc_t|\le s\le s^\ast$ and cost $1\le\Nodes(sw)$. An erasure is copied. An
inference $\Dc_t=\Dc_{t-1}\cup\{\dnf C\}$ has $C$ proper, $|C|\le w$ and $\Dc_{t-1}\models C$. Let $V$
be the set of variables of the formulas in $\Dc_{t-1}$, so $|V|\le|\Dc_{t-1}|w\le sw$, and apply
\cref{lem:local} with $H=\Dc=\Dc_{t-1}$ and $n=sw$, using $|\Dc_{t-1}|+2sw+1\le s^\ast$. Downloads and
erasures are steps of resolution with weakening, and by the second part of \cref{lem:local} so are the
inferences of the derivations appended at every inference. So the refutation is one in resolution
with weakening, and its lines are clauses.
\end{proof}

\subsection{Proof of the constant-space gap}\label{sec:gap-proof}

\begin{proposition}[explicit witnesses in \cref{thm:gap}]\label{prop:constants}
Let $k\ge1$, put $\beta(s)=(1+k+k2^{k+1})^{k-1}s^k$, $\pi(s)=2\beta(s)+1$, $R=2\pi(s)+1$ and
$S'(s)=(R+1)\kappa_1+\kappa$, and let
\begin{gather*}
s_0=(2w_k+1)S_k+1,\qquad s'=(2w_k+1)S'(s)+1,\qquad c_1=(R+R^2+1)\kappa_3,\\
c_2=(2R^2+1)\,\kappa\,\Nodes(w_kS_k),\qquad c_3=(R+R^2+1)\,\kappa\,\Nodes(w_kS'(s)).
\end{gather*}
For every $s\ge s_0$ we have $s<s'$, and for every $n\in\N$ the formula $Q=Q_G$ for the ladder graph
$G=L(R,\,n+1,\,2\pi(s)n+1)$, with the block map $B$ fixed at the start of this section, has
properties~1 to~6 of \cref{thm:gap} with these values, where the refutations of items~4 and~6 are
refutations in resolution with weakening: every inference is a cut on a single literal between
clauses or a weakening, and every line is a clause.
\end{proposition}

\begin{proof}[Proof of \cref{thm:gap,prop:constants}]
Let $k\ge1$ and use the notation of \cref{prop:constants}, with $s_0=(2w_k+1)S_k+1$. Let $s\ge s_0$,
$\pi=\pi(s)$ and $R=2\pi+1$, and for $n\in\N$ let $G=L_{\pi,n}=L(R,n+1,2\pi n+1)$ and $Q=Q_G$. Write
$b_n=n+1$ and $h=2\pi n+1$, so the number of vertices is $Rb_n+hR\le(R+R^2)(n+1)$ by
\cref{lem:ladder-time}(c).

\emph{Items 1 and 2.} By \cref{lem:ladder-size}, the clauses are proper of width at most
$w_k=3(k+1)$, $n+1\le Rb_n\le|\Vars(Q)|\le3(k+1)|Q|$, and
$|Q|\le((R+R^2)(n+1)+1)\kappa_3\le(R+R^2+1)\kappa_3(n+1)=c_1(n+1)$.

\emph{Item 3.} A semantic $\Res{k}$ refutation of $Q$ in formula space $s$ with $d$ downloads and
length $l$ gives, by \cref{thm:pebbling}, a complete pebbling of $G$ with $2\beta(s)+1=\pi$ pebbles
in $t$ moves with $t+1\le4d$. By \cref{lem:ladder-time}(c) with $\pi$ in place of $s$, $n^2<t<4d$, and
$d\le l$.

\emph{Item 5.} For any formula space the same argument gives a complete pebbling in $t$ moves with
$t+1\le4d$, and \cref{lem:ladder-time}(b) gives $t\ge h=2\pi n+1\ge n+1$, so $n+1\le t<4d$.

\emph{Item 4.} By \cref{lem:ladder-upper}(b) with space $S_k$, $Q$ has a $\Cw_{w_k}$ refutation in
formula space $S_k$ of length at most $hR(b_n+1)\kappa+\kappa$. Since $h\le R(n+1)$, as
$2\pi n+1\le(2\pi+1)(n+1)$, and $b_n+1\le2(n+1)$, this is at most
$R(n+1)\cdot R\cdot2(n+1)\kappa+(n+1)^2\kappa=(2R^2+1)\kappa(n+1)^2$. \Cref{lem:compile-clausal}
turns it into a refutation in resolution with weakening, which is a syntactic $\Res{1}$ refutation
(\cref{def:resweak}), in formula space $(2w_k+1)S_k+1=s_0\le s$
(\cref{lem:built}(5)) of length at most $(2R^2+1)\kappa(n+1)^2\Nodes(w_kS_k)=c_2(n+1)^2$.

\emph{Item 6.} By \cref{lem:ladder-upper}(c), $Q$ has a $\Cw_{w_k}$ refutation in formula space
$\room(R+1)=S'(s)$ of length at most $(Rb_n+hR+1)\kappa\le(R+R^2+1)\kappa(n+1)$, and
\cref{lem:compile-clausal} gives a refutation in resolution with weakening in formula space
$(2w_k+1)S'(s)+1=s'$ of length at most $(R+R^2+1)\kappa\Nodes(w_kS'(s))(n+1)=c_3(n+1)$.

\emph{The inequality $s<s'$.} Since $s\le s^k$ for $k\ge1$ and $(1+k+k2^{k+1})^{k-1}\ge1$, we have
$s\le\beta(s)$, so $s<2\pi+2=R+1\le(R+1)\kappa_1\le S'(s)<s'$.
\end{proof}

\begin{corollary}[tightness of the gap at space $s$]\label{cor:gap-tight}
In \cref{thm:gap} the formula $Q$ also has a semantic $\Res{k}$ refutation in formula space $s$ of
length at most $c_2(n+1)^2$. So at space $s$ the least number of downloads and the least length of
semantic $\Res{k}$ refutations of $Q$ both lie between $n^2/4$ and $c_2(n+1)^2$.
\end{corollary}
\begin{proof}
Every syntactic step is sound and every line of a syntactic $\Res{1}$ refutation has terms of width
at most $1\le k$, so the refutation of item~4 is a semantic $\Res{k}$ refutation with the same
counts. The rest is item~3.
\end{proof}

\section{A space hierarchy for \texorpdfstring{$k$}{k}-DNF resolution}\label{sec:hierarchy}

This section proves \cref{cor:hierarchy}. \Cref{sec:const-space} gives syntactic $\Res{k+1}$
refutations of $\Peb_G[\oplus_B]$ with blocks of size $k+1$ in constant formula space and linear
length, for all graphs of in-degree at most $2$ that admit a rank function. \Cref{sec:runs,sec:gt}
prove a lower bound on the black-white pebbling price of the graphs of Gilbert and Tarjan
\cite{gilbert1978variations}, built from an arbitrary $\nu$-family of superconcentrators with $\nu\ge172$, following the
presentation of their method in \cite[Sections~3, 5 and~7]{nordstromwine}. \Cref{sec:quadratic}
builds the graphs from superconcentrators of quadratic size and proves \cref{cor:hierarchy}.
Throughout, $\langle\cdot,\cdot\rangle$ is the pairing of \cref{def:ladder}, and $\Nlt n=\{j\in\N:j<n\}$.

\subsection{Constant-space refutations in \texorpdfstring{$\Res{k+1}$}{R(k+1)}}\label{sec:const-space}

Ben-Sasson and Nordstr\"om state that $\Res{k+1}$ refutes the formulas of their space hierarchy in
constant formula space and linear length \cite[Theorem~2.5]{bensasson2011understanding}. The
refutation below keeps one formula $\Lambda_S$, which lists for a set $S$ of vertices the full terms
on the blocks $B(v)$, $v\in S$, of even parity, and it sweeps the vertices in order of decreasing
rank, replacing $S$ by $(S\setminus\{v\})\cup\pred(v)$.

In \cref{def:derivable,lem:derivable,lem:distribute,lem:cut-terms,lem:parity-build} fix a CNF
formula $Q$ and $K,s\in\N$, and let $\Bt(l)$ be as in \cref{def:built} for the axioms of $Q$, the
syntactic $\Res{K}$ rule, width $K$ and formula space $s$. Recall $T\vee A=\{T\}\cup A$ and
$\neg T=\{\{\neglit\ell\}:\ell\in T\}$ for a term $T$ and a formula $A$ (\cref{def:Rk}). For a
literal $y$ we write $y\vee A=\{\{y\}\}\cup A$ and $y\wedge A=\{t\cup\{y\}:t\in A\}$.

\begin{definition}[derivable formulas]\label{def:derivable}
Let $w,c\in\N$. A formula $X$ is \emph{$(w,c)$-derivable} if $H\cup\{X\}\in\Bt(l+c)$ for every
$l\in\N$ and every configuration $H\in\Bt(l)$ with $|H|+w\le s$.
\end{definition}

\begin{lemma}\label{lem:derivable}
The following hold.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Let $H\in\Bt(l)$ with $|H|+1\le s$, and let $X$ be a formula whose terms have width at most $K$
such that $X=\dnf A$ for some $A\in Q$ or $X$ is a syntactic $\Res{K}$ inference from $H$. Then
$H\cup\{X\}\in\Bt(l+1)$.
\item Every term of every formula of a configuration in $\Bt(l)$ has width at most $K$.
\item If $X$ is $(w,c)$-derivable, $w\le w'$ and $c\le c'$, then $X$ is $(w',c')$-derivable.
\item If $A\in Q$ and every term of $\dnf A$ has width at most $K$, then $\dnf A$ is
$(1,1)$-derivable.
\end{enumerate}
\end{lemma}
\begin{proof}
(b) holds because the last configuration of a derivation is admissible. (a) is \cref{lem:built}(3)
with $E=\{X\}$, as $H\cup\{X\}$ has at most $|H|+1\le s$ formulas, all of whose terms have width at
most $K$ by (b). (c) If $|H|+w'\le s$ then $|H|+w\le s$, and $\Bt(l+c)\subseteq\Bt(l+c')$ by
\cref{lem:built}(1). (d) follows from (a).
\end{proof}

\begin{definition}[parity formulas]\label{def:parity-formula}
For finite $b,T\subseteq\N$ let $m_b(T)=\{(i,[i\in T]):i\in b\}$, the full term on $b$ whose positive
literals are those on $T\cap b$. For $p\in\{0,1\}$ let
$\Pf_p(b)=\{m_b(T):T\subseteq b,\ [|T|\text{ is odd}]=p\}$.
\end{definition}

Thus $\Pf_0(B(v))$ consists of the full terms on $B(v)$ with an even number of positive literals, and
$\Pf_1(B(v))$ of those with an odd number.

\begin{lemma}\label{lem:parity-formula}
Let $b,T\subseteq\N$ be finite and $p\in\{0,1\}$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\{\neglit\ell:\ell\in m_b(T)\}=\chi(b,T)$, so $\neg m_b(T)=\dnf{\chi(b,T)}$.
\item If $i\notin b$, then $\Pf_p(b\cup\{i\})=(\neg x_i\wedge\Pf_p(b))\cup(x_i\wedge\Pf_{1-p}(b))$.
\item $\Pf_p(\{i\})=\{\{(i,p)\}\}$ for every $i\in\N$.
\item Every term of $\Pf_p(b)$ has width at most $|b|$, and $|\Pf_p(b)|\le2^{|b|}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Both sides are $\{(i,1-[i\in T]):i\in b\}$ (\cref{def:encoding}). (b) Split the sets
$T\subseteq b\cup\{i\}$ according to whether $i\in T$. In both cases
$m_{b\cup\{i\}}(T)=m_b(T\setminus\{i\})\cup\{(i,[i\in T])\}$, and the parity of $|T|$ is that of
$|T\setminus\{i\}|$ if $i\notin T$ and the opposite one if $i\in T$. (c) is (b) with $b=\emptyset$,
since $\Pf_0(\emptyset)=\{\emptyset\}$ and $\Pf_1(\emptyset)=\emptyset$. (d) $|m_b(T)|\le|b|$, and
$b$ has $2^{|b|}$ subsets.
\end{proof}

\begin{lemma}[distributing a literal]\label{lem:distribute}
Let $y$ be a literal and let $W,N,R$ be formulas with $R\subseteq N$ and $|t\cup\{y\}|\le K$ for all
$t\in W$. If $H\cup\{W\cup N\}\in\Bt(l)$, $y\vee R\in H$ and $|H|+3\le s$, then
$H\cup\{(y\wedge W)\cup N\}\in\Bt(l+2|W|)$.
\end{lemma}
\begin{proof}
Induction on $W$. For $W=\emptyset$ there is nothing to do. Let $W=W'\cup\{a\}$ with $a\notin W'$.
Since $W\cup N=W'\cup(N\cup\{a\})$ and $R\subseteq N\cup\{a\}$, the induction hypothesis gives
$H\cup\{a\vee M\}\in\Bt(l+2|W'|)$ with $M=(y\wedge W')\cup N$. Infer $y\vee M$ from $y\vee R\in H$ by
weakening, as $R\subseteq M$; the term $\{y\}$ has width at most $K$ by \cref{lem:derivable}(b).
Then $\wedge$-introduction infers $(a\cup\{y\})\vee M=(y\wedge W)\cup N$ from $a\vee M$ and
$y\vee M$. Both inferences cost one each by \cref{lem:derivable}(a), which applies as $|H|+3\le s$, and
erasing $a\vee M$ and $y\vee M$ (\cref{lem:built}(2)) leaves
$H\cup\{(y\wedge W)\cup N\}$ at cost $l+2|W'|+2=l+2|W|$.
\end{proof}

\begin{lemma}[cutting terms]\label{lem:cut-terms}
Let $W,N,C$ be formulas with $C\subseteq N$. If $H\cup\{W\cup N\}\in\Bt(l)$, the formula
$\neg a\cup C$ is $(w,c)$-derivable for every $a\in W$, and $|H|+w+3\le s$, then
$H\cup\{N\}\in\Bt(l+|W|(c+1))$.
\end{lemma}
\begin{proof}
Induction on $W$. For $W=W'\cup\{a\}$ with $a\notin W'$, the induction hypothesis applied to
$N\cup\{a\}\supseteq C$ gives $H\cup\{a\vee N\}\in\Bt(l+|W'|(c+1))$. As $|H\cup\{a\vee N\}|+w\le s$,
the formula $\neg a\cup C$ can be added at cost $c$. The cut on $a$ between $a\vee N$ and
$\neg a\cup C$ infers $N\cup C=N$ at cost $1$ by \cref{lem:derivable}(a), as $|H|+3\le s$. Erasing
$a\vee N$ and $\neg a\cup C$ leaves $H\cup\{N\}$ at cost $l+|W|(c+1)$.
\end{proof}

\begin{lemma}[parity build]\label{lem:parity-build}
For all $n,w,c\in\N$ there are $w',c'\in\N$ such that for every CNF formula $Q$, all $K,s\in\N$,
every finite $b\subseteq\N$ with $|b|=n+1\le K$, every $p\in\{0,1\}$ and every formula $C$ whose
terms have width at most $K$ the following holds. If $\neg\sigma\cup C$ is $(w,c)$-derivable for
every $\sigma\in\Pf_{1-p}(b)$, then $\Pf_p(b)\cup C$ is $(w',c')$-derivable.
\end{lemma}
\begin{proof}
Induction on $n$. For $n=0$ we have $b=\{i\}$, and by \cref{lem:parity-formula}(c) the only
$\sigma\in\Pf_{1-p}(b)$ is $\{(i,1-p)\}$, with $\neg\sigma\cup C=\{\{(i,p)\}\}\cup C=\Pf_p(b)\cup C$.
Take $w'=w$ and $c'=c$.

For the step let $(w_1,c_1)$ be given by the induction hypothesis for $n$, and put
$w'=w_1+w+5$ and $c'=2c_1+2^{n+1}(c+5)+2$. Write $b=b_0\cup\{i\}$ with $i\notin b_0$ and
$|b_0|=n+1$, and $\Pf_q=\Pf_q(b_0)$ for $q\in\{0,1\}$. By \cref{lem:parity-formula}(b), $\sigma\cup\{x_i\}\in\Pf_{1-p}(b)$ for
$\sigma\in\Pf_p$ and $\sigma\cup\{\neg x_i\}\in\Pf_{1-p}(b)$ for $\sigma\in\Pf_{1-p}$. Since
$\neg(\sigma\cup\{y\})\cup C=\neg\sigma\cup(\neglit y\vee C)$, the hypothesis says that
\[
\neg\sigma\cup(\neg x_i\vee C)\ \ (\sigma\in\Pf_p)\qquad\text{and}\qquad
\neg\sigma\cup(x_i\vee C)\ \ (\sigma\in\Pf_{1-p})
\]
are $(w,c)$-derivable. Let $H\in\Bt(l)$ with $|H|+w'\le s$. The following steps add formulas to $H$ and
erase them again, and the conditions on $|H|$ in the lemmas they use hold as $|H|+w'\le s$.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item The induction hypothesis for $b_0$, parity $1-p$ and the formula $\neg x_i\vee C$ adds
$L_1=\neg x_i\vee\Pf_{1-p}\cup C$ at cost $c_1$, and for parity $p$ and $x_i\vee C$ it adds
$L_2=x_i\vee\Pf_p\cup C$ at cost $c_1$.
\item Weaken $L_1$ to $\Pf_{1-p}\cup N$ with $N=\neg x_i\vee\Pf_p\cup C$ and erase $L_1$. Since
$L_2=x_i\vee R$ with $R=\Pf_p\cup C\subseteq N$, \cref{lem:distribute} gives
$Z=(x_i\wedge\Pf_{1-p})\cup N$ at cost at most $2\cdot2^{n+1}$ (\cref{lem:parity-formula}(d)).
\item The cut on the term $\{x_i\}$ between $L_2$ and
$Z=\neg\{x_i\}\cup\bigl((x_i\wedge\Pf_{1-p})\cup\Pf_p\cup C\bigr)$ infers
$Y=\Pf_p\cup(x_i\wedge\Pf_{1-p})\cup C$. Erase $L_2$.
\item Now $Z=\Pf_p\cup N'$ with $N'=(x_i\wedge\Pf_{1-p})\cup(\neg x_i\vee C)$, and $\neg x_i\vee C\subseteq N'$.
\Cref{lem:cut-terms}, applied to $H\cup\{Y\}$ with the derivable formulas
$\neg\sigma\cup(\neg x_i\vee C)$ for $\sigma\in\Pf_p$, replaces $Z$ by
$X=\neg x_i\vee(x_i\wedge\Pf_{1-p})\cup C$ at cost at most $2^{n+1}(c+1)$.
\item Since $Y=\Pf_p\cup R'$ and $X=\neg x_i\vee R'$ with $R'=(x_i\wedge\Pf_{1-p})\cup C$,
\cref{lem:distribute} gives $(\neg x_i\wedge\Pf_p)\cup(x_i\wedge\Pf_{1-p})\cup C$ at cost at most
$2\cdot2^{n+1}$, and this is $\Pf_p(b)\cup C$ by \cref{lem:parity-formula}(b). Erase $X$.
\end{enumerate}
All terms have width at most $|b|\le K$ or are terms of $C$, and the total cost is at most
$2c_1+2+2^{n+1}(c+1)+4\cdot2^{n+1}=c'$.
\end{proof}

\begin{lemma}[axioms of the substituted formula]\label{lem:xor-axiom}
The following hold.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Let $F$ be a CNF formula, let $B$ be a block map that is disjoint on $\Vars(F)$, let $A\in F$,
and let $f$ map $\N$ to finite subsets of $\N$ such that, for every literal $(i,c)\in A$,
$f(i)\subseteq B(i)$, and $|f(i)|$ is odd if and only if $c=0$. Then
$\bigcup_{i\in\Vars(A)}\chi(B(i),f(i))\in F[\oplus_B]$.
\item Let $G=(V,z,\pred)$ be a graph. Then $V\subseteq\Vars(\Peb_G)$, and
$\Vars(A_v)=\{v\}\cup\pred(v)$ for every $v\in\N$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $T=\bigcup_{i\in\Vars(A)}f(i)\subseteq V_A$. Since $B$ is disjoint on $\Vars(A)$, we have
$T\cap B(i)=f(i)$ for $i\in\Vars(A)$. So $\oplus_B$ reads the variable $i$ of a literal $(i,c)\in A$
under $\mathbf 1_T$ as $[|f(i)|\text{ is odd}]=1-c$, and $\mathbf 1_T$ falsifies $A$ under $\oplus_B$.
Hence $\chi(V_A,T)\in A[\oplus_B]$ (\cref{def:encoding}), and
$\chi(V_A,T)=\bigcup_{i\in\Vars(A)}\chi(B(i),T\cap B(i))=\bigcup_{i\in\Vars(A)}\chi(B(i),f(i))$.
(b) $A_v$ contains $x_v$ and the literals $\neg x_u$, $u\in\pred(v)$ (\cref{def:pebbling}).
\end{proof}

For a block map $B$ and a finite $S\subseteq\N$ let $\Lambda_S=\bigcup_{x\in S}\Pf_0(B(x))$, so that
$\Lambda_\emptyset=\bot$.

\begin{lemma}[several blocks]\label{lem:parity-blocks}
For all $k,m,w,c\in\N$ there are $w',c'\in\N$ such that for every CNF formula $Q$, every $s$, every
block map $B$, every finite $P\subseteq\N$ with $|P|\le m$ and $|B(u)|=k+1$ for $u\in P$, and every
formula $C$ whose terms have width at most $k+1$, the following holds for derivability with respect
to $Q$, $K=k+1$ and $s$. If the formula $\bigcup_{u\in P}\dnf{\chi(B(u),f(u))}\cup C$ is
$(w,c)$-derivable for every map $f$ from $\N$ to finite subsets of $\N$ with $f(u)\subseteq B(u)$ and
$|f(u)|$ odd for all $u\in P$, then $\Lambda_P\cup C$ is $(w',c')$-derivable.
\end{lemma}
\begin{proof}
Induction on $m$. For $m=0$ we have $P=\emptyset$, and the hypothesis for any $f$ says that $C$ is
$(w,c)$-derivable. For the step let $(w_1,c_1)$ be given for $m$, let $(w_2,c_2)$ be given by
\cref{lem:parity-build} for $n=k$ and $(w_1,c_1)$, and put $w'=w_1+w_2$ and $c'=c_1+c_2$. If
$|P|\le m$ the claim follows from the induction hypothesis and \cref{lem:derivable}(c). Otherwise
$P=P_0\cup\{u\}$ with $u\notin P_0$ and $|P_0|=m$. Let $\sigma=m_{B(u)}(T)\in\Pf_1(B(u))$, so
$|T|$ is odd and $\neg\sigma=\dnf{\chi(B(u),T)}$ (\cref{lem:parity-formula}(a)). The induction
hypothesis for $P_0$ and the formula $\dnf{\chi(B(u),T)}\cup C$, whose terms have width at most
$k+1$, applies: for $f$ odd on $P_0$, the map $f'$ that agrees with $f$ except $f'(u)=T$ is odd on
$P$, and the hypothesis for $f'$ is the required one. So $\neg\sigma\cup(\Lambda_{P_0}\cup C)$ is
$(w_1,c_1)$-derivable for every $\sigma\in\Pf_1(B(u))$, and \cref{lem:parity-build} for $b=B(u)$,
$p=0$ and the formula $\Lambda_{P_0}\cup C$ shows that $\Pf_0(B(u))\cup\Lambda_{P_0}\cup C
=\Lambda_P\cup C$ is $(w_2,c_2)$-derivable.
\end{proof}

\begin{lemma}[one vertex]\label{lem:vertex-step}
For every $k\in\N$ there are $w,c\in\N$ such that the following holds for every $s$, every graph
$G=(V,z,\pred)$, every block map $B$ that is disjoint on $J=\Vars(\Peb_G)$ with $|B(i)|=k+1$ for
$i\in J$, every configuration $H$, every $l\in\N$, every $v\in\N$ and every $S$ with $v\in S\subseteq
V$, $|\pred(v)|\le2$ and $|H|+w\le s$, where $\Bt(l)$ refers to the axioms of $\Peb_G[\oplus_B]$,
the syntactic $\Res{k+1}$ rule, width $k+1$ and formula space $s$. If $H\cup\{\Lambda_S\}\in\Bt(l)$,
then $H\cup\{\Lambda_{(S\setminus\{v\})\cup\pred(v)}\}\in\Bt(l+c)$.
\end{lemma}
\begin{proof}
Let $(w_0,c_0)$ be given by \cref{lem:parity-blocks} for $k$, $m=2$ and $w=c=1$, and put $w=w_0+3$
and $c=1+2^{k+1}(c_0+1)$. Every $x\in V$ lies in $J$ by \cref{lem:xor-axiom}(b), so $|B(x)|=k+1$.

First, for $\tau=m_{B(v)}(T)\in\Pf_0(B(v))$ the formula $\neg\tau\cup\Lambda_{\pred(v)}$ is
$(w_0,c_0)$-derivable. Indeed $\neg\tau=\dnf{\chi(B(v),T)}$ with $|T|$ even, and we apply
\cref{lem:parity-blocks} with $P=\pred(v)\subseteq V$ and $C=\neg\tau$. For $f$ odd on $\pred(v)$ let
$f'$ agree with $f$ except $f'(v)=T$, which changes no value on $\pred(v)$ as $v\notin\pred(v)$. The
literals of $A_v$ are $(v,1)$, with $|f'(v)|$ even, and $(u,0)$ for $u\in\pred(v)$, with $|f'(u)|$
odd, so by \cref{lem:xor-axiom} the clause
$\bigcup_{u\in\pred(v)}\chi(B(u),f(u))\cup\chi(B(v),T)$ belongs to $\Peb_G[\oplus_B]$, and its
formula $\bigcup_{u\in\pred(v)}\dnf{\chi(B(u),f(u))}\cup\neg\tau$ is $(1,1)$-derivable by
\cref{lem:derivable}(d).

Now let $H\cup\{\Lambda_S\}\in\Bt(l)$. Since $\Lambda_S=\Pf_0(B(v))\cup\Lambda_{S\setminus\{v\}}$,
weakening infers $\Pf_0(B(v))\cup N$ with $N=\Lambda_{S\setminus\{v\}}\cup\Lambda_{\pred(v)}$, and we
erase $\Lambda_S$. \Cref{lem:cut-terms} with $W=\Pf_0(B(v))$ and $C=\Lambda_{\pred(v)}\subseteq N$
gives $H\cup\{N\}\in\Bt(l+1+|W|(c_0+1))$, and $|W|\le2^{k+1}$ by \cref{lem:parity-formula}(d). Finally
$N=\Lambda_{(S\setminus\{v\})\cup\pred(v)}$.
\end{proof}

\begin{lemma}[sweep]\label{lem:sweep}
Let $Q$ be a CNF formula, $K,s,c\in\N$, $H$ a configuration, $G=(V,z,\pred)$ a graph,
$E$ a map from $\N$ to formulas and $\mathrm{rank}\colon\N\to\N$ with
$\mathrm{rank}(u)<\mathrm{rank}(v)$ for $v\in V$ and $u\in\pred(v)$, and write
$E_S=\bigcup_{x\in S}E(x)$. Let $\Bt(l)$ refer to $Q$, the syntactic $\Res{K}$ rule, width $K$ and
formula space $s$, and suppose that $H\cup\{E_S\}\in\Bt(l)$ implies
$H\cup\{E_{(S\setminus\{v\})\cup\pred(v)}\}\in\Bt(l+c)$ for all $l$, $v$ and $S$ with $v\in
S\subseteq V$. Then for every $U\subseteq V$ with $\pred(x)\subseteq U$ for all $x\in U$, every
$S\subseteq U$ and every $l$, if $H\cup\{E_S\}\in\Bt(l)$ then $H\cup\{\bot\}\in\Bt(l+|U|c)$.
\end{lemma}
\begin{proof}
Induction on $U$, adding an element of largest rank: every finite set is obtained from $\emptyset$ by
adding elements $a$ one at a time, each time with $\mathrm{rank}(x)\le\mathrm{rank}(a)$ for the
elements $x$ already present. If $U=\emptyset$ then $S=\emptyset$ and $E_S=\bot$. Let $U=U'\cup\{a\}$ with
$a\notin U'$ and $\mathrm{rank}(x)\le\mathrm{rank}(a)$ for $x\in U'$. Then $U'$ is closed under
predecessors: a predecessor $y$ of $x\in U'$ lies in $U$ and has $\mathrm{rank}(y)<\mathrm{rank}(x)\le
\mathrm{rank}(a)$, so $y\ne a$. If $a\in S$, the hypothesis gives
$H\cup\{E_{S'}\}\in\Bt(l+c)$ with $S'=(S\setminus\{a\})\cup\pred(a)\subseteq U'$, since
$a\notin\pred(a)$. The induction hypothesis gives cost $l+c+|U'|c=l+|U|c$. If $a\notin S$, then
$S\subseteq U'$ and the induction hypothesis gives cost $l+|U'|c\le l+|U|c$.
\end{proof}

\begin{theorem}[constant-space refutations]\label{thm:constant-space}
For every $k\in\N$ there are $S,L\in\N$ such that for every graph $G=(V,z,\pred)$, every block map
$B$ and every map $\mathrm{rank}\colon\N\to\N$ the following holds. If $B$ is disjoint on
$J=\Vars(\Peb_G)$ with $|B(i)|=k+1$ for $i\in J$, $|\pred(v)|\le2$ for all $v\in V$, and
$\mathrm{rank}(u)<\mathrm{rank}(v)$ for all $v\in V$ and $u\in\pred(v)$, then $\Peb_G[\oplus_B]$ has
a syntactic $\Res{k+1}$ refutation in formula space $S$ of length at most $L(|V|+1)$.
\end{theorem}
\begin{proof}
Let $(w_0,c_0)$ be given by \cref{lem:parity-blocks} for $k$, $m=1$ and $w=c=1$, let $(w,c)$ be given
by \cref{lem:vertex-step} for $k$, and put $S=w_0+w$ and $L=c_0+c$. Let $\Bt(l)$ refer to
$\Peb_G[\oplus_B]$, the syntactic $\Res{k+1}$ rule, width $k+1$ and formula space $S$. For $f$ with
$f(z)\subseteq B(z)$ and $|f(z)|$ odd, \cref{lem:xor-axiom}(a) applied to the clause $\{\neg x_z\}$
shows $\chi(B(z),f(z))\in\Peb_G[\oplus_B]$, so $\dnf{\chi(B(z),f(z))}$ is $(1,1)$-derivable. By
\cref{lem:parity-blocks} with $P=\{z\}$ and $C=\emptyset$, $\Lambda_{\{z\}}$ is $(w_0,c_0)$-derivable,
and as $\emptyset\in\Bt(0)$ we get $\{\Lambda_{\{z\}}\}\in\Bt(c_0)$. \Cref{lem:vertex-step} with
$H=\emptyset$ gives the hypothesis of \cref{lem:sweep} for $E(x)=\Pf_0(B(x))$, and \cref{lem:sweep}
with $U=V$, which is closed under predecessors by \cref{def:pebbling}, and $\{z\}\subseteq V$ gives
$\{\bot\}\in\Bt(c_0+|V|c)$. By \cref{lem:built}(4) there is a refutation of length at most
$c_0+|V|c\le L(|V|+1)$.
\end{proof}

\subsection{Pebbling sequences and superconcentrators}\label{sec:runs}

\begin{definition}[pebbling sequences]\label{def:peb-seq}
Let $G=(V,z,\pred)$ be a graph and $s,T\in\N$. A \emph{pebbling sequence of $G$ of length $T$ with
$s$ pebbles} is a sequence of pairs $c_t=(O_t,K_t)$ of finite subsets of $\N$, $t\in\N$, such that
$K_t\subseteq O_t$ for $t\le T$ and $c_{t+1}$ arises from $c_t$ by one of the moves of
\cref{def:pebbling} with $s$ pebbles for $t<T$. For a sequence $c$ of pairs, a number $v$ is
\emph{pebbled during $[a,b]$} if $v\in O_t$ for some $t$ with $a\le t\le b$. For $u\colon\N\to\N$ and
finite $I\subseteq\N$ let $\hit_{a,b}(u,I)$ be the set of $j\in I$ such that $u(j)$ is pebbled during
$[a,b]$. For a map $\pi$ from $\N$ to finite subsets of $\N$ and a finite $X\subseteq\N$, a \emph{path
from $x$ to $y$ avoiding $X$ for $\pi$} is a sequence $x=v_0,\dots,v_m=y$ with $m\ge0$,
$v_{r-1}\in\pi(v_r)$ for $1\le r\le m$ and $v_r\notin X$ for $r\le m$.
\end{definition}

For $u\colon\N\to\N$ and $n\in\N$ we write $u_{+n}$ for the map $j\mapsto u(n+j)$.

\begin{lemma}\label{lem:hit}
Let $c$ be a sequence of pairs of finite subsets of $\N$, $u\colon\N\to\N$ and $I\subseteq\N$ finite.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item If $a'\le a$ and $b\le b'$, then $\hit_{a,b}(u,I)\subseteq\hit_{a',b'}(u,I)$.
\item If $b<a$, then $\hit_{a,b}(u,I)=\emptyset$.
\item $\hit_{a,b}(u,I)\subseteq\hit_{a,m}(u,I)\cup\hit_{m+1,b}(u,I)$ for every $m\in\N$.
\item $|\hit_{a,b}(u,\Nlt{2n})|=|\hit_{a,b}(u,\Nlt n)|+|\hit_{a,b}(u_{+n},\Nlt n)|$ for every $n\in\N$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) to (c) are immediate from the definition, and (d) splits $\Nlt{2n}$ into $\Nlt n$ and
$\{n+j:j<n\}$.
\end{proof}

\begin{lemma}\label{lem:peb-seq}
Let $G=(V,z,\pred)$ be a graph.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item If $G$ has a complete pebbling with $s$ pebbles in $t$ moves, then $G$ has a pebbling sequence
$c$ of length $t+1$ with $s$ pebbles such that $c_0=c_{t+1}=(\emptyset,\emptyset)$, $|O_r|\le s$ for
$r\le t+1$, and $z\in O_r$ for some $r\le t+1$.
\item For every pebbling sequence of $G$ of length $T$, every finite $R\subseteq\N$ and every $t<T$,
$|O_{t+1}\cap R|\le|O_t\cap R|+1$ and $|O_t\cap R|\le|O_{t+1}\cap R|+1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) \Cref{lem:bwpeb-note} gives the moves, and $K_r\subseteq O_r$ and $|O_r|\le s$ follow by
induction on $r$, as in \cref{lem:play-valid}. (b) Every move adds or removes one vertex.
\end{proof}

The following lemma is the path lemma of Gilbert and Tarjan in the form of
\cite[Lemma~3.11]{nordstromwine}.

\begin{lemma}[path lemma]\label{lem:path}
Let $c$ be a pebbling sequence of a graph $G=(V,z,\pred)$ of length $T$ with $s$ pebbles, and let
$b\le T$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item If $a\le t\le b$, $w\notin O_a$, $w\notin O_b$, $w\in O_t$ and $u\in\pred(w)$, then $u$ is
pebbled during $[a,b]$.
\item If there is a path from $x$ to $y$ avoiding $O_a\cup O_b$ for $\pred$ and $y$ is pebbled during
$[a,b]$, then $x$ is pebbled during $[a,b]$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Since $w\in O_t$ and $w\notin O_b$, there is $r$ with $t\le r<b$, $w\in O_r$ and $w\notin
O_{r+1}$. If $w\notin K_r$, the move from $c_r$ to $c_{r+1}$ removes a white pebble from $w$, which
requires $\pred(w)\subseteq O_r$. If $w\in K_r$, then, as $w\notin K_a\subseteq O_a$, there is $r'$
with $a\le r'<r$, $w\notin K_{r'}$ and $w\in K_{r'+1}$. The move from $c_{r'}$ to $c_{r'+1}$ places a
black pebble on $w$, which requires $\pred(w)\subseteq O_{r'}$. In both cases $u$ is pebbled at a time
in $[a,b]$. (b) Induction on the length of the path, from its end, using (a) for each edge.
\end{proof}

\begin{lemma}[windows]\label{lem:windows}
The following hold.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Let $f\colon\N\to\N$ with $f(t+1)\le f(t)+1$ and $f(t)\le f(t+1)+1$ for $t<T$, and let
$a\le u\le v\le b\le T$ and $L,m\in\N$ with $f(a)\le L$, $f(b)\le L$ and $m\le f(t)$ for $u\le t\le
v$. Then there are $\sigma,\tau$ with $a\le\sigma\le u$, $v\le\tau\le b$, $f(\sigma)\le L$,
$f(\tau)\le L$, $\min(m,L)\le f(t)$ for $\sigma\le t\le\tau$, and $\min(m,L+1)\le f(t)$ for
$\sigma<t<\tau$.
\item Let $f\colon\N\to\N$, let $c$ be a sequence of pairs of finite subsets of $\N$, let
$u\colon\N\to\N$, $I\subseteq\N$ finite, and $a,b,m,L\in\N$ with $m>0$ and
$2m\le|\hit_{a,b}(u,I)|$, and suppose that for all $\alpha\le\beta$ in $[a,b]$ with
$m\le|\hit_{\alpha,\beta}(u,I)|$ there is $t\in[\alpha,\beta]$ with $f(t)<L$. Then there are
$\sigma,\tau$ with $a\le\sigma\le\tau\le b$, $f(\sigma)<L$, $f(\tau)<L$ and
$|\hit_{a,b}(u,I)|<|\hit_{\sigma,\tau}(u,I)|+2m$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\sigma$ be the largest $t\in[a,u]$ with $f(t)\le L$ and $\tau$ the least $t\ge v$ with
$f(t)\le L$, so $\tau\le b$. Then $f(t)>L$ for $\sigma<t\le u$ and for $v\le t<\tau$, and $f(t)\ge
m$ for $u\le t\le v$, which gives the bound for $\sigma<t<\tau$. At $t=\sigma$, either $\sigma=u$
and $f(\sigma)\ge m$, or $\sigma<u$ and $f(\sigma)\ge f(\sigma+1)-1\ge L$. The case $t=\tau$ is
symmetric.

(b) Let $t_1$ be the least $t$ with $m\le|\hit_{a,t}(u,I)|$, so $a\le t_1\le b$ by
\cref{lem:hit}(a,b), and let $t_2$ be the largest $t\le b$ with $m\le|\hit_{t,b}(u,I)|$, so
$a\le t_2$. The hypothesis gives $\sigma\in[a,t_1]$ and $\tau\in[t_2,b]$ with $f(\sigma)<L$ and
$f(\tau)<L$. By \cref{lem:hit}(c) and the choice of $t_1$, $|\hit_{a,b}(u,I)|\le
|\hit_{\sigma,b}(u,I)|+m-1$, since $|\hit_{a,\sigma-1}(u,I)|<m$ if $\sigma>a$. Likewise
$|\hit_{\sigma,b}(u,I)|\le|\hit_{\sigma,\tau}(u,I)|+m-1$. Then $\sigma\le\tau$, since otherwise
$\hit_{\sigma,\tau}(u,I)=\emptyset$ and $|\hit_{a,b}(u,I)|\le2m-2$, and
$|\hit_{a,b}(u,I)|\le|\hit_{\sigma,\tau}(u,I)|+2m-2$ gives the claim.
\end{proof}

Following \cite[Definition~5.1]{nordstromwine}, superconcentrators are defined by vertex-disjoint
paths.

\begin{definition}[superconcentrators and linkage]\label{def:superconcentrator}
Let $\pi$ map $\N$ to finite subsets of $\N$, let $W\subseteq\N$ be finite, $x,y\colon\N\to\N$ and
$n\in\N$. A \emph{path of length $\ell$ for $\pi$} is a map $p\colon\N\to\N$ with
$p(r)\in\pi(p(r+1))$ for $r<\ell$. The tuple $(\pi,W,x,y,n)$ is a \emph{superconcentrator} if for
all $I,J\subseteq\Nlt n$ with $|I|=|J|$ there are, for every $i\in I$, an index $f(i)\in J$ and a
path $p_i$ of some length $\ell_i$ for $\pi$ with $p_i(0)=x(i)$, $p_i(\ell_i)=y(f(i))$ and
$p_i(r)\in W$ for $r\le\ell_i$, such that $p_i(r)=p_{i'}(r')$ with $i,i'\in I$, $r\le\ell_i$ and
$r'\le\ell_{i'}$ implies $i=i'$. For finite $I,J\subseteq\N$, we say that \emph{$x$ on $I$ is linked
within $W$ to $y$ on $J$} (for $\pi$) if for every finite $X\subseteq\N$ and all $I'\subseteq I$ and
$J'\subseteq J$ with $|X\cap W|<|I'|$ and $|X\cap W|<|J'|$ there are $i\in I'$, $j\in J'$ and a path
from $x(i)$ to $y(j)$ avoiding $X$ for $\pi$.
\end{definition}

\begin{lemma}[linkage]\label{lem:linked}
Let $\pi$ map $\N$ to finite subsets of $\N$, $W\subseteq\N$ finite and $x,y\colon\N\to\N$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item If $(\pi,W,x,y,n)$ is a superconcentrator, then $x$ on $\Nlt n$ is linked within $W$ to $y$ on
$\Nlt n$.
\item If $(\pi,W,x,y,n)$ is a superconcentrator, $e\colon\N\to\N$ is injective on $W$, and
$e(u)\in\pi'(e(v))$ for all $v\in W$ and $u\in\pi(v)$, then $(\pi',e(W),e\circ x,e\circ y,n)$ is a
superconcentrator.
\item If $x$ on $I$ is linked within $W$ to $y$ on $J$ and $W\subseteq W'$, then $x$ on $I$ is linked
within $W'$ to $y$ on $J$.
\item Let $x$ on $I$ be linked within $W$ to $y$ on $J$, and let $a,b\colon\N\to\N$ be injective on
$I$ and on $J$ respectively, with $a(i)\in\pi(x(i))$ for $i\in I$, $y(j)\in\pi(b(j))$ for $j\in J$,
and $a(I)\cap W=b(J)\cap W=\emptyset$. Then $a$ on $I$ is linked within $W\cup a(I)\cup b(J)$ to $b$
on $J$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $X$, $I'$ and $J'$ be as in \cref{def:superconcentrator}. Choose $I''\subseteq I'$ and
$J''\subseteq J'$ with $|I''|=|J''|=|X\cap W|+1$, and disjoint paths $p_i$ for $i\in I''$ as in the
definition. If some $p_i$ has no vertex in $X$, it is a path from $x(i)$ to $y(f(i))$ avoiding $X$,
with $f(i)\in J''$. Otherwise choose for every $i\in I''$ a vertex of $p_i$ in $X$. These vertices lie
in $X\cap W$ and are distinct, so $|I''|\le|X\cap W|$, a contradiction. (b) Map the paths by $e$;
they stay disjoint as $e$ is injective on $W$. (c) $|X\cap W|\le|X\cap W'|$. (d) Let $X$, $I'$, $J'$
be given with $|X\cap W^*|<|I'|$ and $|X\cap W^*|<|J'|$, where $W^*=W\cup a(I)\cup b(J)$, and let
$I''=\{i\in I':a(i)\notin X\}$ and $J''=\{j\in J':b(j)\notin X\}$. As $a$ is injective,
$|I'\setminus I''|\le|X\cap a(I)|$, and $|X\cap W|+|X\cap a(I)|\le|X\cap W^*|$ as $a(I)\cap
W=\emptyset$, so $|X\cap W|<|I''|$, and likewise $|X\cap W|<|J''|$. The linkage gives $i\in I''$,
$j\in J''$ and a path from $x(i)$ to $y(j)$ avoiding $X$, and adding $a(i)$ in front and $b(j)$ at
the end gives a path from $a(i)$ to $b(j)$ avoiding $X$.
\end{proof}

\begin{definition}[edge matchings and heavy windows]\label{def:heavy}
Let $G=(V,z,\pred)$ be a graph, $R\subseteq\N$ finite and $n\in\N$. Maps $u,w\colon\N\to\N$ form an
\emph{edge matching $(u,w)$ of size $n$ in $R$} if $u(j)\in\pred(w(j))$ for $j<n$, $u$ and $w$ are
injective on $\Nlt n$, $u(\Nlt n)\cap w(\Nlt n)=\emptyset$, and $u(\Nlt n)\cup w(\Nlt n)\subseteq R$.
Let $c$ be a sequence of pairs $(O_t,K_t)$, $x,y\colon\N\to\N$ and $M\in\N$. An interval $[a,b]$ is
\emph{$(R,x,n,M)$-heavy} if $M\le|O_t\cap R|$ for $a\le t\le b$ and
$160M\le|\hit_{a,b}(x,\Nlt n)|$. We write $\HW_c(T,R,x,y,n,M)$ if for all $a\le b\le T$ with
$|O_a\cap R|\le3M$, $|O_b\cap R|\le3M$ and $80M\le|\hit_{a,b}(y,\Nlt n)|$ there is an
$(R,x,n,M)$-heavy interval $[a',b']$ with $a\le a'\le b'\le b$.
\end{definition}

In the application $R$ is the vertex set of a copy of a subgraph, $x$ lists its sources and $y$ its
sinks. Part (a) of the following lemma is a form of the bound of \cite[Lemma~5.4]{nordstromwine} on the sources
pebbled during an interval in which more sinks are pebbled than there are pebbles at its two ends.

\begin{lemma}[pebbles through a linkage]\label{lem:blba}
Let $c$ be a pebbling sequence of a graph $G=(V,z,\pred)$ of length $T$ with $s$ pebbles, and let
$b\le T$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item If $x$ on $I$ is linked within $W$ to $y$ on $J$ for $\pred$, $|O_a\cap W|\le p$, $|O_b\cap
W|\le q$ and $p+q<|\hit_{a,b}(y,J)|$, then $|I|\le|\hit_{a,b}(x,I)|+p+q$.
\item Let $u,w\colon\N\to\N$ be injective on a finite $I\subseteq\N$, with $u(i)\in\pred(w(i))$ for
$i\in I$, $u(I)\cap w(I)=\emptyset$ and $u(I)\cup w(I)\subseteq R$. Then
$|\hit_{a,b}(w,I)|\le|\hit_{a,b}(u,I)|+|O_a\cap R|+|O_b\cap R|$.
\item If $(u,w)$ is an edge matching of size $n$ in $R$, then
$|\hit_{a,b}(w,\Nlt n)|\le|\hit_{a,b}(u,\Nlt n)|+|O_a\cap R|+|O_b\cap R|$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $X=O_a\cup O_b$, so $|X\cap W|\le p+q$, and let $I_0$ be the set of $i\in I$ for which $x(i)$
is not pebbled during $[a,b]$. If $|I_0|>p+q$, the linkage with $I'=I_0$ and $J'=\hit_{a,b}(y,J)$
gives $i\in I_0$, $j\in J'$ and a path from $x(i)$ to $y(j)$ avoiding $X$. As $y(j)$ is pebbled
during $[a,b]$, so is $x(i)$ by \cref{lem:path}(b), a contradiction. Hence $|I|\le
|\hit_{a,b}(x,I)|+|I_0|\le|\hit_{a,b}(x,I)|+p+q$. (b) Let $i\in\hit_{a,b}(w,I)$. If neither $u(i)$
nor $w(i)$ lies in $O_a\cup O_b$, then $u(i),w(i)$ is a path avoiding $O_a\cup O_b$, and
$i\in\hit_{a,b}(u,I)$ by \cref{lem:path}(b). The other indices number at most
$|(O_a\cup O_b)\cap u(I)|+|(O_a\cup O_b)\cap w(I)|\le|(O_a\cup O_b)\cap R|\le|O_a\cap R|+|O_b\cap
R|$, by injectivity and as $u(I)$ and $w(I)$ are disjoint subsets of $R$. (c) is (b) with
$I=\Nlt n$.
\end{proof}

\Cref{lem:special,lem:gt-induction,lem:gt-base} follow the main lemma of Gilbert and Tarjan as
presented in \cite[Lemma~7.4, Proposition~7.5 and Lemmas~7.6 to~7.9]{nordstromwine}, with
different constants. In these three lemmas let $c$ be a pebbling sequence of a graph $G=(V,z,\pred)$ of length $T$
with $s$ pebbles, let $R\subseteq\N$ be finite, and write $f(t)=|O_t\cap R|$, so that $f$ changes by
at most one per step by \cref{lem:peb-seq}(b). Linkages are for $\pred$.

\begin{lemma}[special cases]\label{lem:special}
Let $n,M\in\N$ with $172M\le n$, and let $x,x_1\colon\N\to\N$ be such that $x$ on $\Nlt n$ and $x_{+n}$
on $\Nlt n$ are both linked within $R$ to $x_1$ on $\Nlt n$. Let $a\le u\le v\le b\le T$ with
$f(a)\le6M$, $f(b)\le6M$ and $3M\le f(t)$ for $u\le t\le v$. In each of the following cases there
is an $(R,x,2n,2M)$-heavy interval $[a',b']$ with $a\le a'\le b'\le b$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $12M<|\hit_{u,v}(x_1,\Nlt n)|$.
\item $(y_1,x_2)$ and $(x_1,y_1)$ are edge matchings of size $n$ in $R$ for some maps $y_1,x_2$, and
$36M<|\hit_{u,v}(x_2,\Nlt n)|$.
\item $M>0$, and for some maps $y_1,x_2,y,y_2$ the pairs $(y_1,x_2)$, $(x_1,y_1)$ and $(x_2,y_2)$
are edge matchings of size $n$ in $R$, $y_2$ on $\Nlt n$ is linked within $R$ to $y$ on $\Nlt n$ and
to $y_{+n}$ on $\Nlt n$, and $24M<|\hit_{u,v}(y,\Nlt{2n})|$.
\end{enumerate}
\end{lemma}
\begin{proof}
In each case \cref{lem:windows}(a) with $L=6M$ and $m=3M$ gives $\sigma,\tau$ with
$a\le\sigma\le u\le v\le\tau\le b$, $f(\sigma)\le6M$, $f(\tau)\le6M$ and $f(t)\ge3M$ for
$\sigma\le t\le\tau$, and $\hit_{u,v}\subseteq\hit_{\sigma,\tau}$ by \cref{lem:hit}(a).

(a) As $12M<|\hit_{\sigma,\tau}(x_1,\Nlt n)|$, \cref{lem:blba}(a) with $p=q=6M$ applied to both
linkages gives $n\le|\hit_{\sigma,\tau}(x,\Nlt n)|+12M$ and $n\le|\hit_{\sigma,\tau}(x_{+n},\Nlt
n)|+12M$. By \cref{lem:hit}(d), $|\hit_{\sigma,\tau}(x,\Nlt{2n})|\ge2n-24M\ge320M$, and $f(t)\ge3M\ge2M$
on $[\sigma,\tau]$. So $[\sigma,\tau]$ is $(R,x,2n,2M)$-heavy.

(b) \Cref{lem:blba}(c) for the two edge matchings gives $|\hit_{\sigma,\tau}(x_2,\Nlt n)|\le
|\hit_{\sigma,\tau}(y_1,\Nlt n)|+12M\le|\hit_{\sigma,\tau}(x_1,\Nlt n)|+24M$, so
$12M<|\hit_{\sigma,\tau}(x_1,\Nlt n)|$, and (a) applies with $[\sigma,\tau]$ in place of $[u,v]$.

(c) As $24M<|\hit_{\sigma,\tau}(y,\Nlt{2n})|$, \cref{lem:hit}(d) shows that $y$ or $y_{+n}$ has more than
$12M$ indices in $\hit_{\sigma,\tau}(\cdot,\Nlt n)$, and \cref{lem:blba}(a) with $p=q=6M$ applied to the
corresponding linkage gives $n\le|\hit_{\sigma,\tau}(y_2,\Nlt n)|+12M$. With \cref{lem:blba}(c) for
$(x_2,y_2)$ we get $|\hit_{\sigma,\tau}(x_2,\Nlt n)|\ge n-24M\ge148M>36M$, as $M>0$, and (b) applies
with $[\sigma,\tau]$ in place of $[u,v]$.
\end{proof}

\begin{lemma}[induction step]\label{lem:gt-induction}
Let $R_1,R_2\subseteq R$ be disjoint, let $n,M\in\N$ with $M>0$ and $172M\le n$, and let
$x,y,x_1,y_1,x_2,y_2\colon\N\to\N$ be such that $x$ on $\Nlt n$ and $x_{+n}$ on $\Nlt n$ are linked
within $R$ to $x_1$ on $\Nlt n$, $y_2$ on $\Nlt n$ is linked within $R$ to $y$ on $\Nlt n$ and to
$y_{+n}$ on $\Nlt n$, and $(y_1,x_2)$, $(x_1,y_1)$ and $(x_2,y_2)$ are edge matchings of size $n$ in
$R$. If $\HW_c(T,R_1,x_1,y_1,n,M)$ and $\HW_c(T,R_2,x_2,y_2,n,M)$, then $\HW_c(T,R,x,y,2n,2M)$.
\end{lemma}
\begin{proof}
Let $a\le b\le T$ with $f(a)\le6M$, $f(b)\le6M$ and $160M\le|\hit_{a,b}(y,\Nlt{2n})|$, and suppose that
no $(R,x,2n,2M)$-heavy interval lies in $[a,b]$. Then \cref{lem:special}(c), (b) and (a), applied
with $u,v$ for which $f\ge3M$ on $[u,v]$, show for all $a\le u\le v\le b$:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item if $24M+1\le|\hit_{u,v}(y,\Nlt{2n})|$, then $f(t)<3M$ for some $t\in[u,v]$;
\item if $36M+1\le|\hit_{u,v}(x_2,\Nlt n)|$, then $f(t)<3M$ for some $t\in[u,v]$;
\item if $12M+1\le|\hit_{u,v}(x_1,\Nlt n)|$, then $f(t)<3M$ for some $t\in[u,v]$.
\end{enumerate}
We now find a heavy interval in $[a,b]$, a contradiction. All intervals below are nested, and
$|O_t\cap R_i|\le f(t)$ for $i=1,2$.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item \Cref{lem:windows}(b) with (i), $m=24M+1$ and $L=3M$ gives $[\sigma_1,\tau_1]\subseteq[a,b]$
with $f(\sigma_1),f(\tau_1)<3M$ and $|\hit_{\sigma_1,\tau_1}(y,\Nlt{2n})|>112M-2\ge12M$. As in the proof of
\cref{lem:special}(c), \cref{lem:blba}(a) with $p=q=3M$ gives
$|\hit_{\sigma_1,\tau_1}(y_2,\Nlt n)|\ge n-6M\ge80M$.
\item $\HW_c(T,R_2,x_2,y_2,n,M)$ gives an $(R_2,x_2,n,M)$-heavy interval
$[\sigma_2,\tau_2]\subseteq[\sigma_1,\tau_1]$.
\item \Cref{lem:windows}(b) with (ii), $m=36M+1$ and $L=3M$ gives
$[\sigma_3,\tau_3]\subseteq[\sigma_2,\tau_2]$ with $f(\sigma_3),f(\tau_3)<3M$ and
$|\hit_{\sigma_3,\tau_3}(x_2,\Nlt n)|>88M-2$. \Cref{lem:blba}(c) for $(y_1,x_2)$ gives
$|\hit_{\sigma_3,\tau_3}(y_1,\Nlt n)|>82M-2\ge80M$.
\item $\HW_c(T,R_1,x_1,y_1,n,M)$ gives an $(R_1,x_1,n,M)$-heavy interval
$[\sigma_4,\tau_4]\subseteq[\sigma_3,\tau_3]$.
\item \Cref{lem:windows}(b) with (iii), $m=12M+1$ and $L=3M$ gives
$[\sigma_5,\tau_5]\subseteq[\sigma_4,\tau_4]$ with $f(\sigma_5),f(\tau_5)<3M$ and
$|\hit_{\sigma_5,\tau_5}(x_1,\Nlt n)|>136M-2\ge6M$. \Cref{lem:blba}(a) with $p=q=3M$ for both linkages to
$x_1$ and \cref{lem:hit}(d) give $|\hit_{\sigma_5,\tau_5}(x,\Nlt{2n})|\ge2n-12M\ge320M$.
\end{enumerate}
For $t\in[\sigma_5,\tau_5]$ we have $|O_t\cap R_1|\ge M$ by (4) and $|O_t\cap R_2|\ge M$ by (2), so
$f(t)\ge2M$ as $R_1,R_2$ are disjoint subsets of $R$. So $[\sigma_5,\tau_5]$ is
$(R,x,2n,2M)$-heavy.
\end{proof}

\begin{lemma}[base case]\label{lem:gt-base}
Let $n\ge166$ and $x,y\colon\N\to\N$ such that $x$ on $\Nlt n$ is linked within $R$ to $y$ on $\Nlt
n$ and $x(j),y(j)\in R$ for $j<n$. Then $\HW_c(T,R,x,y,n,1)$.
\end{lemma}
\begin{proof}
Let $a\le b\le T$ with $f(a)\le3$, $f(b)\le3$ and $80\le|\hit_{a,b}(y,\Nlt n)|$. If some $[u,v]\subseteq
[a,b]$ has $f\ge1$ on $[u,v]$ and $|\hit_{u,v}(y,\Nlt n)|>6$, \cref{lem:windows}(a) with $L=3$ and
$m=1$ gives $[\sigma,\tau]\supseteq[u,v]$ in $[a,b]$ with $f(\sigma),f(\tau)\le3$ and $f\ge1$ on
$[\sigma,\tau]$, and \cref{lem:blba}(a) with $p=q=3$ gives $|\hit_{\sigma,\tau}(x,\Nlt n)|\ge n-6\ge
160$. Otherwise every $[u,v]\subseteq[a,b]$ with $|\hit_{u,v}(y,\Nlt n)|\ge7$ contains $t$ with
$f(t)=0$, and \cref{lem:windows}(b) with $m=7$ and $L=1$ gives $[\sigma,\tau]\subseteq[a,b]$ with
$f(\sigma)=f(\tau)=0$ and $|\hit_{\sigma,\tau}(y,\Nlt n)|>66$. Take $j$ in this set and $t\in
[\sigma,\tau]$ with $y(j)\in O_t$, so $f(t)\ge1$. \Cref{lem:windows}(a) with $L=0$, $m=1$ and
$u=v=t$ gives $\sigma\le\sigma'\le t\le\tau'\le\tau$ with $f(\sigma')=f(\tau')=0$ and $f\ge1$ on
$(\sigma',\tau')$, so $\sigma'<t<\tau'$. \Cref{lem:blba}(a) with $p=q=0$ gives
$|\hit_{\sigma',\tau'}(x,\Nlt n)|\ge n\ge160$. No $x(i)\in R$ is pebbled at the times $\sigma'$ and
$\tau'$, so $\hit_{\sigma',\tau'}(x,\Nlt n)=\hit_{\sigma'+1,\tau'-1}(x,\Nlt n)$, and
$[\sigma'+1,\tau'-1]$ is $(R,x,n,1)$-heavy.
\end{proof}

\subsection{The graphs of Gilbert and Tarjan}\label{sec:gt}

\begin{definition}[superconcentrator families]\label{def:scfamily}
Let $\nu\in\N$ and $N_i=\nu2^i$. A \emph{$\nu$-family of superconcentrators} $\mathcal F$ consists of,
for every $i\in\N$, a finite set $V_i\subseteq\N$, a map $\pi_i$ from $\N$ to finite subsets of $\N$,
maps $\src_i,\snk_i,r_i\colon\N\to\N$ and a number $h_i\in\N$ such that $(\pi_i,V_i,\src_i,\snk_i,
N_i)$ is a superconcentrator, $\src_i(j),\snk_i(j)\in V_i$ for $j<N_i$, $\src_i$ is injective on
$\Nlt{N_i}$, $\pi_i(\src_i(j))=\emptyset$ for $j<N_i$, $\pi_i(v)\subseteq V_i$ and $|\pi_i(v)|\le2$
for $v\in V_i$, $r_i(u)<r_i(v)$ for $v\in V_i$ and $u\in\pi_i(v)$, and $r_i(v)<h_i$ for $v\in V_i$.
For a finite $V\subseteq\N$ and maps $P,P'$ from $\N$ to finite subsets of $\N$, an \emph{embedding of
$(V,P)$ into $P'$} is a map $e\colon\N\to\N$ that is injective on $V$ with $e(u)\in P'(e(v))$ for all
$v\in V$ and $u\in P(v)$.
\end{definition}

\begin{definition}[graphs of Gilbert and Tarjan]\label{def:gt-graph}
Let $\mathcal F$ be a $\nu$-family of superconcentrators. Define finite sets $V(\Xi_i)\subseteq\N$,
maps $\pred_i$ from $\N$ to finite subsets of $\N$, maps $\varrho_i\colon\N\to\N$ and numbers
$\eta_i$ by recursion on $i$, where every number is written uniquely as $\langle t,w\rangle$ and
$\pred_i(v)=\emptyset$ and $\varrho_i(v)=0$ for the numbers $v$ not covered below. First
\begin{gather*}
V(\Xi_0)=\{\langle2,w\rangle:w\in V_0\}\cup\{\langle4,j\rangle,\langle5,j\rangle:j<N_0\},\\
\pred_0\langle2,w\rangle=\{\langle2,u\rangle:u\in\pi_0(w)\}\cup\{\langle4,j\rangle:j<N_0,\
\src_0(j)=w\},\qquad\pred_0\langle5,j\rangle=\{\langle4,j\rangle,\langle2,\snk_0(j)\rangle\},
\end{gather*}
$\eta_0=2+h_0$, $\varrho_0\langle2,w\rangle=1+r_0(w)$ and $\varrho_0\langle5,j\rangle=1+h_0$. Then
\begin{gather*}
V(\Xi_{i+1})=\{\langle0,w\rangle,\langle1,w\rangle:w\in V(\Xi_i)\}\cup
\{\langle2,w\rangle,\langle3,w\rangle:w\in V_i\}\cup\{\langle4,j\rangle,\langle5,j\rangle:j<N_{i+1}\},\\
\pred_{i+1}\langle0,w\rangle=\{\langle0,u\rangle:u\in\pred_i(w)\}\cup
\{\langle2,\snk_i(j)\rangle:w=\langle4,j\rangle\},\\
\pred_{i+1}\langle1,w\rangle=\{\langle1,u\rangle:u\in\pred_i(w)\}\cup
\{\langle0,\langle5,j\rangle\rangle:w=\langle4,j\rangle\},\\
\pred_{i+1}\langle2,w\rangle=\{\langle2,u\rangle:u\in\pi_i(w)\}\cup
\{\langle4,j\rangle,\langle4,N_i+j\rangle:j<N_i,\ \src_i(j)=w\},\\
\pred_{i+1}\langle3,w\rangle=\{\langle3,u\rangle:u\in\pi_i(w)\}\cup
\{\langle1,\langle5,j\rangle\rangle:j<N_i,\ \src_i(j)=w\},\\
\pred_{i+1}\langle5,j\rangle=\{\langle4,j\rangle,\langle3,\snk_i(j\bmod N_i)\rangle\},
\end{gather*}
$\eta_{i+1}=2+2h_i+2\eta_i$, and $\varrho_{i+1}\langle0,w\rangle=1+h_i+\varrho_i(w)$,
$\varrho_{i+1}\langle1,w\rangle=1+h_i+\eta_i+\varrho_i(w)$, $\varrho_{i+1}\langle2,w\rangle=1+r_i(w)$,
$\varrho_{i+1}\langle3,w\rangle=1+h_i+2\eta_i+r_i(w)$ and $\varrho_{i+1}\langle5,j\rangle=1+2h_i+2\eta_i$.
The \emph{sources} of $\Xi_i$ are $\langle4,j\rangle$ and its \emph{sinks} are $\langle5,j\rangle$,
$j<N_i$.
\end{definition}

So $\Xi_0$ joins its sources to the sources of a copy $\langle2,\cdot\rangle$ of $(\pi_0,V_0)$ and
its sinks to the sinks of that copy, with a bypass edge from $\langle4,j\rangle$ to
$\langle5,j\rangle$. The graph $\Xi_{i+1}$ consists of copies $\langle0,\cdot\rangle$ and
$\langle1,\cdot\rangle$ of $\Xi_i$ and copies $\langle2,\cdot\rangle$ and $\langle3,\cdot\rangle$ of
$(\pi_i,V_i)$, connected in the order sources, $\langle2,\cdot\rangle$, $\langle0,\cdot\rangle$,
$\langle1,\cdot\rangle$, $\langle3,\cdot\rangle$, sinks, where the sources $\langle4,j\rangle$ and
$\langle4,N_i+j\rangle$ both enter the $j$-th source of $\langle2,\cdot\rangle$, the $j$-th sink of
$\langle3,\cdot\rangle$ enters both $\langle5,j\rangle$ and $\langle5,N_i+j\rangle$, and the bypass
edges of the copies of $\Xi_i$ remain.

\begin{lemma}[embedded copies]\label{lem:gt-embed}
Let $\mathcal F$ be a $\nu$-family of superconcentrators, $G=(V^G,z,\pred)$ a graph, and $e$ an
embedding of $(V,P)$ into $\pred$ for a finite $V$ and a map $P$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item If $(V,P)=(V(\Xi_{i+1}),\pred_{i+1})$ and $t\in\{0,1\}$, then $w\mapsto e\langle t,w\rangle$
is an embedding of $(V(\Xi_i),\pred_i)$ into $\pred$. This holds for every map in place of $\pred$.
\item Let $i,t\in\N$ with $\langle t,w\rangle\in V$ for $w\in V_i$ and $\langle t,u\rangle\in
P\langle t,w\rangle$ for $w\in V_i$ and $u\in\pi_i(w)$, and let $a,b\colon\N\to\N$ be injective on
$\Nlt{N_i}$ such that for $j<N_i$ we have $a(j),b(j)\in V$, $a(j)\in P\langle t,\src_i(j)\rangle$,
$\langle t,\snk_i(j)\rangle\in P(b(j))$, and neither $a(j)$ nor $b(j)$ is of the form $\langle
t,w\rangle$. Then $e\circ a$ on $\Nlt{N_i}$ is linked within $e(V)$ to $e\circ b$ on $\Nlt{N_i}$
for $\pred$.
\item Let $u,w\colon\N\to\N$ be injective on $\Nlt n$ with $u(j),w(j)\in V$ and $u(j)\in P(w(j))$
for $j<n$, and $u(j)\ne w(j')$ for all $j,j'<n$. Then $(e\circ u,e\circ w)$ is an edge matching of
size $n$ in $e(V)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $\langle t,w\rangle\in V(\Xi_{i+1})$ for $w\in V(\Xi_i)$, $\langle t,u\rangle\in
\pred_{i+1}\langle t,w\rangle$ for $u\in\pred_i(w)$, and the pairing is injective. (b) By
\cref{lem:linked}(b) with the map $w\mapsto e\langle t,w\rangle$, which is injective on $V_i$,
the tuple $(\pred,W,j\mapsto e\langle t,\src_i(j)\rangle,j\mapsto e\langle t,\snk_i(j)\rangle,N_i)$ with
$W=\{e\langle t,w\rangle:w\in V_i\}$ is a superconcentrator, so by \cref{lem:linked}(a) its sources
on $\Nlt{N_i}$ are linked within $W$ to its sinks on $\Nlt{N_i}$. The images $e(a(\Nlt{N_i}))$ and
$e(b(\Nlt{N_i}))$ are disjoint from $W$, as $e$ is injective on $V$ and $a(j),b(j)$ are not of the form $\langle
t,w\rangle$. \Cref{lem:linked}(d) and (c) conclude. (c) Apply $e$, which is injective on $V$ and
maps the edges of $P$ to edges of $\pred$.
\end{proof}

\begin{lemma}[main lemma]\label{lem:gt-main}
Let $\nu\ge172$, let $\mathcal F$ be a $\nu$-family of superconcentrators, let $c$ be a pebbling
sequence of a graph $G=(V^G,z,\pred)$ of length $T$ with $s$ pebbles, let $i\in\N$, and let $e$ be an
embedding of $(V(\Xi_i),\pred_i)$ into $\pred$. Then
$\HW_c\bigl(T,e(V(\Xi_i)),j\mapsto e\langle4,j\rangle,j\mapsto e\langle5,j\rangle,N_i,2^i\bigr)$.
\end{lemma}
\begin{proof}
Induction on $i$, for all embeddings $e$. For $i=0$, \cref{lem:gt-embed}(b) with $t=2$, $a(j)=\langle
4,j\rangle$ and $b(j)=\langle5,j\rangle$ shows that the sources of $\Xi_0$, mapped by $e$, are linked
to its sinks within $e(V(\Xi_0))$, and \cref{lem:gt-base} with $n=N_0=\nu\ge166$ applies.

For the step let $R=e(V(\Xi_{i+1}))$, $n=N_i$ and $M=2^i$, so $172M\le n$, $N_{i+1}=2n$ and
$2^{i+1}=2M$. Let $x(j)=e\langle4,j\rangle$, $y(j)=e\langle5,j\rangle$, and for $t\in\{0,1\}$ let
$x_{t+1}(j)=e\langle t,\langle4,j\rangle\rangle$, $y_{t+1}(j)=e\langle t,\langle5,j\rangle\rangle$ and
$R_{t+1}=\{e\langle t,w\rangle:w\in V(\Xi_i)\}$. By \cref{lem:gt-embed}(b) with $t=2$, the maps
$j\mapsto\langle4,j\rangle$ and $j\mapsto\langle4,N_i+j\rangle$ in place of $a$ and
$b(j)=\langle0,\langle4,j\rangle\rangle$, both $x$ and $x_{+n}$ on $\Nlt n$ are linked within $R$ to
$x_1$ on $\Nlt n$. By \cref{lem:gt-embed}(b) with $t=3$, $a(j)=\langle1,\langle5,j\rangle\rangle$, and
$b(j)=\langle5,j\rangle$ or $b(j)=\langle5,N_i+j\rangle$, $y_2$ on $\Nlt n$ is linked within $R$ to
$y$ and to $y_{+n}$ on $\Nlt n$. By \cref{lem:gt-embed}(c), $(y_1,x_2)$ is an edge matching of size
$n$ in $R$, as $\langle0,\langle5,j\rangle\rangle\in\pred_{i+1}\langle1,\langle4,j\rangle\rangle$,
and so are $(x_1,y_1)$ and $(x_2,y_2)$, by the bypass edges $\langle4,j\rangle\in
\pred_i\langle5,j\rangle$ inside the two copies. The sets $R_1,R_2\subseteq R$ are disjoint as $e$ is
injective on $V(\Xi_{i+1})$, and the induction hypothesis for the embeddings of
\cref{lem:gt-embed}(a) gives $\HW_c(T,R_1,x_1,y_1,n,M)$ and $\HW_c(T,R_2,x_2,y_2,n,M)$.
\Cref{lem:gt-induction} gives $\HW_c(T,R,x,y,2n,2M)$.
\end{proof}

\begin{lemma}[shape]\label{lem:gt-shape}
Let $\mathcal F$ be a $\nu$-family of superconcentrators, $i\in\N$ and $v\in V(\Xi_i)$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item If $\nu>0$, then $\pred_i(v)\subseteq V(\Xi_i)$.
\item $|\pred_i(v)|\le2$.
\item $\varrho_i(v)<\eta_i$, and $\varrho_i(u)<\varrho_i(v)$ for every $u\in\pred_i(v)$.
\end{enumerate}
Moreover $|V(\Xi_0)|\le|V_0|+2\nu$ and $|V(\Xi_{i+1})|\le2|V(\Xi_i)|+2|V_i|+2N_{i+1}$.
\end{lemma}
\begin{proof}
All three claims are proved by induction on $i$ and inspection of the cases of
\cref{def:gt-graph}. (a) uses $\snk_i(j)\in V_i$, $j\bmod N_i<N_i$ for $\nu>0$, and $j<N_i$ when
$\langle4,j\rangle\in V(\Xi_i)$. (b) For $v=\langle2,w\rangle$ or $v=\langle3,w\rangle$, either
$w=\src_i(j)$ for exactly one $j<N_i$, as $\src_i$ is injective, and then $\pi_i(w)=\emptyset$ and
$v$ has the at most two predecessors coming from $j$, or $v$ has the at most two predecessors coming
from $\pi_i(w)$. For $v=\langle0,\langle4,j\rangle\rangle$ and $v=\langle1,\langle4,j\rangle\rangle$
we use $\pred_i\langle4,j\rangle=\emptyset$. (c) uses $r_i(w)<h_i$ and the inequalities of
\cref{def:scfamily}. The size bounds count the parts of \cref{def:gt-graph}.
\end{proof}

\begin{definition}[single-target graphs]\label{def:gt-target}
Let $\mathcal F$ be a $\nu$-family of superconcentrators with $\nu>0$ and $i\in\N$. The graph
$\Gamma_i(\mathcal F)$ has the vertex set $V(\Xi_i)\cup\{\langle6,m\rangle:m<N_i\}$, the target
$\langle6,N_i-1\rangle$, and the predecessors $\pred\langle6,0\rangle=\{\langle5,0\rangle\}$,
$\pred\langle6,m\rangle=\{\langle6,m-1\rangle,\langle5,m\rangle\}$ for $m\ge1$, and
$\pred(v)=\pred_i(v)$ for the numbers $v$ not of the form $\langle6,m\rangle$. Its rank function
maps $\langle6,m\rangle$ to $\eta_i+m$ and every other $v$ to $\varrho_i(v)$.
\end{definition}

This is a graph in the sense of \cref{def:pebbling}. Its target is a vertex as $N_i\ge1$, the
predecessors of its vertices are vertices by \cref{lem:gt-shape}(a) and as $\langle5,m\rangle\in
V(\Xi_i)$ for $m<N_i$, and $v\notin\pred(v)$ for its vertices $v$ as the rank decreases along every
edge (\cref{lem:gt-target}).

\begin{lemma}\label{lem:gt-target}
Let $\mathcal F$ be a $\nu$-family of superconcentrators with $\nu>0$ and $i\in\N$, and let
$\Gamma_i(\mathcal F)=(V,z,\pred)$ with rank function $\varrho$. Then $|\pred(v)|\le2$ and
$\varrho(u)<\varrho(v)$ for all $v\in V$ and $u\in\pred(v)$, and $|V|\le|V(\Xi_i)|+N_i$.
\end{lemma}
\begin{proof}
For $v\in V(\Xi_i)$, whose first component is at most $5$, $\pred(v)=\pred_i(v)$ and
\cref{lem:gt-shape} applies. For $v=\langle6,m\rangle$ the predecessors are $\langle6,m-1\rangle$, of
rank $\eta_i+m-1$, and $\langle5,m\rangle\in V(\Xi_i)$, of rank less than $\eta_i$.
\end{proof}

\begin{theorem}[pebbling price of the graphs of Gilbert and Tarjan]\label{thm:gt-price}
Let $\nu\ge172$, let $\mathcal F$ be a $\nu$-family of superconcentrators and $i\in\N$. Every
complete pebbling of $\Gamma_i(\mathcal F)$ with $s$ pebbles satisfies $2^i\le s$. Hence
$2^i\le\BW(\Gamma_i(\mathcal F))$.
\end{theorem}
\begin{proof}
Let a complete pebbling with $s$ pebbles in $t$ moves be given, and let $c$ be the pebbling sequence
of length $t+1$ of \cref{lem:peb-seq}(a), with $c_0=c_{t+1}=(\emptyset,\emptyset)$. The identity is
an embedding of $(V(\Xi_i),\pred_i)$ into the predecessor map of $\Gamma_i(\mathcal F)$, which agrees
with $\pred_i$ on $V(\Xi_i)$. For $j<N_i$, the sequence $\langle5,j\rangle,\langle6,j\rangle,\langle
6,j+1\rangle,\dots,\langle6,N_i-1\rangle$ is a path to the target avoiding $O_0\cup O_{t+1}=
\emptyset$, and the target is pebbled during $[0,t+1]$, so $\langle5,j\rangle$ is pebbled during
$[0,t+1]$ by \cref{lem:path}(b). Hence $|\hit_{0,t+1}(\langle5,\cdot\rangle,\Nlt{N_i})|=N_i\ge80\cdot
2^i$, while $O_0=O_{t+1}=\emptyset$. \Cref{lem:gt-main} gives an interval $[a',b']$ with
$2^i\le|O_{a'}\cap V(\Xi_i)|\le|O_{a'}|\le s$. The bound on $\BW$ follows by \cref{def:bwpeb}.
\end{proof}

\subsection{Quadratic superconcentrators and the hierarchy}\label{sec:quadratic}

\begin{definition}[chain superconcentrators]\label{def:chain}
For $n\in\N$ let $C_n=\{\langle0,j\rangle:j<n\}\cup\{\langle r+1,q\rangle:r,q<n\}$, and define
$\pi^C$ and $r^C$ by $\pi^C\langle0,q\rangle=\emptyset$, $\pi^C\langle t,0\rangle=\{\langle0,0\rangle\}$
for $t\ge1$, and $\pi^C\langle t,q\rangle=\{\langle t,q-1\rangle,\langle0,q\rangle\}$ for $t,q\ge1$, and
$r^C\langle0,q\rangle=0$ and $r^C\langle t,q\rangle=q+1$ for $t\ge1$. For $\nu\in\N$ the
\emph{chain family} $\mathcal C^\nu$ has $V_i=C_{N_i}$, $\pi_i=\pi^C$, $\src_i(j)=\langle0,j\rangle$,
$\snk_i(r)=\langle r+1,N_i-1\rangle$, $r_i=r^C$ and $h_i=N_i+1$.
\end{definition}

So every sink $\langle r+1,n-1\rangle$ is the end of a private path $\langle r+1,0\rangle,\dots,\langle
r+1,n-1\rangle$, whose vertex $\langle r+1,q\rangle$ also has the source $\langle0,q\rangle$ as a
predecessor. The set $C_n$ has at most $n+n^2$ elements.

\begin{lemma}[chains]\label{lem:chain}
Let $n\in\N$. Then $(\pi^C,C_n,j\mapsto\langle0,j\rangle,r\mapsto\langle r+1,n-1\rangle,n)$ is a
superconcentrator, and for every $v\in C_n$ we have $\pi^C(v)\subseteq C_n$, $|\pi^C(v)|\le2$,
$r^C(v)<n+1$ and $r^C(u)<r^C(v)$ for $u\in\pi^C(v)$. Moreover $|C_n|\le n+n^2$, and
$\mathcal C^\nu$ is a $\nu$-family of superconcentrators for every $\nu\in\N$.
\end{lemma}
\begin{proof}
Let $I,J\subseteq\Nlt n$ with $|I|=|J|$, and let $f\colon I\to J$ be a bijection. For $i\in I$ take
the path $\langle0,i\rangle,\langle f(i)+1,i\rangle,\langle f(i)+1,i+1\rangle,\dots,\langle
f(i)+1,n-1\rangle$ of length $n-i$. It is a path, as $\langle0,i\rangle\in\pi^C\langle f(i)+1,i
\rangle$ both for $i=0$ and for $i\ge1$, and it ends at the sink $\langle f(i)+1,n-1\rangle$. Paths
for distinct $i$ are disjoint: their first vertices $\langle0,i\rangle$ differ, and the other
vertices of the path for $i$ have the first component $f(i)+1\ge1$, where $f$ is injective. The other claims follow from the
definitions, and the conditions of \cref{def:scfamily} hold with $\pi^C\langle0,j\rangle=\emptyset$
and $r^C(v)<N_i+1=h_i$.
\end{proof}

\begin{definition}[quadratic graphs]\label{def:quadratic}
For $n\in\N$ let $G_n=\Gamma_n(\mathcal C^{172})$.
\end{definition}

\begin{lemma}\label{lem:quadratic}
For all $\nu,i\in\N$ the graph $\Xi_i$ of $\mathcal C^\nu$ has $|V(\Xi_i)|\le(\nu^2+3\nu)4^i$. Let
$n\in\N$ and $G_n=(V_n,z_n,\pred)$. Then $|\pred(v)|\le2$ for $v\in V_n$, there is a
map $\mathrm{rank}\colon\N\to\N$ with $\mathrm{rank}(u)<\mathrm{rank}(v)$ for all $v\in V_n$ and
$u\in\pred(v)$, $2^n\le|V_n|\le30272\cdot4^n$, $2^n\le\BW(G_n)$, and
$\bigl\lfloor\sqrt{\lfloor|V_n|/30272\rfloor}\bigr\rfloor\le\BW(G_n)$.
\end{lemma}
\begin{proof}
By \cref{lem:gt-shape,lem:chain}, $|V(\Xi_0)|\le\nu+\nu^2+2\nu$, and
\[
|V(\Xi_{i+1})|\le2(\nu^2+3\nu)4^i+2(\nu2^i+\nu^24^i)+4\nu2^i\le(\nu^2+3\nu)4^{i+1}.
\]
In-degree and rank are \cref{lem:gt-target}. The $172\cdot2^n$ vertices $\langle6,m\rangle$ give
$2^n\le|V_n|$, and $|V_n|\le(172^2+3\cdot172)4^n+172\cdot2^n\le30272\cdot4^n$ by
\cref{lem:gt-target}. \Cref{thm:gt-price} with $\nu=172$ gives $2^n\le\BW(G_n)$, and
$\lfloor|V_n|/30272\rfloor\le4^n=(2^n)^2$ gives the last bound.
\end{proof}

\begin{proof}[Proof of \cref{cor:hierarchy}]
Let $S,L$ be given by \cref{thm:constant-space} for $k$. By \cref{cor:bwpeb} there is $c_0>0$
such that every semantic $\Res{k}$ refutation in formula
space $s$ of $\Peb_G[\oplus_{B'}]$, for any graph $G$ and any block map $B'$ that is disjoint on
$\Vars(\Peb_G)$ with blocks of size $k+1$ there, comes with $p\in\N$ such that $\BW(G)=p$ and
$c_0p^{1/k}\le s$, namely $c_0=(2(1+k+k2^{k+1})^{k-1}+1)^{-1/k}$, as $s\ge1$ because the last configuration of a refutation contains $\bot$. Put $c=c_0/30272^{1/(2k)}$. The block map $B$
is disjoint on $\N$ with $|B(v)|=k+1$ for all $v$.

Item~1 is \cref{lem:quadratic}. For item~2, every clause of $\Peb_{G_n}$ has at most $3$ literals
as $|\pred(v)|\le2$, so \cref{lem:encoding} with $c=3$ and $r=k+1$ shows that every clause of
$Q_n$ is proper of width at most $3(k+1)$. Item~3 is \cref{thm:constant-space} with the in-degree
and the rank function of \cref{lem:quadratic}. For item~4, a semantic $\Res{k}$ refutation of $Q_n$
in formula space $s$ gives $p=\BW(G_n)$ with $c_0p^{1/k}\le s$, and $2^n\le p$ by
\cref{lem:quadratic}. Then $|V_n|\le30272\cdot4^n\le30272\,p^2$, so
$|V_n|^{1/(2k)}\le30272^{1/(2k)}p^{1/k}$ and $c\,|V_n|^{1/(2k)}\le c_0p^{1/k}\le s$.
\end{proof}

\section{A length-space curve for resolution}\label{sec:curve}

From now on $k=1$ and $B(x)=\{\langle x,0\rangle,\langle x,1\rangle\}$, the block map of
\cref{sec:gap} for $k=1$. Write $\oplus=\oplus_B$, and for a shape $p=(r,b,h)$ of positive integers let $G_p=L(r,b,h)$ with vertex set
$V_p$ and $Q_p=\Peb_{G_p}[\oplus]$. For $1\le r\le n$ put $G_{r,n}=G_{(r,n,n)}$ and
$Q_{r,n}=Q_{(r,n,n)}$. The formula of \cref{thm:curve,thm:cumulative} is $Q_{r,n}$. By
\cref{lem:ladder-edges,lem:ladder-size} with $k=1$, $|V_p|=rb+hr$, every clause of $\Peb_{G_p}$ has
width at most $3$, every clause of $Q_p$ is proper of width at most $6$, $|Q_p|\le64(|V_p|+1)$ and
$|V_p|\le|\Vars(Q_p)|$. For a clause $A$ the clauses of $A[\oplus]$ have their variables in
$V_A=\bigcup_{\ell\in A}B(\var\ell)$, and $|A[\oplus]|\le2^{2|A|}$ by \cref{lem:encoding}, which
applies since $\oplus$ is $1$-non-authoritarian on $\N$ by \cref{lem:parity}.

\subsection{Lower bounds on axiom downloads}\label{sec:download-lower}

\begin{lemma}[every vertex is forced]\label{lem:allforced}
Let $p$ be a shape and $E\subseteq\N$ finite with $z\in E$ and $\pred(v)\subseteq E$ for all $v\in E$.
Then $V_p\subseteq E$.
\end{lemma}
\begin{proof}
Apply \cref{lem:ladder-closure} with $W=\emptyset$. By (c) every row end $\mu_j$ lies in $E$, and by
(a) every row vertex $c_{j,i}$ does. For a leg $i$, $\bar a_i\in\pred(c_{0,i})$, so $\bar a_i\in E$,
and (b) gives every $a_{i,j}\in E$.
\end{proof}

\begin{lemma}[one move per vertex]\label{lem:work}
Every complete pebbling of $G_p$, with any number of pebbles, in $t$ moves satisfies $|V_p|\le t$.
\end{lemma}
\begin{proof}
Apply \cref{lem:window}(b) with $n=t$ at the final configuration $(\{z\},\{z\})$. The configuration
after $t\mmd t=0$ moves is $(\emptyset,\emptyset)$, so we get $E$ with $|E|\le t$, $z\in E$ and
$\pred(v)\subseteq E$ for $v\in E$. By \cref{lem:allforced}, $|V_p|\le|E|\le t$.
\end{proof}

\begin{lemma}[baseline]\label{lem:baseline}
For $r,n\ge1$ and every $s$, every semantic $\Res{1}$ refutation of $Q_{r,n}$ in formula space $s$
with $d$ downloads and length $l$ satisfies $2rn+1\le4d$ and $d\le l$.
\end{lemma}
\begin{proof}
\Cref{cor:transfer1} gives a complete pebbling in $t$ moves with $t+1\le4d$, and \cref{lem:work}
gives $2rn=|V_{(r,n,n)}|\le t$. Downloads never exceed length.
\end{proof}

\begin{lemma}[space-time product for pebbling]\label{lem:product}
Let $s\ge1$ and $4s\le r\le n$, and let $G_{r,n}$ have a complete pebbling with $s$ pebbles in $t$
moves. Then $rn^2\le16st$.
\end{lemma}
\begin{proof}
Let $q=\lfloor(n-1)/2s\rfloor$ and $L=(r-2s)n-1$. Then $2sq\le n-1<n$. Since $n-1\ge4s-1\ge2s$ we have
$q\ge1$, and $n-1<2s(q+1)$ gives $n\le2s(q+1)\le4sq$. Since $4s\le r$ we have $r\le2(r-2s)$ and
$r-2s\ge2s\ge2$, and $n\ge4$, so $2(r-2s)n\ge4$ and $4L=2(r-2s)n+(2(r-2s)n-4)\ge rn$. As $2s<r$ and
$2sq<n=h$, \cref{lem:ladder-time}(a) gives $qL<t$. Therefore $rn^2=(rn)n\le4L\cdot4sq=16s\,(qL)\le16st$.
\end{proof}

\begin{lemma}[download lower bound]\label{lem:dlower}
Let $s\ge1$ and $12s\le r\le n$. Every semantic $\Res{1}$ refutation of $Q_{r,n}$ in formula space
$s$ with $d$ downloads and length $l$ satisfies $rn^2\le192\,s\,d$ and $d\le l$.
\end{lemma}
\begin{proof}
\Cref{cor:transfer1} gives a complete pebbling with $2s+1$ pebbles in $t$ moves with $t+1\le4d$.
Since $4(2s+1)=8s+4\le12s\le r$, \cref{lem:product} with $2s+1$ pebbles gives
$rn^2\le16(2s+1)t\le64(2s+1)d\le192sd$, as $2s+1\le3s$. Downloads never exceed length.
\end{proof}

\subsection{Compiling sets of clauses}\label{sec:compile-sets}

In this subsection and the next, $\Bt_s(l)$ refers to syntactic $\Res{1}$ derivations from $Q_p$ in
formula space $s$ (\cref{def:built}).

\begin{lemma}[compiling a set of clauses]\label{lem:compile-set}
Let $H\in\Bt_s(l)$, let $F\subseteq H$ be a set of clauses with $\Vars(F)\subseteq V$ and $|V|\le n$,
and let $Y$ be a set of proper clauses with $F\models Y$ and $|H\cup Y|+2n+1\le s$. Then
$H\cup Y\in\Bt_s(l+|Y|\,\Nodes(n))$.
\end{lemma}
\begin{proof}
Induction on $|Y|$. For $Y=\emptyset$ there is nothing to do. Let $Y=Y'\cup\{X\}$ with $X\notin Y'$.
As $|H\cup Y'|\le|H\cup Y|$, the induction hypothesis gives $H\cup Y'\in\Bt_s(l+|Y'|\Nodes(n))$.
Apply \cref{lem:local} to $H\cup Y'$, $\Dc=F\subseteq H\cup Y'$, $C=X$ and $V$. Indeed $F\models X$,
the variables of $F$ lie in $V\subseteq V\cup\Vars(X)$, and $|H\cup Y'|+2n+1\le s$. This gives
$H\cup Y\in\Bt_s(l+(|Y'|+1)\Nodes(n))$.
\end{proof}

\subsection{Upper bounds by replaying clause sets}\label{sec:replay}

Fix a shape $p=(r,b,h)$ and put
\[
\chi_0=3\cdot64+64\,\Nodes(18)=33\,554\,560,\qquad \capa(m)=64m+293 .
\]

\begin{definition}[replayable clause sets]\label{def:run}
For $m,l\in\N$, a set $\Dc$ of clauses is \emph{$m$-replayable at cost $l$}, written
$\Dc\in\Rpl_m(l)$, if every clause of $\Dc$ has width at most $3$ and $\Dc[\oplus]\in\Bt_{\capa(m)}(l\chi_0)$.
\end{definition}

\begin{lemma}[basic properties]\label{lem:run-basic}
(i) $\emptyset\in\Rpl_m(0)$. (ii) If $\Dc\in\Rpl_m(l)$ and $\Dc'\subseteq\Dc$ then $\Dc'\in\Rpl_m(l)$.
(iii) If $\Dc\in\Rpl_m(l)$ and $l\le l'$ then $\Dc\in\Rpl_m(l')$. (iv) If every clause of $\Dc$ has
width at most $3$ then $|\Dc[\oplus]|\le64|\Dc|$.
\end{lemma}
\begin{proof}
Part (i) holds as $\emptyset[\oplus]=\emptyset$. For (ii) we have $\Dc'[\oplus]\subseteq\Dc[\oplus]$, and
\cref{lem:built}(2) applies.
(iii) \Cref{lem:built}(1). (iv) $|A[\oplus]|\le2^6$ for $|A|\le3$.
\end{proof}

\begin{lemma}[one replay step]\label{lem:step}
Let $\Dc\in\Rpl_m(l)$ with $|\Dc|\le m$. Let $P\subseteq\Dc\cup\Peb_{G_p}$ with $|P|\le3$, and let $X$
be a clause of width at most $3$ such that every assignment satisfying all clauses of $P$ satisfies
$X$. Then $\Dc\cup\{X\}\in\Rpl_m(l+1)$.
\end{lemma}
\begin{proof}
All clauses of $P$ have width at most $3$. By \cref{lem:run-basic}(iv), $|\Dc[\oplus]|\le64m$,
$|P[\oplus]|\le192$ and $|X[\oplus]|\le64$, so
\begin{equation}\label{eq:room}
|\Dc[\oplus]\cup P[\oplus]\cup X[\oplus]|+2\cdot18+1\le 64m+192+64+37=\capa(m).
\end{equation}
\emph{Step 1.} $\Dc[\oplus]\cup P[\oplus]\in\Bt_{\capa(m)}(l\chi_0+|P[\oplus]|)$ by \cref{lem:built}(3).
Each $Y\in P[\oplus]$ lies in $A[\oplus]$ for some $A\in P$. If $A\in\Dc$ then $Y\in\Dc[\oplus]$ and
$Y$ is inferred from itself by weakening. Otherwise $A\in\Peb_{G_p}$ and $Y\in Q_p$ is an axiom. The
size condition follows from \eqref{eq:room}.

\emph{Step 2.} Let $V=\bigcup_{A\in P}V_A$. Then $|V|\le3\cdot6=18$ and $\Vars(P[\oplus])\subseteq V$.
If $\beta\models P[\oplus]$ then $\oplus(\beta)$ satisfies every $A\in P$ (\cref{lem:encoding}),
hence satisfies $X$, hence $\beta\models X[\oplus]$. So $P[\oplus]\models X[\oplus]$, whose clauses
are proper. By \cref{lem:compile-set}, with room from \eqref{eq:room},
\[
\Dc[\oplus]\cup P[\oplus]\cup X[\oplus]\in\Bt_{\capa(m)}\bigl(l\chi_0+|P[\oplus]|+|X[\oplus]|\Nodes(18)\bigr)
\subseteq\Bt_{\capa(m)}\bigl(l\chi_0+3\cdot64+64\,\Nodes(18)\bigr)=\Bt_{\capa(m)}((l+1)\chi_0).
\]
\emph{Step 3.} $(\Dc\cup\{X\})[\oplus]=\Dc[\oplus]\cup X[\oplus]$ is a subset, so \cref{lem:built}(2)
applies. The width condition on $\Dc\cup\{X\}$ holds.
\end{proof}

\begin{lemma}[closing a replay]\label{lem:close}
If $\Dc\in\Rpl_m(l)$ and $\bot\in\Dc$, then $Q_p$ has a syntactic $\Res{1}$ refutation in formula
space $\capa(m)$ of length at most $l\chi_0$.
\end{lemma}
\begin{proof}
Here $V_\bot=\emptyset$, and for $T=\emptyset$ the assignment $\oplus(\mathbf 1_\emptyset)$ falsifies $\bot$,
so $\bot[\oplus]=\{\bot\}$ and $\bot\in\Dc[\oplus]$. Apply \cref{lem:built}(4).
\end{proof}

For a finite $U\subseteq\N$ and a vertex $v$ write $\cond{U}{v}=\{x_v\}\cup\{\neg x_u:u\in U\}$, which
is satisfied exactly when $v$ is true whenever all of $U$ is true, and recall
$X_U=\{\{x_u\}:u\in U\}$. Note that $A_v=\cond{\pred(v)}{v}$.

\begin{lemma}[producing vertices]\label{lem:produce}
Let $\Dc\in\Rpl_m(l)$.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item If $|\Dc|\le m$, $v\in V_p$ and $X_{\pred(v)}\subseteq\Dc$, then $\Dc\cup\{\{x_v\}\}\in\Rpl_m(l+1)$.
\item If $|\Dc|+1\le m$, $i<r$ and $j<b$, then $\Dc\cup\{\{x_{a_{i,j}}\}\}\in\Rpl_m(l+j+1)$. In
particular $\Dc\cup\{\{x_{\bar a_i}\}\}\in\Rpl_m(l+b)$.
\item If $|\Dc|\le m$ and $\{x_z\}\in\Dc$, then $Q_p$ has a syntactic $\Res{1}$ refutation in formula
space $\capa(m)$ of length at most $(l+1)\chi_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Apply \cref{lem:step} with $P=\{A_v\}\cup X_{\pred(v)}$, which has $|P|\le3$, and $X=\{x_v\}$. An
assignment satisfying $P$ makes all predecessors true, and $A_v$ then makes $v$ true.

(2) Induction on $j$. For $j=0$, $\pred(a_{i,0})=\emptyset$ and (1) applies. For $j+1$, the induction
hypothesis gives $\Dc_1=\Dc\cup\{\{x_{a_{i,j}}\}\}\in\Rpl_m(l+j+1)$ with $|\Dc_1|\le|\Dc|+1\le m$, and (1)
gives $\Dc_1\cup\{\{x_{a_{i,j+1}}\}\}\in\Rpl_m(l+j+2)$. By \cref{lem:run-basic}(ii) so is the subset
$\Dc\cup\{\{x_{a_{i,j+1}}\}\}$. The case $j=b-1$ gives the last claim.

(3) Apply \cref{lem:step} with $P=\{\{x_z\},\{\neg x_z\}\}$ and $X=\bot$, which is possible as no
assignment satisfies $P$, and then \cref{lem:close}.
\end{proof}

\paragraph{Conditional rows.} For $j\le h$ let $\Inc(j)=X_{\prv(j,0)}$, where $\prv(j,0)=\{c_{j-1,r-1}\}$
for $j\ge1$, so that $\Inc(0)=\emptyset$, $\Inc(j)=\{\{x_{\mu_{j-1}}\}\}$ for $1\le j\le h$ and in
particular $\Inc(h)=\{\{x_z\}\}$, and let $\Line(j,0)=\emptyset$ and
$\Line(j,i)=\{\cond{\prv(j,0)}{c_{j,i-1}}\}$ for $i\ge1$. So $|\Inc(j)|\le1$ and $|\Line(j,i)|\le1$.
For $i\ge1$ the clause of $\Line(j,i)$ records that the last processed vertex $c_{j,i-1}$ of row $j$
is true if the row is entered, that is, if all of $\prv(j,0)$ is true. It says nothing about the
earlier vertices of the row.

\begin{lemma}[advancing and linking rows]\label{lem:advance}
Let $\Dc\in\Rpl_m(l)$ with $|\Dc|\le m$.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item If $i<r$, $j<h$, $\{x_{\bar a_i}\}\in\Dc$ and $\Line(j,i)\subseteq\Dc$, then
$\Line(j,i+1)\cup\Dc\in\Rpl_m(l+1)$.
\item If $j<h$, $\Inc(j)\subseteq\Dc$ and $\Line(j,r)\subseteq\Dc$, then
$\Inc(j+1)\cup\Dc\in\Rpl_m(l+1)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Take $P=\{A_{c_{j,i}},\{x_{\bar a_i}\}\}\cup\Line(j,i)$, so $|P|\le3$ and
$P\subseteq\Dc\cup\Peb_{G_p}$, and $X=\cond{\prv(j,0)}{c_{j,i}}$, of width at most $2$, so that
$\Line(j,i+1)=\{X\}$. Let $\gamma$ satisfy $P$ and make all of $\prv(j,0)$ true. Then $\gamma$ makes
all of $\prv(j,i)$ true: for $i=0$ this is the assumption, and for $i\ge1$ the clause of $\Line(j,i)$
gives $c_{j,i-1}$, while $\prv(j,i)=\{c_{j,i-1}\}$. Since $\gamma$ satisfies $\{x_{\bar a_i}\}$, all of
$\pred(c_{j,i})=\{\bar a_i\}\cup\prv(j,i)$ is true, and $A_{c_{j,i}}$ gives $c_{j,i}$. Apply
\cref{lem:step}.

(2) Here $\Line(j,r)=\{\cond{\prv(j,0)}{\mu_j}\}$ as $r\ge1$, and $\Inc(j+1)=\{\{x_{\mu_j}\}\}$. Take
$P=\Line(j,r)\cup\Inc(j)$, so $|P|\le2$, and $X=\{x_{\mu_j}\}$. An assignment satisfying $P$ makes
$\prv(j,0)$ true and hence $\mu_j$. Apply \cref{lem:step}.
\end{proof}

\paragraph{Batches of rows.} For $j,w,i\in\N$ let $\Rows(j,w,i)=\bigcup_{a<w}\Line(j+a,i)$, so that
$|\Rows(j,w,i)|\le w$, and put $\slots(w)=2w+2$ and $\bc(w)=r(b+w)+w$.

\begin{lemma}[one column of a batch]\label{lem:column}
If $\slots(w)\le m$, $j+w\le h$, $i<r$ and $\Rows(j,w,i)\cup\Inc(j)\in\Rpl_m(l)$, then
$\Rows(j,w,i+1)\cup\Inc(j)\in\Rpl_m(l+b+w)$.
\end{lemma}
\begin{proof}
Let $\Dc=\Rows(j,w,i)\cup\Inc(j)$, so $|\Dc|\le w+1$ and $|\Dc|+1\le w+2\le m$. By
\cref{lem:produce}(2), $\Fc=\Dc\cup\{\{x_{\bar a_i}\}\}\in\Rpl_m(l+b)$, and $|\Fc|\le w+2$. We claim
$\Rows(j,a,i+1)\cup\Fc\in\Rpl_m(l+b+a)$ for $a\le w$. For $a=0$ this is $\Fc$. For $a+1\le w$, the
configuration $\Rows(j,a,i+1)\cup\Fc$ has at most $a+w+2\le2w+1\le m$ clauses, it contains
$\{x_{\bar a_i}\}$ and $\Line(j+a,i)\subseteq\Dc\subseteq\Fc$, and $j+a<h$. \Cref{lem:advance}(1)
adds $\Line(j+a,i+1)$, giving $\Rows(j,a+1,i+1)\cup\Fc$ at cost $l+b+a+1$. For $a=w$, erase down to
the subset $\Rows(j,w,i+1)\cup\Inc(j)$ (\cref{lem:run-basic}(ii)).
\end{proof}

\begin{lemma}[serving a batch]\label{lem:serve}
Let $\slots(w)\le m$.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item If $j+w\le h$ and $\Rows(j,w,r)\cup\Inc(j)\in\Rpl_m(l)$ then $\Inc(j+w)\in\Rpl_m(l+w)$.
\item If $j+w\le h$ and $\Inc(j)\in\Rpl_m(l)$ then $\Inc(j+w)\in\Rpl_m(l+\bc(w))$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) We show $\Rows(j,w,r)\cup\Inc(j+a)\in\Rpl_m(l+a)$ for $a\le w$. In the step from $a$ to $a+1$, for
$a<w$, the configuration has at most $w+1\le m$ clauses and contains $\Inc(j+a)$ and
$\Line(j+a,r)\subseteq\Rows(j,w,r)$, and $j+a<h$. \Cref{lem:advance}(2) adds $\Inc(j+a+1)$, and we
erase down to the subset $\Rows(j,w,r)\cup\Inc(j+a+1)$ (\cref{lem:run-basic}(ii)). Finally erase down
to the subset $\Inc(j+w)$. Erasing down to the desired set, rather than erasing the clauses of
$\Inc(j+a)$ and $\Rows(j,w,r)$ one by one, matters when clauses coincide. For $j=0$ and $w=1$ the
clause of $\Line(0,r)$ is $\{x_{\mu_0}\}$, so $\Rows(0,1,r)=\Inc(1)$.

(2) Since $\Line(\cdot,0)=\emptyset$, we have $\Rows(j,w,0)\cup\Inc(j)=\Inc(j)$. \Cref{lem:column}
applied for $i=0,\dots,r-1$ gives $\Rows(j,w,r)\cup\Inc(j)\in\Rpl_m(l+r(b+w))$, and (1), which
applies as $j+w\le h$, gives
$\Inc(j+w)\in\Rpl_m(l+r(b+w)+w)$.
\end{proof}

\begin{lemma}[batched refutation]\label{lem:batched}
Let $w,q\in\N$ with $h\le qw$. Then $Q_p$ has a syntactic $\Res{1}$ refutation in formula space
$\capa(\slots(w))$ of length at most $(q\,\bc(w)+1)\chi_0$.
\end{lemma}
\begin{proof}
Put $m=\slots(w)$. We show by induction on $a$ that $\Inc(n')\in\Rpl_m(a\,\bc(w))$ whenever $n'\le h$
and $n'\le aw$. For $a=0$, $n'=0$ and $\Inc(0)=\emptyset\in\Rpl_m(0)$. For $a+1$, let
$\delta=\min(n',w)$. Then $n'-\delta\le aw$, since it is $0$ if $n'\le w$ and $n'-w\le aw$ otherwise,
so $\Inc(n'-\delta)\in\Rpl_m(a\,\bc(w))$. Since $\slots(\delta)\le m$ and $(n'-\delta)+\delta\le h$,
\cref{lem:serve}(2) with batch size $\delta$ gives
$\Inc(n')\in\Rpl_m(a\,\bc(w)+\bc(\delta))\subseteq\Rpl_m((a+1)\bc(w))$, because $\bc$ is
non-decreasing. With $a=q$ and $n'=h$ we get $\Inc(h)=\{\{x_{\mu_{h-1}}\}\}=\{\{x_z\}\}\in\Rpl_m(q\,\bc(w))$,
and $|\Inc(h)|=1\le m$, so \cref{lem:produce}(3) finishes.
\end{proof}

\begin{lemma}[cached refutation]\label{lem:cached}
$Q_p$ has a syntactic $\Res{1}$ refutation in formula space $\capa(r+1)$ of length at most
$(|V_p|+1)\chi_0$.
\end{lemma}
\begin{proof}
Let $\Tips=\{\{x_{\bar a_i}\}:i<r\}$ and $m=r+1$. First, $\{\{x_{\bar a_{i'}}\}:i'<i\}\in\Rpl_m(ib)$ for
$i\le r$, by induction using \cref{lem:produce}(2), as the configuration has at most $i<r$ clauses
and so $|\Dc|+1\le m$. Thus $\Tips\in\Rpl_m(rb)$.

Next, for $j<h$, if $\Inc(j)\cup\Tips\in\Rpl_m(l)$ then $\Inc(j+1)\cup\Tips\in\Rpl_m(l+r)$. Indeed we
show $X_{\prv(j,i)}\cup\Tips\in\Rpl_m(l+i)$ for $i\le r$, where $\prv(j,r)$ is read as $\{\mu_j\}$. For
$i=0$ this is the hypothesis. The configuration has at most $1+r=m$ clauses and contains
$X_{\pred(c_{j,i})}=X_{\{\bar a_i\}\cup\prv(j,i)}$. \Cref{lem:produce}(1) adds $\{x_{c_{j,i}}\}$, and
erasing $X_{\prv(j,i)}$ leaves $X_{\prv(j,i+1)}\cup\Tips$ since $\prv(j,i+1)=\{c_{j,i}\}$. Finally
$\prv(j,r)=\{\mu_j\}=\prv(j+1,0)$, so $X_{\prv(j,r)}=\Inc(j+1)$.

Starting from $\Inc(0)\cup\Tips=\Tips$, after $h$ rows $\Inc(h)\cup\Tips\in\Rpl_m(rb+hr)=\Rpl_m(|V_p|)$.
Erase $\Tips$ and apply \cref{lem:produce}(3) to $\Inc(h)=\{\{x_z\}\}$.
\end{proof}

From now on let $\theta=\capa(\slots(1))=\capa(4)=549$ and $\Phi_0=14\theta\chi_0=257\,900\,348\,160$.

\begin{lemma}[space of a batch]\label{lem:slots}
If $w\ge1$ then $\capa(\slots(w))\le w\theta$.
\end{lemma}
\begin{proof}
We have $\capa(2w+2)=64(2w+6)+37\le64\cdot8w+37w=549w$, using $2w+6\le8w$ and $37\le37w$.
\end{proof}

\begin{lemma}[upper bounds on $Q_{r,n}$]\label{lem:upper}
Let $r,n\ge1$.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item If $\theta\le s\le n$, then $Q_{r,n}$ has a syntactic $\Res{1}$ refutation in formula space $s$
of length $l$ with $s\,l\le\Phi_0\,rn^2$.
\item $Q_{r,n}$ has a syntactic $\Res{1}$ refutation in formula space $r\theta$ of length at most
$(2rn+1)\chi_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Here $p=(r,n,n)$ and $|V_p|=2rn$.

(1) Let $w=\lfloor s/\theta\rfloor\ge1$ and $q=\lfloor n/w\rfloor+1$. Then $w\theta\le s$, so
$w\le s\le n$. Writing $n=w\lfloor n/w\rfloor+(n\bmod w)$ with $n\bmod w<w$ gives $n\le qw$ and
$qw=w\lfloor n/w\rfloor+w\le n+w\le2n$. Writing $s=\theta w+(s\bmod\theta)$ gives
$s<\theta(w+1)\le2w\theta$. Moreover $\bc(w)=r(n+w)+w\le2rn+n\le3rn$ and
\[
w\bigl(q\,\bc(w)+1\bigr)=(qw)\bc(w)+w\le2n\cdot3rn+rn^2=7rn^2 .
\]
\Cref{lem:batched} with $h=n\le qw$ gives a refutation in formula space $\capa(\slots(w))\le w\theta\le s$
(\cref{lem:slots,lem:built}(5)) of length $l\le(q\,\bc(w)+1)\chi_0$, and
$s\,l\le2w\theta(q\,\bc(w)+1)\chi_0\le14\theta\chi_0\,rn^2$.

(2) \Cref{lem:cached} gives formula space $\capa(r+1)\le\capa(2r+2)\le r\theta$ and length at most
$(2rn+1)\chi_0$.
\end{proof}

\begin{lemma}[dimensions]\label{lem:dimensions}
For $r,n\ge1$ we have $2rn\le6|Q_{r,n}|$ and $|Q_{r,n}|\le64(2rn+1)$, and every clause of $Q_{r,n}$ is
proper of width at most $6$.
\end{lemma}
\begin{proof}
By \cref{lem:ladder-size} with $k=1$, $2rn=|V_{(r,n,n)}|\le|\Vars(Q_{r,n})|\le6|Q_{r,n}|$, since each
clause has at most $6$ variables, $|Q_{r,n}|\le64(2rn+1)$, and the clauses are proper of width at most
$6$.
\end{proof}

\begin{proposition}[bounds between the two regimes]\label{prop:ladder-bounds}
Let $1\le r\le n$. Every semantic $\Res{1}$ refutation of $Q_{r,n}$ in any formula space with $d$
downloads satisfies $2rn+1\le4d$. For every $s$ with $\min(s,n)\ge\theta$, $Q_{r,n}$ has a syntactic
$\Res{1}$ refutation in formula space $s$ of length $l$ with $\min(s,n)\,l\le\Phi_0\,rn^2$. Moreover
$\capa(r+1)=64r+357$, and for every $s\ge64r+357$, $Q_{r,n}$ has a syntactic $\Res{1}$ refutation in
formula space $s$ of length at most $(2rn+1)\chi_0$. The same holds with refutations in resolution
with weakening in place of syntactic $\Res{1}$ refutations.
\end{proposition}
\begin{proof}
The first claim is \cref{lem:baseline}. For the second apply \cref{lem:upper}(1) with $\min(s,n)$ in
place of $s$ and \cref{lem:built}(5). The value of $\capa(r+1)$ is the definition, and the last claim
is \cref{lem:cached} with \cref{lem:built}(5), as $|V_{(r,n,n)}|=2rn$. The last sentence follows by
\cref{lem:r1-clean}.
\end{proof}

\subsection{Proof of the length-space curve}\label{sec:curve-proof}

\begin{proof}[Proof of \cref{thm:curve}]
Let $C=\theta=549$ and $K=\Phi_0+\chi_0=257\,933\,902\,720$, and let $Q=Q_{r,n}$ with $n\ge r\ge1$.
Items~1 and~2 are \cref{lem:dimensions}, and item~3 is \cref{lem:baseline}. For item~4 let
$\theta\le s$ and $12s\le r$. Then $s\ge1$ and $s\le r\le n$, so \cref{lem:dlower} gives (a), and
\cref{lem:upper}(1) gives a refutation in formula space $s$ with $s\,l\le\Phi_0\,rn^2\le K\,rn^2$. For
item~5, \cref{lem:upper}(2) gives formula space $\theta r=Cr$ and $l\le(2rn+1)\chi_0\le K(2rn+1)$.
\end{proof}

\section{Cumulative space}\label{sec:cumulative}

We keep the notation of \cref{sec:curve}. The lower bounds of \cref{thm:cumulative} are proved
directly on refutations, without passing through pebblings. Alwen, de Rezende, Nordstr\"om and
Vinyals derive cumulative-space trade-offs from dispersion properties of the underlying graph via
pebbling \cite[Section~2.3 and Theorem~13]{alwen2017cumulative}. Here the window argument is run
directly on refutations because the transfer of \cref{cor:transfer1} does not control the
cumulative space.

\subsection{Download bills}\label{sec:bills}

\begin{definition}[bills]\label{def:bill}
For a function $f$ from configurations to $\N$, the \emph{$f$-bill} of a derivation
$\Dc_0,\dots,\Dc_T$ is $\sum f(\Dc_{t-1})$, the sum over the download steps $\Dc_{t-1}\to\Dc_t$ of the
fee of the configuration \emph{before} the download.
\end{definition}

\begin{lemma}[bills against cumulative space]\label{lem:bills}
Consider a derivation in formula space $s$ from $\emptyset$ with $d$ downloads, length $l$ and
cumulative space $\zeta$.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item If $f(\Dc)\le|\Dc|$ for all $\Dc$, the $f$-bill is at most $\zeta$.
\item If $f(\Dc)\le c$ for all configurations admissible in space $s$, the $f$-bill is at most $dc$.
\item If $a\,f'(\Dc)\le b\,f(\Dc)+c$ for all configurations admissible in space $s$, and $Z,Z'$ are the
$f$- and $f'$-bills, then $aZ'\le bZ+cd$.
\item $\zeta\le2sl$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) A download $\Dc_{t-1}\to\Dc_t=\Dc_{t-1}\cup\{A\}$ contributes $f(\Dc_{t-1})\le|\Dc_{t-1}|\le|\Dc_t|$
to the bill and $|\Dc_t|$ to $\zeta$, and other steps contribute $0$ to the bill and $|\Dc_t|\ge0$ to
$\zeta$. (2) Each of the $d$ terms is at most $c$, since every $\Dc_{t-1}$ is admissible. (3) Sum
$af'(\Dc_{t-1})\le bf(\Dc_{t-1})+c$ over the $d$ downloads.

(4) We show $\zeta_t+s|\Dc_t|\le2sl_t$ for the counts $\zeta_t,l_t$ of the first $t$ steps. For $t=0$
both sides vanish. A download or inference has $|\Dc_t|\le|\Dc_{t-1}|+1$ and $|\Dc_t|\le s$, so
$\zeta_t+s|\Dc_t|\le \zeta_{t-1}+s+s|\Dc_{t-1}|+s\le2sl_{t-1}+2s=2sl_t$. An erasure has
$|\Dc_t|=|\Dc_{t-1}|-1$ and $l_t=l_{t-1}$, so $\zeta_t+s|\Dc_t|=\zeta_{t-1}+s|\Dc_{t-1}|+|\Dc_t|-s\le2sl_t$.
Finally drop $s|\Dc_T|\ge0$.
\end{proof}

\subsection{Realisable assignments and passes}\label{sec:passes}

Fix a shape $p$. For a configuration $\Dc$ let $\Real(\Dc)$ be the set of assignments $\alpha$ that
are realisable for $\Dc$ in the sense of \cref{lem:realisable} with $\rho=\oplus$ and $J=V_p$, that
is, some $\beta\models\Dc$ has $\oplus_x(\beta)=\alpha(x)$ for all $x\in V_p$. The \emph{boundary} of
$\Dc$ is $\bd\Dc=\Vars(\Proj^{V_p}_\oplus(\Dc))\subseteq V_p$.

\begin{lemma}[boundary facts]\label{lem:boundary}
Let $\Dc$ be a configuration.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item If $\alpha\in\Real(\Dc)$ and $\alpha'$ agrees with $\alpha$ on $\bd\Dc$, then
$\alpha'\in\Real(\Dc)$.
\item If $\Dc$ is admissible for $\Res{1}$ in some formula space, then $|\bd\Dc|\le|\Dc|$.
\item If every assignment satisfies $\Dc$, then $\Real(\Dc)$ contains every assignment and
$\bd\Dc=\emptyset$.
\item If $\bot\in\Dc$, then $\Real(\Dc)=\emptyset$ and $\bd\Dc=\emptyset$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) By \cref{lem:realisable}, $\alpha$ satisfies every clause $C$ of $\Proj(\Dc)$, and $\alpha'$ agrees
with $\alpha$ on $\Vars(C)\subseteq\bd\Dc$. So $\alpha'$ satisfies $\Proj(\Dc)$, and
$\alpha'\in\Real(\Dc)$ by \cref{lem:realisable}. (2) By \cref{lem:parity}, $\oplus$ is
$1$-non-authoritarian on $V_p$, and \cref{lem:proj-basic}(d) with $k=1$ and $r=2$ gives
$|\bd\Dc|\le\fan(2,1)^0|\Dc|=|\Dc|$. (3) Given $\alpha$, choose $e_x\in B(x)$ for every $x$, and let
$\beta(e_x)=\alpha(x)$ and $\beta(y)=0$ for all other $y$. As the blocks are disjoint and of size
$2$, $\oplus(\beta)=\alpha$, and $\beta\models\Dc$. If $\Proj(\Dc)$ contained a clause $C$, then, $C$
being proper, some $\alpha$ would falsify it (\cref{lem:consistent}), contradicting
\cref{lem:realisable}. So $\Proj(\Dc)=\emptyset$. (4) The configuration $\Dc$ has no model. Hence $\Dc\models_\oplus U$
for every clause $U$, in particular for $\bot$, so no clause with a literal is a prime implicate,
and $\Proj(\Dc)\subseteq\{\bot\}$ has no variables.
\end{proof}

\begin{definition}[passes]\label{def:pass}
For configurations $\Dc,\Ec$ and $d\in\N$, a \emph{pass from $\Dc$ to $\Ec$ of cost $d$} is a set
$X\subseteq V_p$ with $|X|\le d$ such that every $\alpha\in\Real(\Dc)$ with $\alpha(z)=0$ which
satisfies $A_v$ for every $v\in X$ belongs to $\Real(\Ec)$. We write $\Pass(\Dc,\Ec,d)$ if such an $X$
exists.
\end{definition}

\begin{lemma}[composing passes]\label{lem:pass}
The following hold.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item $\Pass(\Dc,\Dc,0)$, and if $\Pass(\Dc,\Ec,d)$ and $\Pass(\Ec,\Fc,d')$ then $\Pass(\Dc,\Fc,d+d')$.
\item If every model of $\Dc$ is a model of $\Ec$ then $\Pass(\Dc,\Ec,0)$.
\item If a semantic $\Res{1}$ step from $Q_p$ with $a\in\{0,1\}$ downloads turns $\Dc$ into $\Ec$,
then $\Pass(\Dc,\Ec,a)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Take $X=\emptyset$, and for composition take $X\cup X'$. An $\alpha$ as required for $X\cup X'$ is
in $\Real(\Ec)$ by the first pass and then in $\Real(\Fc)$ by the second. (2) Take $X=\emptyset$. A
model realising $\alpha$ for $\Dc$ realises it for $\Ec$.

(3) An inference adds $A$ with $\Dc\models A$, so $\Dc$ and $\Dc\cup\{A\}$ have the same models, and
an erasure weakens. In both cases (2) applies. Let the step download $Y\in Q_p$, so $Y\in A[\oplus]$
for some $A\in\Peb_{G_p}$, and let $\alpha\in\Real(\Dc)$ be realised by $\beta\models\Dc$. If $\alpha$
satisfies $A$, then so does $\oplus(\beta)$, which agrees with $\alpha$ on $\Vars(A)\subseteq V_p$, so
$\beta\models A[\oplus]$ by \cref{lem:encoding}, in particular $\beta\models Y$, and $\beta$ realises
$\alpha$ for $\Dc\cup\{Y\}$. If $A=\{\neg x_z\}$ take $X=\emptyset$, since the hypothesis
$\alpha(z)=0$ says that $\alpha$ satisfies $A$. If $A=A_v$ take $X=\{v\}$.
\end{proof}

\begin{lemma}[sampling a refutation at its downloads]\label{lem:samples}
Let $\Dc_0=\emptyset,\dots,\Dc_T$ be a semantic $\Res{1}$ derivation from $Q_p$ in formula space $s$
with $d$ downloads, and let $f$ be a fee function with $f$-bill $Z$. There are configurations
$S_0,\dots,S_d$, all admissible in space $s$, such that $S_d=\Dc_T$, every assignment satisfies
$S_0$, $\Pass(S_i,S_j,j-i)$ for $0\le i\le j\le d$, and $\sum_{i<d}f(S_i)=Z$.
\end{lemma}
\begin{proof}
For $i<d$ let $S_i$ be the configuration immediately before the $(i+1)$-st download, and $S_d=\Dc_T$.
Then $\sum_{i<d}f(S_i)=Z$ by the definition of the bill, and all $S_i$ are admissible. The steps
before the first download, all of them if $d=0$, are inferences and erasures starting from
$\emptyset$. By induction every configuration reached by them is satisfied by every assignment,
since a semantic inference from a configuration satisfied by all assignments yields a formula
satisfied by all assignments. In particular this holds for $S_0$. For $i\le j$, the steps from $S_i$
to $S_j$ contain exactly $j-i$ downloads, the $(i+1)$-st up to the $j$-th, so composing
\cref{lem:pass}(3) over these steps with \cref{lem:pass}(1) gives $\Pass(S_i,S_j,j-i)$.
\end{proof}

\subsection{Rerouting through a leg}\label{sec:reroute}

Fix a shape $p=(r,b,h)$. For $j,i,y\in\N$ define assignments $\tau_j$ and $\eta_{j,i,y}$ on the
vertices by
\begin{gather*}
\tau_j(a_{i',y'})=1,\qquad \tau_j(c_{j',i'})=[j'<j],\\
\eta_{j,i,y}(a_{i',y'})=[i'\ne i\text{ or }y'<y],\qquad
\eta_{j,i,y}(c_{j',i'})=[j'<j\text{ or }(j'=j\text{ and }i'<i)],
\end{gather*}
and let both take the value $1$ on all variables that are not vertices. So $\tau_j$ makes the legs
and the rows before $j$ true and the rows from $j$ on false, while $\eta_{j,i,y}$ makes leg $i$ false
from height $y$ upwards, all other legs true, the rows before $j$ and the first $i$ vertices of row
$j$ true, and the rest false.

\begin{lemma}[properties of the reroute]\label{lem:route}
Let $j<h$, $i<r$ and $y<b$.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item If $x$ is not a vertex of index $i$ or $j$, then $\eta_{j,i,y}(x)=\tau_j(x)$.
\item $\eta_{j,i,y}(z)=0$.
\item $\eta_{j,i,y}$ satisfies $A_v$ for every $v\in V_p\setminus\{a_{i,y}\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) For a leg vertex of index $i'\ne i$ both values are $1$. For a row vertex $c_{j',i'}$ with
$j'\ne j$ both values are $[j'<j]$. Off the vertices both values are $1$.

(2) The target is $z=c_{h-1,r-1}$, and neither $h-1<j$ nor ($h-1=j$ and $r-1<i$) holds.

(3) Write $\eta=\eta_{j,i,y}$ and assume all predecessors of $v$ are true under $\eta$. We show
$\eta(v)=1$. Let first $v=a_{i',y'}$ be a leg vertex. If $i'\ne i$ then $\eta(v)=1$. If $i'=i$, then
$y'\ne y$. Suppose $y'\ge y$, so $y'\ge y+1\ge1$ and $a_{i,y'-1}\in\pred(v)$ is true, that is
$y'-1<y$, contradicting $y'\ge y+1$. Hence $y'<y$ and $\eta(v)=1$. Let now $v=c_{j',i'}$ be a row
vertex. Its predecessor $\bar a_{i'}=a_{i',b-1}$ is true, and $b-1<y$ is false, so $i'\ne i$. We
must show $j'<j$ or ($j'=j$ and $i'<i$). If $i'\ge1$, the predecessor $c_{j',i'-1}$ is true, so
$j'<j$, or $j'=j$ and $i'-1<i$, which with $i'\ne i$ gives $i'<i$. If $i'=0$ and $j'=0$, then $j'<j$
if $j>0$, and if $j=0$ then $j'=j$ and $0<i$ because $i\ne i'=0$. If $i'=0$ and $j'\ge1$, the
predecessor $\mu_{j'-1}=c_{j'-1,r-1}$ is true. Since $r-1<i$ is impossible, $j'-1<j$, so $j'\le j$. If
$j'<j$ we are done, and if $j'=j$ then $0<i$ because $i\ne0$.
\end{proof}

\begin{lemma}[losing a row costs a rectangle of downloads]\label{lem:required}
Let $\Pass(\Dc,\Ec,d)$, $j<h$, $\tau_j\in\Real(\Dc)$ and $\tau_j\notin\Real(\Ec)$, and let
$W\subseteq V_p$ be a set with $\bd\Dc\cup\bd\Ec\subseteq W$ and $j\notin\iota(W)$. Then
$(r\mmd|W|)\,b\le d$.
\end{lemma}
\begin{proof}
Let $X$ be the pass and $I=\{i<r\}\setminus\iota(W)$, so
$|I|=r-|\{i<r\}\cap\iota(W)|\ge r\mmd|W|$. We claim
$a_{i,y}\in X$ for all $i\in I$ and $y<b$. Since these $|I|\,b$ vertices are distinct, this gives
$(r\mmd|W|)b\le|I|b\le|X|\le d$. Suppose $a_{i,y}\notin X$ and let $\eta=\eta_{j,i,y}$. Every $x\in W$
is a vertex of index different from $i$ and from $j$, so $\eta=\tau_j$ on $W$ by
\cref{lem:route}(1). By \cref{lem:boundary}(1), as $\bd\Dc\subseteq W$, $\eta\in\Real(\Dc)$. Further
$\eta(z)=0$ and $\eta$ satisfies $A_v$ for all $v\in X\subseteq V_p\setminus\{a_{i,y}\}$
(\cref{lem:route}), so $\eta\in\Real(\Ec)$ by the pass. Again by \cref{lem:boundary}(1), as
$\bd\Ec\subseteq W$, $\tau_j\in\Real(\Ec)$, a contradiction.
\end{proof}

\subsection{Sliding charges}\label{sec:sliding}

For a configuration $\Dc$ let $\Lost(\Dc)=\{j<h:\tau_j\notin\Real(\Dc)\}$, so $|\Lost(\Dc)|\le h$.

\begin{lemma}[progress over a short window]\label{lem:progress}
Let $\Pass(\Dc,\Ec,d)$ with $2d<rb$, and put $x=|\bd\Dc|$ and $y=|\bd\Ec|$. Then
$|\Lost(\Ec)|\le|\Lost(\Dc)|+x+y$ or $r<2(x+y)$.
\end{lemma}
\begin{proof}
Assume $r\ge2(x+y)$ and let $W=\bd\Dc\cup\bd\Ec$, so $|W|\le x+y\le r/2$ and $r\le2(r-|W|)$. We show
$\Lost(\Ec)\subseteq\Lost(\Dc)\cup\iota(W)$, which gives the claim as $|\iota(W)|\le|W|\le x+y$. Let
$j\in\Lost(\Ec)$ with $j\notin\Lost(\Dc)$ and $j\notin\iota(W)$. Then \cref{lem:required} gives
$(r-|W|)b\le d$, whence $rb\le2(r-|W|)b\le2d<rb$, a contradiction.
\end{proof}

\begin{lemma}[sliding windows]\label{lem:slide}
Let $d,L\in\N$ and $u,w\colon\N\to\N$ with $u(0)=0$, $w(0)=0$, $w(d)=0$, and $u(j)\le u(i)+w(i)+w(j)$
whenever $i\le j\le d$ and $j-i\le L$. Then $L\,u(d)\le2\sum_{i<d}w(i)$.
\end{lemma}
\begin{proof}
For $0\le i<d+L$ put $i'=i\mmd L$ and $i''=\min(i,d)$. Then $i'\le i''\le d$ and $i''-i'\le L$. Indeed,
if $i\ge L$ then $i''-i'\le i-(i-L)=L$, if $i<L$ then $i'=0$ and $i''\le i<L$, and $i\mmd L\le d$
since $i<d+L$. Hence
\[
\sum_{i<d+L}u(i'')\le\sum_{i<d+L}u(i')+\sum_{i<d+L}w(i')+\sum_{i<d+L}w(i'').
\]
For any $g$ with $g(0)=0$ we have $\sum_{i<d+L}g(i\mmd L)=\sum_{i<L}g(0)+\sum_{i<d}g(i)=\sum_{i<d}g(i)$,
and for any $g$ we have $\sum_{i<d+L}g(\min(i,d))=\sum_{i<d}g(i)+L\,g(d)$. Applying this to $u$ and
$w$, using $u(0)=w(0)=0$ and $w(d)=0$, gives
\[
\sum_{i<d}u(i)+L\,u(d)\le\sum_{i<d}u(i)+\sum_{i<d}w(i)+\sum_{i<d}w(i),
\]
which is the claim.
\end{proof}

\begin{lemma}[integrating the progress]\label{lem:integrate}
Let a semantic $\Res{1}$ refutation of $Q_p$ in formula space $s$ have $f$-bill $Z$. Let $L\in\N$ and
let $\nu$ be a function from configurations to $\N$ such that $\nu(\Dc)=0$ whenever
$\bd\Dc=\emptyset$, $\nu(\Dc)\le f(\Dc)$ for every $\Dc$ admissible in space $s$, and
$|\Lost(\Ec)|\le|\Lost(\Dc)|+\nu(\Dc)+\nu(\Ec)$ whenever $\Pass(\Dc,\Ec,a)$ with $a\le L$ and $\Dc,\Ec$
admissible in space $s$. Then $L\,h\le2Z$.
\end{lemma}
\begin{proof}
Take $S_0,\dots,S_d$ from \cref{lem:samples} and put $u(i)=|\Lost(S_i)|$ and $w(i)=\nu(S_i)$. By
\cref{lem:boundary}(3), $u(0)=0$ and $\bd S_0=\emptyset$, so $w(0)=0$. As $\bot\in S_d$,
\cref{lem:boundary}(4) gives $u(d)=h$ and $w(d)=0$. For $i\le j\le d$ with $j-i\le L$ we have
$\Pass(S_i,S_j,j-i)$, so $u(j)\le u(i)+w(i)+w(j)$. \Cref{lem:slide} gives
$Lh\le2\sum_{i<d}w(i)\le2\sum_{i<d}f(S_i)=2Z$.
\end{proof}

\subsection{Pricing the boundary}\label{sec:pricing}

Now let $p=(r,n,n)$ with $1\le r\le n$. Let $\rate(x)=n$ if $r<4x$ and $\rate(x)=x$ otherwise, and for
configurations let $\toll(\Dc)=\rate(|\Dc|)$ and $\clip(\Dc)=\min(r,|\Dc|)$.

\begin{lemma}\label{lem:rate}
$\rate$ is non-decreasing and $\rate(0)=0$.
\end{lemma}
\begin{proof}
Let $x\le y$. If $4y\le r$ then $4x\le r$ and the values are $x\le y$. If $r<4y$ and $4x\le r$, then
$\rate(x)=x\le r\le n=\rate(y)$. If $r<4x$ both values are $n$. Also $\rate(0)=0$.
\end{proof}

\begin{lemma}[toll lower bound]\label{lem:toll}
If $rn\ge3$, every semantic $\Res{1}$ refutation of $Q_{r,n}$ in formula space $s$ has $\toll$-bill
$Z$ with $rn^2\le8Z$.
\end{lemma}
\begin{proof}
Let $L=\lfloor(rn-1)/2\rfloor$ and $\nu(\Dc)=\rate(|\bd\Dc|)$. We check the hypotheses of
\cref{lem:integrate}, where $h=b=n$. If $\bd\Dc=\emptyset$ then $\nu(\Dc)=\rate(0)=0$. If $\Dc$ is
admissible then $|\bd\Dc|\le|\Dc|$ (\cref{lem:boundary}(2)), so $\nu(\Dc)\le\toll(\Dc)$ by
\cref{lem:rate}. Let $\Pass(\Dc,\Ec,a)$ with $a\le L$. Then $2a\le rn-1<rn=rb$, so
\cref{lem:progress} applies with $x=|\bd\Dc|$ and $y=|\bd\Ec|$. If $r<4x$ then
$\nu(\Dc)=n\ge|\Lost(\Ec)|$, and if $r<4y$ then $\nu(\Ec)=n\ge|\Lost(\Ec)|$. Otherwise $4x\le r$ and
$4y\le r$, so $2(x+y)\le r$, the second alternative of \cref{lem:progress} fails, and
$|\Lost(\Ec)|\le|\Lost(\Dc)|+x+y=|\Lost(\Dc)|+\nu(\Dc)+\nu(\Ec)$. Hence $Ln\le2Z$. Finally $rn\le4L$,
since $L=1$ if $rn=3$ and $4L\ge2(rn-2)\ge rn$ if $rn\ge4$. So $rn^2\le4Ln\le8Z$.
\end{proof}

\begin{lemma}[clipped and restricted bills]\label{lem:clip}
Let $rn\ge3$ and consider a semantic $\Res{1}$ refutation of $Q_{r,n}$ in formula space $s$.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item Its $\clip$-bill $Z$ satisfies $r^2n\le32Z$.
\item If $4s\le r$, its bill $Z$ for the fee $f(\Dc)=|\Dc|$ satisfies $rn^2\le8Z$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) We claim $r\,\toll(\Dc)\le4n\,\clip(\Dc)$ for all $\Dc$. If $r<4|\Dc|$, then $\toll(\Dc)=n$ and
$r\le4\min(r,|\Dc|)$, since both $r\le4r$ and $r<4|\Dc|$, so $rn\le4n\clip(\Dc)$. Otherwise
$|\Dc|\le r/4\le r$, $\clip(\Dc)=|\Dc|=\toll(\Dc)$ and $r|\Dc|\le4n|\Dc|$ as $r\le n$. By
\cref{lem:bills}(3) with $(a,b,c)=(r,4n,0)$ the $\toll$-bill $Z'$ satisfies $rZ'\le4nZ$, and
\cref{lem:toll} gives $r\cdot rn^2\le8rZ'\le32nZ$. Divide by $n\ge1$.

(2) For $\Dc$ admissible in space $s$, $4|\Dc|\le4s\le r$, so $\toll(\Dc)=|\Dc|$. \Cref{lem:bills}(3)
with $(1,1,0)$ gives $Z'\le Z$ for the $\toll$-bill $Z'$, and \cref{lem:toll} gives
$rn^2\le8Z'\le8Z$.
\end{proof}

\subsection{Proofs of the cumulative-space curve and the simultaneous gain}\label{sec:gain}

\begin{lemma}[cumulative lower bounds]\label{lem:cumlower}
Let $1\le r\le n$ and $rn\ge3$, and consider a semantic $\Res{1}$ refutation of $Q_{r,n}$ in formula
space $s$ with $d$ downloads, length $l$ and cumulative space $\zeta$.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item $r^2n\le32\zeta$, $2rn+1\le4d$ and $d\le l$.
\item If $4s\le r$ then $rn^2\le8\zeta$, $rn^2\le8sd$ and $d\le l$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Since $\clip(\Dc)\le|\Dc|$, the $\clip$-bill $Z$ is at most $\zeta$ (\cref{lem:bills}(1)), and
\cref{lem:clip}(1) gives $r^2n\le32Z\le32\zeta$. The rest is \cref{lem:baseline}. (2) Let $Z$ be the
bill for the fee $|\Dc|$. Then $Z\le\zeta$ by \cref{lem:bills}(1) and $Z\le ds$ by \cref{lem:bills}(2)
with $c=s$, and $rn^2\le8Z$ by \cref{lem:clip}(2). Downloads never exceed length.
\end{proof}

\Cref{lem:cumlower}(2) needs neither $s\ge C$ nor $12s\le r$. Together with the proofs of
\cref{thm:curve,thm:cumulative}, which use the same formula, this gives the following corollary.

\begin{corollary}[one formula for both curves]\label{cor:range}
There are constants $C>0$ and $K$ such that for all integers $r,n$ with $1\le r\le n$ and $rn\ge3$
there is a CNF formula $Q$ that satisfies all items of \cref{thm:curve} and of
\cref{thm:cumulative} with these constants, and such that for every $s$ with $4s\le r$ every
semantic $\Res{1}$ refutation of $Q$ in formula space $s$ with $d$ downloads and length $l$
satisfies $rn^2\le8sd$ and $d\le l$. The proof gives $C=549$ and $K=626\,430\,080\,640$.
\end{corollary}
\begin{proof}
The formula $Q_{r,n}$ has these properties. Take $Q=Q_{r,n}$, $C=\theta$ and the constant $K$ of the
proof of \cref{thm:cumulative}, which is at
least the constant of \cref{thm:curve}. The items of both theorems hold by their proofs, and the
last claim is \cref{lem:cumlower}(2), since every refutation has a cumulative space.
\end{proof}

So the download bound $rn^2\le8sd$ holds for every $s$ with $4s\le r$ when $rn\ge3$, which improves both constants
$192$ and $12$ in item~4(a) of \cref{thm:curve}.

\begin{lemma}[cheap refutation at large peak space]\label{lem:cheap}
For $r,n\ge1$, $Q_{r,n}$ has a syntactic $\Res{1}$ refutation in formula space $\theta r$ with length
$l\le3\chi_0\,rn$ and cumulative space $\zeta\le6\theta\chi_0\,r^2n$.
\end{lemma}
\begin{proof}
Take the refutation of \cref{lem:upper}(2). Then $l\le(2rn+1)\chi_0\le3rn\chi_0$ as $rn\ge1$, and
$\zeta\le2(\theta r)l\le6\theta\chi_0 r^2n$ by \cref{lem:bills}(4).
\end{proof}

\begin{proof}[Proof of \cref{thm:cumulative}]
Let $C=\theta=549$ and $K=2\Phi_0+3\chi_0+6\theta\chi_0=626\,430\,080\,640$, and let $Q=Q_{r,n}$. Items~1
and~2 are \cref{lem:dimensions}, and item~3 is \cref{lem:cumlower}(1). For item~4 let $\theta\le s$ and
$4s\le r$. Part (a) is \cref{lem:cumlower}(2). Since $s\le r\le n$, \cref{lem:upper}(1) gives a
syntactic refutation in formula space $s$ with $s\,l\le\Phi_0 rn^2\le K rn^2$, and its cumulative
space satisfies $\zeta\le2sl\le2\Phi_0 rn^2\le Krn^2$ by \cref{lem:bills}(4). For item~5,
\cref{lem:cheap} gives formula space $\theta r=Cr$, $l\le3\chi_0 rn\le Krn$ and
$\zeta\le6\theta\chi_0 r^2n\le Kr^2n$.
\end{proof}

\begin{proof}[Proof of \cref{cor:gain}]
Let $C=\theta=549$ and $K=2\Phi_0+3\chi_0+6\theta\chi_0$ as in the proof of \cref{thm:cumulative}. Given
$s\ge C$ and $g,N$, put $r=4s$ and $n=8gKr+r+6N+3$. Then $1\le r\le n$ and $rn\ge n\ge3$. Let
$Q=Q_{r,n}$, with the properties of \cref{thm:cumulative}. Since $r\ge4$,
$6|Q|\ge2rn\ge8n\ge8(6N+3)>6N$, so $|Q|>N$, and the clauses are proper of width at most $6$. As
$C\le s$ and $4s\le r$, item~4(b) gives a syntactic refutation in formula space $s$, and item~5 gives a
syntactic refutation in formula space $Cr=4Cs$ with $l\le Krn$ and $\zeta\le Kr^2n$. Let a semantic
refutation in formula space $s$ have $d',l',\zeta'$. By item~4(a), $rn^2\le8\zeta'$, $rn^2\le8sd'$ and
$d'\le l'$. Since $8gKr<n$ and $rn>0$, $8gKr\cdot rn<rn^2$. Hence
\[
8g\zeta\le8gK\,r^2n=8gKr\cdot rn<rn^2\le8\zeta' ,
\qquad
8s\,gl\le8sgK\,rn\le8gKr\cdot rn<rn^2\le8sd',
\]
using $s\le r$. Dividing by $8$ and by $8s>0$ gives $g\zeta<\zeta'$ and $gl<d'$.
\end{proof}

The refutation in formula space $s$ in \cref{cor:gain} is the one of item~4(b) of
\cref{thm:cumulative}, which bounds its length and cumulative space as follows. Without a link
between $n$ and $Q$ such bounds would say nothing, since any finite refutation meets them for large
$n$. The corollary therefore fixes $Q$ and $n$ as in the proof of \cref{cor:gain}.

\begin{corollary}[the refutation in peak space $s$]\label{cor:gain-refutation}
There are constants $C>0$ and $K$ such that for every $s\ge C$ and all $g,N\in\N$ the formula
$Q=Q_{4s,n}$ with $n=32gKs+4s+6N+3$ has the properties of \cref{cor:gain} and a syntactic $\Res{1}$
refutation in formula space $s$ with length $l_s$ and cumulative space $\zeta_s$ such that
$s\,l_s\le4K\,sn^2$ and $\zeta_s\le4K\,sn^2$. The proof gives $C=549$ and $K=626\,430\,080\,640$.
\end{corollary}
\begin{proof}
The proof of \cref{cor:gain} uses $r=4s$, so $n=8gKr+r+6N+3$ and $Q=Q_{r,n}$ are the formula and the
number of the statement. The refutation of item~4(b) of \cref{thm:cumulative} has
$s\,l_s\le K\,rn^2=4K\,sn^2$ and $\zeta_s\le4K\,sn^2$.
\end{proof}

The case $k=1$ of \cref{thm:gap} gives the conclusion of \cref{cor:gain} with another threshold and
another factor in the larger formula space.

\begin{proposition}[the simultaneous gain from \cref{thm:gap}]\label{prop:gain-gap}
For every $s\ge989$ and all $g,N\in\N$ there is a CNF formula $Q$ with $|Q|>N$, all of whose clauses
are free of complementary pairs and have width at most $6$, such that $Q$ has a syntactic $\Res{1}$
refutation in formula space $s$, and $Q$ has a syntactic $\Res{1}$ refutation in formula space $210s$
with length $l$ and cumulative space $\zeta$ such that every semantic $\Res{1}$ refutation of $Q$ in
formula space $s$ with $d'$ downloads, length $l'$ and cumulative space $\zeta'$ satisfies
\[
g\,l<d',\qquad d'\le l',\qquad g\,\zeta<\zeta' .
\]
\end{proposition}
\begin{proof}
For $k=1$, \cref{prop:constants} gives $s_0=989$ and $s'=208s+1093\le210s$ for $s\ge989$. Let
$X=420s\,c_3$, let $n=8gX+6N+6$, and let $Q$ be the formula of \cref{prop:constants} for $k=1$, $s$
and $n$. By item~1, $6N<n+1\le6|Q|$, and by item~2 the clauses are proper of width at most $6$. Item~4
gives a syntactic refutation in formula space $s$. Item~6 gives one in formula space $s'\le210s$ of
length $l\le c_3(n+1)$, and by \cref{lem:bills}(4) its cumulative space satisfies
$\zeta\le2\cdot210s\,l\le X(n+1)$. Every derivation has length at most its cumulative space, since
every download or inference adds at least $1$ to it. So a semantic refutation in formula space $s$
with $d',l',\zeta'$ satisfies $n^2<4d'$ by item~3 and $d'\le l'\le\zeta'$. As $n\ge1$ and
$n\ge8gX$ we have $4gX(n+1)\le8gXn\le n^2$, so $4g\,l\le4g\zeta\le4gX(n+1)\le n^2<4d'\le4\zeta'$.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}
\item Does semantic $\Res{k}$ need formula space of order $\BW(G)$ on $\Peb_G[\oplus_B]$ with blocks of
size $k+1$, as asked in \cite[Open Problem~2]{nordstrom2009minimal}? \Cref{cor:bwpeb} gives the
$k$-th root.
\item The constant $(1+k+k2^r)^{k-1}$ in \cref{thm:transfer} is at least $2^{r(k-1)}$, and the
constant $4^{k^2r}$ of \cite[Theorem~5.1]{bensasson2011understanding} is also exponential in $r$. Is
there a bound of order $s^k$ with a constant polynomial in $r$?
\item \Cref{thm:gap} separates two constant spaces $s<s'$ for semantic $\Res{k}$, with quadratic
length at $s$ and linear length at $s'$. What happens at the spaces strictly between $s$ and $s'$?
\item For $r/4<s<64r+357$, \cref{prop:ladder-bounds} gives the lower bound $\Omega(rn)$ on the
number of axiom downloads and, if moreover $\min(s,n)\ge549$, the upper bound $O(rn^2/\min(s,n))$
on the length, by the refutation in space $\min(s,n)$ of \cref{lem:upper}(1). From space
$\capa(r+1)=64r+357$ on, the refutation of \cref{lem:cached} has length $O(rn)$. What is the order
for $r/4<s<64r+357$?
\item On the formulas of \cref{thm:cumulative} the least cumulative space is flat in the peak space
for $C\le s\le r/4$. Which shapes of cumulative-space curves are realised by formulas of linear
size?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations that state the numbered result, and the files that contain them.
A path such as \texttt{B0006/Verify.lean} denotes the file \texttt{batches/B0006/B0006/Verify.lean} of
\cite{clarelab2026math} at commit \texttt{5858ebd9}, a path such as \texttt{P0002/Rules.lean}
denotes the file \texttt{papers/P0002/lean/P0002/Rules.lean} of \cite{li2026math}, and the names
omit their namespace prefixes.

\input{leanmap}

\end{document}